\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{longtable}
\usepackage{float}
\usepackage[margin=1.25in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Nowhere-zero flow reconfiguration in every finite abelian group of order at least 3024},
  pdfauthor={Dave Goel}}

\def\InterfaceMacrosOnly{}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Gam}{\Gamma}                      %
\newcommand{\quo}[1]{\overline{#1}}            %
\newcommand{\Sig}{\Sigma}                      %
\newcommand{\SigA}{\Sigma_A}                   %
\newcommand{\SigB}{\Sigma_B}                   %
\newcommand{\lift}{\gamma}                     %
\newcommand{\Fl}{F}                            %
\newcommand{\Ik}[1][k]{I_{#1}}                 %
\newcommand{\Mk}[1][k]{M_{#1}}                 %
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\eps}{\varepsilon}                 %
\newcommand{\len}{\ell}                        %
\newcommand{\thr}[1]{P_{#1}}                   %
\newcommand{\HP}{H_P}                          %
\newcommand{\Deps}{D_{\eps}}                   %
\newcommand{\Te}{T^{e}}                        %
\newcommand{\Tg}{T^{g}}                        %
\newcommand{\red}{\mathrm{red}}                %
\newcommand{\Lam}{\Lambda}                     %
\newcommand{\PL}[1]{P(#1)}                     %
\newcommand{\RI}{\textup{(R1)}}
\newcommand{\RIm}{\textup{(R1$^-$)}}
\newcommand{\RII}{\textup{(R2)}}
\newcommand{\RIII}{\textup{(R3$^*$)}}
\newcommand{\AV}{\textup{(AV)}}
\newcommand{\AVpp}{\textup{(AV$''$)}}
\newcommand{\Hone}{\textup{(H1)}}
\newcommand{\Htwo}{\textup{(H2)}}
\newcommand{\Czero}{\textup{(C0)}}
\newcommand{\Cone}{\textup{(C1)}}
\newcommand{\Ctwo}{\textup{(C2)}}
\newcommand{\Cthree}{\textup{(C3)}}
\newcommand{\Cfour}{\textup{(C4)}}
\newcommand{\condS}{\textup{(S)}}
\newcommand{\condNR}{\textup{(NR)}}
\newcommand{\condLone}{\textup{(L1)}}
\newenvironment{condlist}[1]{\begin{list}{}{%
  \settowidth{\labelwidth}{\textup{#1}}\setlength{\labelsep}{0.5em}%
  \setlength{\leftmargin}{\labelwidth}\addtolength{\leftmargin}{\labelsep}%
  \setlength{\itemsep}{2pt}\setlength{\topsep}{4pt}\setlength{\parsep}{2pt}\setlength{\listparindent}{0pt}}}%
  {\end{list}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{criterion}[theorem]{Criterion}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\ifdefined\InterfaceMacrosOnly \expandafter  \fi

\noindent{\footnotesize Interface file \texttt{interface.tex}, version 0.10, 2026-10-04. It has the notation
and the final wording of the statements that the sections of Paper~A (``One modulus for all graphs'') and of
Paper~B (``Groups'') share. No proof is in this file. The count table, which is the skeleton of the proof of
Theorem~\ref{thm:master}, is in \texttt{interface\_notes.md}.\par}

\section{Notation}\label{sec:notation}

Each symbol and each word has one meaning in the two papers.

{\small
\begin{longtable}{@{}p{0.27\textwidth}p{0.69\textwidth}@{}}
\hline
\textbf{Symbol or word} & \textbf{The one meaning (and what is not allowed)}\\
\hline
\endhead
$\Gam$, $B$, $A$, $\quo{x}$ & $\Gam$ a finite abelian group, $B$ a subgroup, $A=\Gam/B$, $x\mapsto\quo{x}$
  the quotient map. Never ``$A\times B$'' for the whole group. $A$, $B$ are groups only.\\
$A'$ & an extra direct factor (Paper~B: $\Z_n\times A'$).\\
$\Fl(G,\Gam)$, $\Mk(G)$, $\Ik(G)$ & the three reconfiguration graphs; $\Mk(G)=\Fl(G,\Z_k)$.\\
$k=ab$ & the modulus and its two factors: $a=|A|$, $b=|B|$. $k_0$: a base modulus. $q$: a divisor.\\
$p$ & a prime number only.\\
$\Sig$, $\SigA$, $\SigB$ & a step system, its $A$-parts, its steps in $B$. No other letter for a step set
  ($S_0=\{-27,\dots,27\}$ only in Paper~B).\\
$\lift(s)$, $\beta$ & the fixed lift of $s\in\SigA$; the $B$-part of a lift (product case).\\
$d(a)$, $\varphi$, $\psi$, $\theta$ & the number of divisors of $a$; Euler's function; a map $E(H)\to\Z$;
  a potential.\\
$n$, $m$ & the numbers of vertices and of edges of a graph (in Paper~B also: the order of $\Z_n$).\\
$H$, $H_0$, $Q$, $Q_b$ & a subgraph (the good subgraph); the graph that $H$ subdivides; the auxiliary graph;
  its component for the block $b$ (``component $Q_b$'', not ``block of $Q$'').\\
$\thr{t}$, $\len(t)$, $t^*$ & the thread of the edge $t$ of $H_0$; its number of edges; the special thread
  of the double step.\\
$\eps$ & a free edge of $H_0$. A positive real number is $\delta$.\\
$T$, $\Te$, $\Tg$ & the blue tree; red edges $+$ all $e_i$; red edges $+$ all $g_i$.\\
$N_i=\{e_i,f_i\}$, $C_i$, $s$ & the pair of the node $i$; its official cycle; the number of nodes.\\
$\HP$, $\Deps$, $H_g$ & the union of the protected threads; the cycle of the free thread; the subgraph of
  $H$ in the proof of Lemma~\ref{lem:P}.\\
$\Lam$, $\PL{\Lam}$, $\Lam_f$, $\pi(Y)$ & lists on the blue edges; the $A$-flows of $Q$ that avoid them; the
  lists of an $H$-good flow $f$; the $A$-flow of $H$ that belongs to $Y$.\\
$r$ & a running index inside a proof (never $k$).\\
$K$, $M$, $M_0$, $b_0$, $c$ & Paper~B only: the good units; the subgroup that they generate; a subset of
  $M$ used for averaging; the hit bound; a scale.\\
$G_F$, $F_6$ & the orientation in which the integer flow $F$ is positive; Seymour's $6$-flow.\\
$I_{\mathrm{low}}$, $I_{\mathrm{high}}$, $r(e)$ & sets of integers; the residue of an edge.\\
\hline
top & an arc of size exactly $k-1$.\\
unit & an invertible element of $\Z_n$. The double move of the case $k=4p$ is the \emph{double step};
  an arc of value $1$ is a \emph{$1$-arc}.\\
block & a block of a graph (graph theory). A coprime factor of $k$ is a \emph{coprime factor}.\\
protected, free & words for threads only. The ``protected moves'' of the first paper are \emph{guarded
  moves}.\\
frame & Definition~\ref{def:frame}: well colouring, $2$-construction and the names $e_i$, $f_i$.\\
\hline
\end{longtable}}

\noindent Fixed names of the shared statements: Lemma~AVG, the reverse choice, the walk lemma, Lemma~L1,
Lemma~P, Lemma~L2, Theorem~M (group form), Theorem~Z (integer form), criterion~F10. All other statements
have automatic numbers only. Paper~B cites Paper~A by number; Paper~A does not cite Paper~B.

\section{Flows, moves and liftable steps}\label{sec:flows}

Graphs are finite multigraphs with a fixed reference orientation. Loops are allowed, unless the graph is
called loopless; a loop is a cycle of length~$1$. Groups are finite abelian groups. For a cycle $C$ with a
direction, $\chi_C$ is its signed indicator. A \emph{$\Gam$-flow} of $G$ is a map $E(G)\to\Gam$ with
conservation at every vertex; it is \emph{nowhere zero} if no value is $0$.

$\Fl(G,\Gam)$ is the graph on the nowhere-zero $\Gam$-flows of $G$; two flows are adjacent if their
difference is $\lambda\chi_C$ for a cycle $C$ of $G$ and $\lambda\ne 0$ (a \emph{move}). $\Mk(G)=\Fl(G,\Z_k)$.
$\Ik(G)$ is the graph on the integer flows $F$ of $G$ with $1\le|F(e)|\le k-1$ for every edge $e$; two of
them are adjacent if their difference is $\lambda\chi_C$ with an integer $\lambda\ne 0$. An \emph{integer
lift} of a $\Z_k$-flow $f$ is a vertex $F$ of $\Ik(G)$ with $F=f$ modulo $k$.

\begin{definition}[Liftable step]\label{def:liftable}
Let $k\ge 3$. An element $z\ne 0$ of $\Z_k$ is \emph{liftable} if for every finite loopless multigraph $G$
and every move $f\to f+z\chi_C$ of $\Mk(G)$, all integer lifts of $f$ and all integer lifts of $f+z\chi_C$
lie in one component of $\Ik(G)$.
\end{definition}

\begin{lemma}[Liftable steps]\label{lem:liftable}
Let $k\ge 3$ and let $G$ be a finite loopless multigraph.
\begin{condlist}{(a)}
\item[\textup{(a)}] Every nowhere-zero $\Z_k$-flow of $G$ has an integer lift, and all its integer lifts lie
  in one component of $\Ik(G)$.
\item[\textup{(b)}] $1$ and $-1$ are liftable.
\item[\textup{(c)}] $2$ and $-2$ are liftable.
\item[\textup{(d)}] $q$ and $-q$ are liftable for every divisor $q$ of $k$ with $1\le q<k$.
\item[\textup{(e)}] Let $k=mq$ with $m,q\ge 2$, and let $c$ be invertible modulo $k$ with $c=1$ modulo $m$
  and modulo $q$. If $z$ is liftable, then $cz$ is liftable. In particular, for $k=4p$ with an odd prime
  $p$, the elements $1+2p$ and $-(1+2p)$ are liftable.
\end{condlist}
\end{lemma}

\section{Step systems}\label{sec:steps}

Throughout, $\Gam$ is a finite abelian group, $B$ a subgroup, $A=\Gam/B$. For a $\Gam$-flow $f$ the $A$-flow
$u=\quo{f}$ (edge by edge) is the \emph{$A$-coordinate} of $f$. So $f(e)\ne 0$ if and only if $u(e)\ne 0$,
or $u(e)=0$ and $f(e)$ is an element of $B$ other than $0$.

\begin{definition}[Step system]\label{def:stepsystem}
A \emph{step system} is a set $\Sig$ of non-zero elements of $\Gam$ with $\Sig=-\Sig$. Put
\[
  \SigB=\Sig\cap B,\qquad \SigA=\{\,\quo{\lambda} : \lambda\in\Sig\,\}\setminus\{0\},
\]
and for every $s$ in $\SigA$ fix one $\lift(s)$ in $\Sig$ with $\quo{\lift(s)}=s$. A \emph{$\Sig$-move} of a
multigraph $G$ is a move $f\to f+\lambda\chi_C$ of $\Fl(G,\Gam)$ with $\lambda$ in $\Sig$. Two flows are
\emph{$\Sig$-joined} if a sequence of $\Sig$-moves leads from one to the other.
\end{definition}

\begin{definition}[Good subgraph]\label{def:good}
A \emph{good subgraph} of a multigraph is a subgraph $H$ of one of two kinds:
\begin{condlist}{(SUB)}
\item[\textup{(CYC)}] a cycle with at most $5$ edges and at least $2$ vertices;
\item[\textup{(SUB)}] a subdivision of a loopless $3$-edge-connected multigraph $H_0$ on at least two
  vertices, in which every edge of $H_0$ is replaced by a path with at most $3$ edges.
\end{condlist}
\end{definition}

\begin{definition}[The conditions on a step system]\label{def:conditions}
\begin{condlist}{(R3$^*$)}
\item[\RI] For every set $X$ of at most $6$ elements of $A$, any two elements of $A\setminus X$ are joined
  by a walk in $A\setminus X$ all of whose steps are in $\SigA$.
\item[\RIm] The same for every set $X$ of at most $5$ elements of $A$.
\item[\RII] For every set $X$ of at most $2$ elements of $B$, any two elements of $B\setminus X$ are joined
  by a walk in $B\setminus X$ all of whose steps are in $\SigB$.
\item[\RIII] Any two non-zero elements of $\Gam$ are joined by a walk in $\Gam\setminus\{0\}$ all of whose
  steps are in $\Sig$.
\item[\AV] For every loopless $3$-edge-connected multigraph $G$ with $n\ge 2$ vertices and $m$ edges, every
  nowhere-zero $\Gam$-flow of $G$ is $\Sig$-joined to a nowhere-zero $\Gam$-flow whose $A$-coordinate has at
  most $m/9$ zeros.
\item[\AVpp] For every loopless $3$-edge-connected multigraph $G$ with $n\ge 2$ vertices, every nowhere-zero
  $\Gam$-flow of $G$ is $\Sig$-joined to a nowhere-zero $\Gam$-flow $f'$ such that the multigraph
  $(V(G),\supp(\quo{f'}))$ contains a good subgraph.
\end{condlist}
\end{definition}

\begin{lemma}\label{lem:AVtoAVpp}
\AV{} implies \AVpp. \textup{(}A loopless multigraph with $n\ge 3$ vertices and more than $(4/3)\,n-2$ edges
contains a good subgraph; for $n=2$ the support has two parallel edges.\textup{)}
\end{lemma}

\begin{lemma}[Lemma AVG: averaging in a product]\label{lem:AVG}
Let $\Gam=\Gam_1\times\Gam_2$ with both factors non-trivial, and let $B$ be a subgroup of $\Gam$ with
\[
  \frac{|B|-1}{|\Gam|-1}<\frac19 \qquad\textup{(true for every subgroup of index at least $9$).}
\]
Let $\Sig$ be a step system that contains a set of generators of $\Gam_1\times 0$ and a set of generators of
$0\times\Gam_2$. Then on every multigraph $G$ with $m$ edges, every nowhere-zero $\Gam$-flow is
$\Sig$-joined to a nowhere-zero $\Gam$-flow whose $A$-coordinate has at most $m/9$ zeros. In particular
\AV{} and \AVpp{} hold. \textup{(}$B$ need not be a direct factor, and it need not be one of the two
factors.\textup{)}
\end{lemma}

\section{The subdivision: threads, frames, official cycles, lists}\label{sec:frames}

In this section $H$ is a subdivision as in Definition~\ref{def:good}~(SUB).

\begin{definition}[Threads and the auxiliary graph]\label{def:threads}
For an edge $t$ of $H_0$, the path $\thr{t}$ of $H$ that replaces $t$ is the \emph{thread} of $t$, and
$\len(t)\in\{1,2,3\}$ is its number of edges. Every thread is directed as a path; its edges and the edge $t$
have this direction as reference orientation. Let $K_1,\dots,K_r$ be the blocks of $H_0$. For every block
$K_b$ let $Q_b$ be a truncated cubic $3$-edge-connected graph \textup{(}a cubic $3$-edge-connected graph
on at least four vertices minus one vertex\textup{)} such that $E(K_b)$ is a subset of $E(Q_b)$ and $K_b$ is
obtained from $Q_b$ by the contraction of the other edges of $Q_b$. $Q$ is the disjoint union of the $Q_b$.
The edges of $H_0$ are the \emph{original} edges of $Q$; the other edges of $Q$ are \emph{expansion} edges,
and $\len(t)=0$ for an expansion edge $t$. For an $A$-flow $Y$ of $Q$, $\pi(Y)$ is the $A$-flow of $H$ that
has the value $Y(t)$ on every edge of $\thr{t}$, for every original edge $t$.
\end{definition}

\begin{definition}[Frame]\label{def:frame}
A \emph{frame} of $H$ consists of the following, for every component $Q_b$ of $Q$:
\begin{condlist}{(F3)}
\item[\textup{(F1)}] a \emph{well colouring} of $Q_b$: every edge is blue or red, the blue edges form a
  spanning tree $T_b$ of $Q_b$, and the graph $Q_b/\red$ \textup{(}its vertices are the components of the
  red edges, its edges are the blue edges\textup{)} is $2$-constructible;
\item[\textup{(F2)}] a $2$-construction of $Q_b/\red$ from single vertices; its $2$-joins are the
  \emph{nodes}, and the two graphs that a node joins are its \emph{operands};
\item[\textup{(F3)}] for every node $i$, names $e_i$ and $f_i$ for its two new edges. The set
  $N_i=\{e_i,f_i\}$ is the \emph{pair} of the node $i$.
\end{condlist}
The nodes of all components are numbered $1,\dots,s$: component after component, and in every component
every node after all nodes of its two operands. $T$ is the union of the trees $T_b$; its edge set is the
disjoint union of the pairs $N_1,\dots,N_s$. Every truncated cubic $3$-edge-connected graph has a well
colouring, so every $H$ has a frame. The names in \textup{(F3)} are free: at every node the two names can
be exchanged.
\end{definition}

\begin{definition}[Protected and free threads; official cycles]\label{def:official}
Let a frame of $H$ be given. The thread $\thr{t}$ is \emph{protected} if $t$ is an original blue edge, and
\emph{free} if $t$ is an original red edge. $\HP$ is the union of the protected threads. For a free edge
$\eps$, $\Deps$ is a fixed cycle of $H$ that contains $\thr{\eps}$ and no other free thread, directed along
$\thr{\eps}$. $\Te$ is the subgraph of $Q$ formed by all red edges and the edges $e_1,\dots,e_s$. The
\emph{official cycle} $C_i$ is the fundamental cycle of $f_i$ in $\Te$, directed along $f_i$.
\end{definition}

\begin{lemma}[Official cycles]\label{lem:official}
For every frame of $H$:
\begin{condlist}{(O6)}
\item[\textup{(O1)}] The red edges of $Q$ form a forest. For every choice of one edge $g_i$ in every pair
  $N_i$, the red edges and the edges $g_1,\dots,g_s$ form a spanning tree $\Tg$ of every component $Q_b$,
  and of the graph of every operand. In particular $\Te$ is such a tree.
\item[\textup{(O2)}] $C_i$ contains $e_i$ and $f_i$.
\item[\textup{(O3)}] If $l<i$, then $C_l$ contains no edge of $N_i$.
\item[\textup{(O4)}] If $l>i$, then $C_l$ does not contain $f_i$. \textup{(}It can contain
  $e_i$.\textup{)}
\item[\textup{(O5)}] For every abelian group $A$, every $A$-flow of $Q$ is a sum
  $x_1\chi_{C_1}+\dots+x_s\chi_{C_s}$ with $x_i$ in $A$, in exactly one way.
\item[\textup{(O6)}] $\HP$ is connected and contains every vertex of $H$ that is not an interior vertex of
  a free thread; and the cycle $\Deps$ exists for every free edge $\eps$.
\end{condlist}
\end{lemma}

\begin{definition}[Lists; $H$-good flows]\label{def:lists}
Let a frame of $H$ be given. A \emph{list assignment} $\Lam$ gives every blue edge $t$ of $Q$ a set
$\Lam(t)$ of elements of $A$, with $\Lam(t)$ empty for every expansion edge. $\PL{\Lam}$ is the set of the
$A$-flows $Y$ of $Q$ with $Y(t)\notin\Lam(t)$ for every blue edge $t$.

Let $G$ be a multigraph that contains $H$, and $f$ a nowhere-zero $\Gam$-flow of $G$ with $A$-coordinate
$u$. In the case \textup{(SUB)}, $f$ is \emph{$H$-good} if $u(e)\ne 0$ for every edge $e$ of every
protected thread; then
\[
  \Lam_f(t)=\{\,-u(e) : e\in E(\thr{t})\,\}\qquad\textup{for every original blue edge $t$.}
\]
So $|\Lam_f(t)|\le\len(t)$, $0$ is in $\PL{\Lam_f}$, and for an $A$-flow $Y$ of $Q$: $Y$ is in
$\PL{\Lam_f}$ if and only if $u+\pi(Y)$ is non-zero on all protected threads. \textup{(}$u+\pi(Y)$ means:
add $\pi(Y)$ on $E(H)$ and nothing outside $E(H)$.\textup{)} In the case \textup{(CYC)}, $f$ is
\emph{$H$-good} if $u(e)\ne 0$ for every edge $e$ of $H$.
\end{definition}

\begin{definition}[The counts; counted frame]\label{def:counts}
Let a frame of $H$ be given. The \emph{counts} for $A$ and $B$ are the following inequalities.
\begin{condlist}{(C4)}
\item[\Cone] $2\,\len(e_i)+\len(f_i)<|A|$ for every node $i$ \textup{(}the walk lemma\textup{)}.
\item[\Ctwo] $\len(e_i)+\len(f_i)+\max\{\len(e_i),\len(f_i)\}<|A|$ for every node $i$ \textup{(}the reverse
  choice for a step with non-zero $A$-part\textup{)}.
\item[\Cthree] $\len(e_i)+\len(f_i)+2<|A|$ for every node $i$ \textup{(}the reverse choice for a step in
  $B$\textup{)}.
\item[\Cfour] $\len(\eps)<|B|$ for every free edge $\eps$ \textup{(}the preparation in $B$\textup{)}.
\end{condlist}
The frame is \emph{counted} \textup{(}for $A$ and $B$\textup{)} if \Cone--\Cfour{} hold. Two conditions on
a frame that do not use the groups:
\begin{condlist}{(NR)}
\item[\condS] no pair $N_i$ consists of two original edges whose threads both have $3$ edges;
\item[\condNR] no free thread has $3$ edges \textup{(}every original edge whose thread has $3$ edges is
  blue\textup{)}.
\end{condlist}
\end{definition}

\begin{remark}\label{rem:counts}
The left sides of \Cone, \Ctwo, \Cthree, \Cfour{} are at most $9$, $9$, $8$, $3$. So every frame is counted
if $|A|\ge 10$ and $|B|\ge 4$. If the names are chosen with $\len(e_i)\le\len(f_i)$ for every $i$, then
\Ctwo{} implies \Cone. With these names: a frame with \condS{} is counted if $|A|\ge 9$ and $|B|\ge 4$
\textup{(}left sides at most $7$, $8$, $7$, $3$\textup{)}; a frame with \condNR{} is counted if $|A|\ge 10$
and $|B|\ge 3$ \textup{(}the left side of \Cfour{} is at most $2$\textup{)}.
\end{remark}

\section{The lemmas of the chain}\label{sec:lemmas}

In this section $\Sig$ is a step system, and a frame of $H$ is given where $H$ is a subdivision.

\begin{lemma}[Reverse choice]\label{lem:reverse}
Let $\Lam$ be a list assignment.
\begin{condlist}{(a)}
\item[\textup{(a)}] If $|\Lam(e_i)|+|\Lam(f_i)|<|A|$ for every node $i$, then for every $A$-flow $Y_0$ of
  $Q$ there are $x_1,\dots,x_s$ in $A$ with $Y_0+x_1\chi_{C_1}+\dots+x_s\chi_{C_s}$ in $\PL{\Lam}$.
\item[\textup{(b)}] Let $E'$ be a set of red edges of $Q$, and for every $\eps$ in $E'$ let $\Phi(\eps)$ be
  a set of elements of $A$, not all of $A$. Let $i(\eps)$ be the least $i$ with $\eps$ on $C_i$, if there is
  one. If for every node $i$
  \[
    |\Lam(e_i)|+|\Lam(f_i)|+\sum_{\eps\in E',\ i(\eps)=i}|\Phi(\eps)|\ <\ |A|,
  \]
  then there is $Y$ in $\PL{\Lam}$ with $Y(\eps)\notin\Phi(\eps)$ for every $\eps$ in $E'$.
\end{condlist}
\end{lemma}

\begin{lemma}[Walk lemma]\label{lem:walk}
Assume \RI. Let $\Lam$ be a list assignment such that for every node $i$
\[
  |\Lam(e_i)|+|\Lam(f_i)|\le 6\qquad\text{and}\qquad 2\,|\Lam(e_i)|+|\Lam(f_i)|<|A|.
\]
Then any two $Y$, $Y'$ in $\PL{\Lam}$ are joined by a sequence $Y=Y_0,Y_1,\dots,Y_n=Y'$ in $\PL{\Lam}$ in
which every difference $Y_r-Y_{r-1}$ is $\sigma\chi_{C_l}$ with $\sigma$ in $\SigA$ and an official cycle
$C_l$. In particular this holds for $\Lam=\Lam_f$ if the frame has \Cone.
\end{lemma}

\begin{lemma}[Lemma L1: a change of the $A$-coordinate inside $H$]\label{lem:L1}
Assume \RI{} and \RII, and let the frame have \Cone{} and \Cfour. Let $G$ be a multigraph that contains
$H$, $f$ an $H$-good $\Gam$-flow of $G$ with $A$-coordinate $u$, and $Y$ a flow in $\PL{\Lam_f}$. Then $f$
is $\Sig$-joined, by $\Sig$-moves on cycles of $H$, to an $H$-good flow with $A$-coordinate $u+\pi(Y)$ that
is equal to $f$ outside $E(H)$.
\end{lemma}

\begin{lemma}[Lemma P: the path]\label{lem:P}
Let $p\ne p'$ be vertices of $H$. There is a path $J$ of $H$ from $p$ to $p'$ such that, for every node
$i$, at most $\max\{\len(e_i),\len(f_i)\}$ edges of $J$ lie on the threads of the edges of $N_i$
\textup{(}both threads together; so at most $3$\textup{)}. $J$ can contain any number of free threads.
\end{lemma}

\begin{lemma}[Lemma L2: the lift of one move of the contracted graph]\label{lem:L2}
Assume $|A|\ge 8$, \RI{} and \RII. Let $G$ be a bridgeless multigraph and $H$ a subgraph of $G$ that is a
cycle with at most $5$ edges \textup{(}case \textup{CYC)}, or a subdivision with a counted frame
\textup{(}case \textup{SUB)}. Let $G^*=G/H$ be the multigraph obtained from $G$ by the identification of
$V(H)$ to one vertex and the deletion of $E(H)$. Let $f$ be an $H$-good $\Gam$-flow of $G$ with restriction
$f^*$ to $G^*$, and let $g^*=f^*+\lambda\chi_{C^*}$ be the result of a $\Sig$-move of $G^*$. Then $f$ is
$\Sig$-joined to an $H$-good $\Gam$-flow $g$ of $G$ whose restriction to $G^*$ is $g^*$.

\textup{(}The frame form: the same holds with \RIm{} in the place of \RI{} and, in the place of \Cone, the
conclusion of Lemma~\textup{\ref{lem:L1}} for this $H$ and all $f$, $Y$.\textup{)}
\end{lemma}

\section{The master theorem}\label{sec:master}

\begin{theorem}[Theorem M: the master theorem]\label{thm:master}
Let $\Gam$ be a finite abelian group, $B$ a subgroup, $A=\Gam/B$, and $\Sig$ a step system. Assume:
\begin{condlist}{(H2)}
\item[\Hone] the step conditions \RI, \RII, \RIII, and the averaging condition \AVpp;
\item[\Htwo] the counts:
  \begin{condlist}{(C0)}
  \item[\Czero] $|A|\ge 8$;
  \item[] and in \AVpp{} the good subgraph can always be chosen to be a cycle with at most $5$ edges, or a
    subdivision that has a counted frame, that is a frame with \Cone, \Ctwo, \Cthree, \Cfour.
  \end{condlist}
\end{condlist}
Then on every connected bridgeless multigraph $G$ \textup{(}loops allowed\textup{)} every nowhere-zero
$\Gam$-flow is $\Sig$-joined to every $\Gam$-flow whose $A$-coordinate is nowhere zero. Hence any two
nowhere-zero $\Gam$-flows of a bridgeless multigraph are $\Sig$-joined, and $\Fl(G,\Gam)$ is connected for
every finite bridgeless multigraph $G$.
\end{theorem}

\begin{theorem}[Theorem M, frame form]\label{thm:masterframe}
The conclusion of Theorem~\textup{\ref{thm:master}} holds also if, in \Hone, \RI{} is replaced by \RIm, and,
in \Htwo, \Cone{} is replaced by
\begin{condlist}{(L1)}
\item[\condLone] the conclusion of Lemma~\textup{\ref{lem:L1}} holds for the subdivisions $H$ and the frames
  of \Htwo, for every multigraph $G$ that contains $H$.
\end{condlist}
\textup{(}\RI{} for six deleted elements and \Cone{} are used only in the walk lemma, and the walk lemma is
used only in Lemma~\textup{\ref{lem:L1}}.\textup{)}
\end{theorem}

\begin{remark}[Where the deletions are used]\label{rem:deletions}
\RI: the walk lemma deletes at most $\len(e_i)+\len(f_i)\le 6$ elements of $A$; the case CYC of
Lemma~\ref{lem:L2} and the end of the proof of Theorem~\ref{thm:master} in the case CYC delete at most $5$.
\RII: the preparation in $B$ \textup{(}Lemma~\ref{lem:L1}, and Lemma~\ref{lem:L2} for a step with non-zero
$A$-part\textup{)} deletes at most $\len(\eps)-1\le 2$ elements of $B$; the end of the proof uses only that
$\SigB$ generates $B$. \RIII{} is used for loops only. \Czero{} is the count $5+2<|A|$ of the case CYC; the
target flow needs $|A|\ge 6$.
\end{remark}

\begin{corollary}[Corollary (i): no condition on the colouring]\label{cor:i}
Let $|A|\ge 10$ and $|B|\ge 4$, and let $\Sig$ be a step system with \RI, \RII, \RIII{} and \AVpp. Then the
conclusion of Theorem~\textup{\ref{thm:master}} holds.
\end{corollary}

\begin{corollary}[Corollary (ii): quotient of order $9$, condition \condS]\label{cor:ii}
Let $|A|\ge 9$ and $|B|\ge 4$, and let $\Sig$ be a step system with \RI, \RII, \RIII{} and with \AVpp{} in
this form: the good subgraph can always be chosen to be a cycle with at most $5$ edges, or a subdivision
that has a frame with \condS. Then the conclusion of Theorem~\textup{\ref{thm:master}} holds.
\end{corollary}

\begin{corollary}[Corollary (iii): subgroup of order $3$, condition \condNR]\label{cor:iii}
Let $|A|\ge 10$ and $|B|=3$, and let $\Sig$ be a step system with \RI, \RII, \RIII{} and with \AVpp{} in
this form: the good subgraph can always be chosen to be a cycle with at most $5$ edges, or a subdivision
that has a frame with \condNR. Then the conclusion of Theorem~\textup{\ref{thm:master}} holds.
\end{corollary}

\begin{remark}\label{rem:open}
Corollaries~\ref{cor:ii} and~\ref{cor:iii} are conditional. No statement of the two papers says that a frame
with \condS, or a frame with \condNR, exists for every subdivision that the averaging step gives. So they
give no new modulus and no new group as they stand \textup{(}the open cases are $k=36$ and $k=30$\textup{)}.
\end{remark}

\begin{theorem}[Theorem Z: the integer form]\label{thm:Z}
Let $k=ab$ with integers $a,b\ge 2$, $\Gam=\Z_k$, $B=a\Z_k$ \textup{(}the multiples of $a$; $b$
elements\textup{)} and $A=\Z_a$ \textup{(}reduction modulo $a$\textup{)}. Let $\Sig$ be a step system all
of whose elements are liftable, and let $\Gam$, $B$, $\Sig$ satisfy the hypotheses of
Theorem~\textup{\ref{thm:master}} or of Theorem~\textup{\ref{thm:masterframe}}. Then
\begin{condlist}{(a)}
\item[\textup{(a)}] $\Mk(G)$ is connected for every finite bridgeless multigraph $G$ \textup{(}loops
  allowed\textup{)};
\item[\textup{(b)}] $\Ik(G)$ is connected for every finite bridgeless loopless multigraph $G$.
\end{condlist}
\end{theorem}

\section{The bases and the group theorem}\label{sec:bases}

\begin{criterion}[Criterion F10]\label{crit:F10}
Let $k$ be not a prime power, and $k=ab$ with $a\ge 10$ and a composite number $b\ge 4$. Let $D$ be the set
of the non-zero residues modulo $a$ of $\pm 1$, $\pm 2$ and $\pm q$, for all divisors $q$ of $k$ with
$1\le q<k$. If the graph on $\Z_a$ with the step set $D$ stays connected after the deletion of at most $6$
elements, then $\Mk(G)$ and $\Ik(G)$ are connected for every finite bridgeless loopless multigraph $G$.
This holds if $D$ has at least $9$ elements; and if $a$ is a prime, it holds if $D$ has at least $7$
elements.
\end{criterion}

\begin{theorem}[The bases]\label{thm:bases}
Let $k=40$, or $k=48$, or let $k$ be a multiple of $4$ with $k\ge 52$. Then $\Mk(G)$ and $\Ik(G)$ are
connected for every finite bridgeless loopless multigraph $G$. The cases and the theorems that give them:
\begin{condlist}{(B6)}
\item[\textup{(B1)}] $k=40$: Theorem~\ref{thm:Z} with Corollary~\ref{cor:i}, $a=10$, $b=4$,
  $\Sig=\{\pm 1,\allowbreak\pm 2,\allowbreak\pm 4,\allowbreak\pm 5,\allowbreak\pm 8,\allowbreak\pm 10,\allowbreak 20\}$.
\item[\textup{(B2)}] $k=48$: Theorem~\ref{thm:Z} with Corollary~\ref{cor:i}, $a=12$, $b=4$,
  $\Sig=\{\pm 1,\allowbreak\pm 2,\allowbreak\pm 3,\allowbreak\pm 4,\allowbreak\pm 6,\allowbreak\pm 8,\allowbreak\pm 12,\allowbreak\pm 16,\allowbreak 24\}$.
\item[\textup{(B3)}] $k=4p$ with a prime $p\ge 13$: the theorem of the double step \textup{(}Paper~A,
  Section~6\textup{)}, that is Theorem~\ref{thm:Z} with Theorem~\ref{thm:masterframe}, $a=p$, $b=4$,
  $\Sig=\{\pm 1,\allowbreak\pm(1+2p),\allowbreak\pm 2,\allowbreak\pm 4,\allowbreak\pm p,\allowbreak 2p\}$.
\item[\textup{(B4)}] $k=2^N$ with $N\ge 6$: the theorem of the prime powers \textup{(}Paper~A,
  Section~7\textup{)}, that is Theorem~\ref{thm:Z} with Corollary~\ref{cor:i}, $a=2^{N-2}$, $b=4$,
  $\Sig=\{\pm 2^j : 0\le j\le N-1\}$, and \AVpp{} by the flattening of valuations.
\item[\textup{(B5)}] $k$ a multiple of $8$, $k\ge 56$, $k$ not a power of $2$: Criterion~\ref{crit:F10}
  with $a=k/4$, $b=4$ \textup{(}the nine residues $\pm 1$, $\pm 2$, $\pm 4$, $\pm 8$, $a/2$\textup{)}.
\item[\textup{(B6)}] $k=4m$ with $m$ odd and composite \textup{(}so $m\ge 15$\textup{)}:
  Criterion~\ref{crit:F10} with $a=m$, $b=4$ \textup{(}the ten residues $\pm 1$, $\pm 2$, $\pm 4$, $\pm d$,
  $\pm 2d$, $d$ the least prime factor of $m$\textup{)}.
\end{condlist}
Every multiple of $4$ from $52$ on is in one of the cases \textup{(B3)--(B6)}.
\end{theorem}

\begin{theorem}[The group theorem for a subgroup of index at least $10$]\label{thm:G10}
Let $\Gam$ be a finite abelian group that is not cyclic of prime-power order, and let $|\Gam|$ have a
divisor $d$ with $4\le d\le|\Gam|/10$. Then $\Fl(G,\Gam)$ is connected for every finite bridgeless
multigraph $G$ \textup{(}loops allowed\textup{)}. The smallest orders are $40$, $44$, $48$, $50$.
\textup{(}This is Corollary~\ref{cor:i} with $\Sig=\Gam\setminus\{0\}$ and a subgroup $B$ of order $d$;
\AVpp{} by Lemma~\ref{lem:AVG}.\textup{)}
\end{theorem}

\providecommand{\units}[1]{\Z_{#1}^{\times}}        %
\providecommand{\Bad}{\operatorname{Bad}}          %
\providecommand{\floor}[1]{\lfloor #1\rfloor}      %
\providecommand{\pairs}{\nu}                       %
\providecommand{\pfstep}[2]{\smallskip\noindent\textbf{Step #1} (#2).}   %

\input{B1_macros}

\raggedbottom
\emergencystretch=1.5em

\begin{document}

\title[Flow reconfiguration in abelian groups of order at least 3024]{Nowhere-zero flow reconfiguration in
every finite abelian group of order at least 3024}
\author{Dave Goel}
\dedicatory{\upshape\footnotesize Version 1.20 --- October 23, 2026}

\begin{abstract}
For a finite multigraph $G$ and a finite abelian group $\Gamma$, let $F(G,\Gamma)$ be the graph on the
nowhere-zero $\Gamma$-flows of $G$ in which two flows are adjacent if the support of their difference is a
cycle. We prove that $F(G,\Gamma)$ is connected for every finite bridgeless multigraph $G$ and every finite
abelian group $\Gamma$ of order at least $3024$. The previous bound for all finite abelian groups, due to
Esperet, Hendrey, Lagoutte, Marseloo, Norin and Steiner, is a number with $694$ digits; for the cyclic
groups of prime order $p$ their bound is $p>2.26\cdot 10^{15}$. A theorem of an earlier paper of the author
covers every group that is not cyclic of prime-power order and whose order has a divisor $d$ with
$4\le d\le|\Gamma|/10$; from the order $100$ on, it leaves only the cyclic groups whose order is a prime
power, twice a prime or three times a prime. For a cyclic factor $\mathbb{Z}_n$ we use units of
$\mathbb{Z}_n$ as scales, and we average over a set of scales that is generated by good units. Counts of
the bad units settle the orders from $3999$ on, and a finite arithmetic certificate with $230$ rows
settles the orders from $3024$ to $3998$.
\end{abstract}

\maketitle

\section{Introduction}\label{b0:sec}

Let $G$ be a finite multigraph and $\Gam$ a finite abelian group. A $\Gam$-flow of $G$ is nowhere zero if
no edge has the value $0$. The graph $\Fl(G,\Gam)$ has the nowhere-zero $\Gam$-flows of $G$ as its
vertices; two flows are adjacent if the support of their difference is a cycle of $G$. This graph is
studied by Esperet, Hendrey, Lagoutte, Marseloo, Norin and Steiner in~\cite{EHLMNS}. A multigraph with a
bridge has no nowhere-zero flow. The question is: for which groups $\Gam$ is $\Fl(G,\Gam)$ connected for
every bridgeless $G$? The exact definitions are in Section~\ref{b1:sec}.

\subsection*{New results}
\begin{itemize}
\item \emph{Every finite abelian group of order at least $3024$} \textup{(}Theorem~\ref{b0:main}\textup{)}:
  $\Fl(G,\Gam)$ is connected for every finite bridgeless multigraph $G$. This improves the bound of
  \cite[Theorem~6.23]{EHLMNS}, a number with $694$ digits, to $3024$. For $4$-edge-connected graphs,
  Cranston, Li, Su, Wang and Xu~\cite[Theorem~6.1]{CLSWX} have every abelian group of order at least
  $5{,}251{,}339$.
\item \emph{Cyclic groups of prime order} \textup{(}a case of Theorem~\ref{b0:main}\textup{)}:
  $\Fl(G,\Z_p)$ is connected for every finite bridgeless multigraph $G$ and every prime $p\ge 3024$. The
  bound of~\cite[Corollary~6.19]{EHLMNS} for these groups is $p>2.26\cdot 10^{15}$.
\end{itemize}
Theorem~\ref{b0:G10} below is not new: it is \Aref{thm:G10}, and it is stated here because the proofs
use it.

\begin{theorem}[Every group of order at least $3024$]\label{b0:main}
Let $\Gam$ be a finite abelian group of order at least $3024$. Then $\Fl(G,\Gam)$ is connected for every
finite bridgeless multigraph $G$. Loops are allowed, and $G$ need not be connected.
\end{theorem}

\begin{theorem}[A subgroup of index at least $10$]\label{b0:G10}
Let $\Gam$ be a finite abelian group that is not cyclic of prime-power order, and let $|\Gam|$ have a
divisor $d$ with $4\le d\le|\Gam|/10$. Then $\Fl(G,\Gam)$ is connected for every finite bridgeless
multigraph $G$ \textup{(}loops allowed\textup{)}.
\end{theorem}

Theorem~\ref{b0:G10} is \Aref{thm:G10}; Part~I of~\cite{A} is mainly about integer flows. It
is stated here because the present paper rests on it. It follows from the master theorem of~\cite{A} and
from an averaging lemma of~\cite{A}; Section~\ref{b1:proofG10} gives these few lines. All statements
of~\cite{A} that this paper uses are listed in Section~\ref{b1:quoted}.

\subsection*{Small groups}
The least orders of groups in Theorem~\ref{b0:G10} are $40$, $44$, $48$ and $50$. Corollary~\ref{b10:small}
lists the $29$ orders below $100$: for each of them every abelian group of this order is reached, except
the cyclic group $\Z_{64}$. One of the groups is $(\Z_2)^{6}$. From the order $100$ on,
Theorem~\ref{b0:G10} reaches every abelian group, except the cyclic groups whose order is a prime power,
twice a prime or three times a prime \textup{(}Corollary~\ref{b8:coarse}\textup{)}.

\subsection*{A cyclic factor}
The cyclic groups $\Z_n$ that are left need another method. It works for a group $\Z_n\times A'$ with any
finite abelian group $A'$. Let $S_0$ be the set of the classes of $-27,\dots,27$ in $\Z_n$. A unit $c$
of $\Z_n$ is used as a \emph{scale}: a flow $f$ is replaced by $cf$. A unit is \emph{bad} if $cu=w$ in
$\Z_n$ for some integers $u$, $w$ with $1\le|u|,|w|\le 54$, and \emph{good} otherwise; $M$ is the group
that the good units generate. A \emph{scale set} is a non-empty set $M_0$ of elements of $M$ such that,
for every $z\ne 0$, at most one ninth of the elements $c$ of $M_0$ have $cz$ in $S_0$
\textup{(}Definitions~\ref{b3:def} and~\ref{b4:scaleset}\textup{)}. The central statement is
Theorem~\ref{b5:product}: if $n\ge 109$ and a scale set exists, then $\Fl(G,\Z_n\times A')$ is connected
for every $A'$ and every bridgeless $G$. Its proof is in Sections~\ref{b2:sec}--\ref{b5:sec}. The scale
set gives a scale under which a flow avoids $S_0$ on eight ninths of the edges
\textup{(}Lemma~\ref{b4:scale}\textup{)}. An induction on the graph then leads to a flow that avoids
$S_0$ on all edges \textup{(}Lemma~\ref{b4:G4}\textup{)}; on the way the scale changes by good units
only. Such flows are joined through integer flows \textup{(}Lemma~\ref{b2:middle}\textup{)}.

Corollary~\ref{b6:criteria} turns this into criteria. $M$ itself is a scale set if $|M|\ge 486$; if
$n=2p$ and $|M|\ge 252$; or if $n=3p$ and $|M|\ge 324$. Counts of the bad units
\textup{(}Lemma~\ref{b3:bad}\textup{)} and the fact that the index of $M$ is an integer give these criteria
for every prime $n\ge 3999$, for $n=2p$ with $p\ge 2000$, for $n=3p$ with $p\ge 1333$, and for every prime
power $n\ge 4091$ \textup{(}Section~\ref{b7:sec}\textup{)}. With Corollary~\ref{b8:coarse} this proves
Theorem~\ref{b0:main} for the orders from $3999$ on \textup{(}Proposition~\ref{b8:3999}\textup{)}.

\subsection*{The orders from 3024 to 3998}
In this interval $231$ orders are a prime power, twice a prime or three times a prime. For $230$ of them
a table gives a good unit and its exact order in $\units{n}$; the order is at least $486$, $252$ or $324$
\textup{(}Table~\ref{bapp:table} in the appendix\textup{)}. The table is a part of the proof. It is a
list of equations of integers, and Section~\ref{bapp:procedure} gives a procedure that checks it. For the
order $3062$ the proof uses a scale set with $90$ elements \textup{(}Proposition~\ref{b9:3062}\textup{)}.

\subsection*{The boundary}
For $55\le n\le 3024$ no unit of $\Z_n$ is good \textup{(}Proposition~\ref{b11:nogood}\textup{)}. So
$3024$ is the end of this method. It is not a counterexample: Remark~\ref{b11:residual} lists the groups
of smaller order that the theorems of this paper do not reach.

\subsection*{Comparison}
The numbers in this paragraph are those that the two cited papers state; no claim is made on other
literature. In~\cite{EHLMNS}, $\Fl(G,\Z_p\times A')$ is connected if $p>27q^{8}+28$ for some $q\ge 55$
that is coprime to $p$ \cite[Corollary~6.19]{EHLMNS}; so $p>27\cdot 55^{8}+28\approx 2.26\cdot 10^{15}$. For all abelian groups the
bound of \cite[Theorem~6.23]{EHLMNS} is $|\Gam|\ge(56^{8}\cdot 27+28)^{45}+1$, a number with $694$ digits.
For a small group, \cite[Theorem~6.15]{EHLMNS} has $(\Z_2)^{8}$, of order $256$, and the paper asks whether
this cardinality can be improved; see Remark~\ref{b10:Z28}. Cranston, Li, Su, Wang and
Xu~\cite{CLSWX} have all abelian groups of order at least $5{,}251{,}339$ for $4$-edge-connected graphs.
Here the bound is $3024$ for all bridgeless multigraphs, and the least order of a group is $40$.

The proof for a cyclic factor follows the plan of \cite[Section~6]{EHLMNS}. The extraction of a good
subgraph, the bounded avoidance, the signed cycle decomposition and the middle band
\textup{(}Lemmas~\ref{b1:extraction}, \ref{b1:bounded}, \ref{b1:cycledec} and~\ref{b2:middle}\textup{)}
are \cite[Lemma~6.1, Corollary~6.10, Lemma~2.2, Lemma~6.18]{EHLMNS}. The difference is in the scales.
In~\cite{EHLMNS} the scales are the nine powers $q^{0},\dots,q^{8}$ of one number $q$. Here every unit of
$\Z_n$ is a scale, two scales can follow each other if their ratio is good \textup{(}Lemma~\ref{b3:G1}\textup{)},
and the average is taken over a scale set.

\subsection*{What is not claimed}
All statements of this paper are about group flows. Integer flows are the subject of~\cite{A}. There the
graph on the integer flows $F$ of $G$ with $1\le|F(e)|\le k-1$ for every edge $e$ is shown to be connected
for every finite bridgeless loopless multigraph $G$, for $k=40$, $k=48$ and every multiple $k$ of $4$ with
$k\ge 52$ \Aref{thm:bases}. The present paper adds nothing on integer flows. It gives no graph $G$ with a
disconnected $\Fl(G,\Gam)$, and it does not claim that the numbers $3024$ and $40$ are best possible.

\subsection*{The sections}
Section~\ref{b1:sec}: conventions, the statements that are quoted, the proof of Theorem~\ref{b0:G10}, and
three tools. Sections~\ref{b2:sec}--\ref{b6:sec}: the cyclic factor. Section~\ref{b7:sec}: primes, twice
primes, three times primes and prime powers. Section~\ref{b8:sec}: the coarse classification and the
orders from $3999$ on. Section~\ref{b9:sec}: the orders from $3024$ to $3998$ and the proof of
Theorem~\ref{b0:main}. Section~\ref{b10:sec}: small groups. Section~\ref{b11:sec}: the boundary of the
method. The appendix has the table and the procedure that checks it.

\section{Conventions and tools}\label{b1:sec}

\subsection{Conventions}\label{b1:conventions}

Graphs are finite multigraphs with a fixed reference orientation. Loops are allowed, unless the graph is
called loopless; a loop is a cycle of length~$1$. Groups are finite abelian groups. For a cycle $C$ with a
direction, $\chi_C$ is its signed indicator. For a group $\Gam$, a \emph{$\Gam$-flow} of $G$ is a map
$E(G)\to\Gam$ with conservation at every vertex; it is \emph{nowhere zero} if no value is $0$. An
\emph{integer flow} of $G$ is a map $E(G)\to\Z$ with conservation at every vertex.

Conservation at a vertex $v$ says: the sum of the values on the edges with head $v$ is equal to the sum of
the values on the edges with tail $v$. A loop at $v$ is in both sums. The \emph{support} $\supp(x)$ of a
map $x$ on $E(G)$ is the set of the edges $e$ with $x(e)\ne 0$. If the reference orientation of an edge is
reversed and the value of every flow on this edge is replaced by its negative, then flows stay flows. No
statement of this paper depends on the reference orientation.

$\Fl(G,\Gam)$ is the graph on the nowhere-zero $\Gam$-flows of $G$; two flows are adjacent if their
difference is $\lambda\chi_C$ for a cycle $C$ of $G$ and $\lambda\ne 0$ \textup{(}a \emph{move}\textup{)}.
Two nowhere-zero $\Gam$-flows of $G$ are \emph{joined} if they are in one component of $\Fl(G,\Gam)$, that
is, if a sequence of moves leads from one to the other. A multigraph is \emph{bridgeless} if no edge is a
bridge; a multigraph with a nowhere-zero $\Gam$-flow is bridgeless. A bridgeless multigraph need not be
connected, and it can be without edges; then its only flow is the empty map.

An integer also stands for its class in $\Z_n$. $\varphi$ is Euler's function, and $\floor{x}$ is the
integer part of $x$. The letter $p$ is always a prime number.

\subsection{The statements that are quoted}\label{b1:quoted}

The proofs of this paper use one theorem of the literature, Theorem~\ref{b1:seymour}, and statements of the
paper~\cite{A} \textup{(}its Part~I\textup{)}, cited by their numbers there. This subsection is the
complete list of what is quoted, and the wording is the wording of~\cite{A}, shortened where a part of a
statement is not used. Standard facts on finite abelian groups are used without a reference: such a group is a
direct product of cyclic groups of prime-power order; it has a subgroup of every order that divides its
order; the order of a subgroup divides the order of the group; and the Chinese remainder theorem.

\begin{theorem}[Seymour \cite{Seymour}]\label{b1:seymour}
Every bridgeless multigraph $G$ has an integer flow $F_6$ with $1\le|F_6(e)|\le 5$ for every edge $e$.
\end{theorem}

\begin{definition}[Good subgraph \Aref{def:good}]\label{b1:good}
A \emph{good subgraph} of a multigraph is a subgraph $H$ of one of two kinds:
\begin{condlist}{(SUB)}
\item[\textup{(CYC)}] a cycle with at most $5$ edges and at least $2$ vertices;
\item[\textup{(SUB)}] a subdivision of a loopless $3$-edge-connected multigraph $H_0$ on at least two
  vertices, in which every edge of $H_0$ is replaced by a path with at most $3$ edges.
\end{condlist}
\end{definition}

\begin{lemma}[Extraction \Aref{lem:extraction}]\label{b1:extraction}
A loopless multigraph $G$ with $|V(G)|\ge 3$ and $|E(G)|>(4/3)\,|V(G)|-2$ contains a good subgraph.
\end{lemma}

The other statements of~\cite{A} are used in this section only. They are not numbered here.
\begin{condlist}{(A5)}
\item[\textup{(A1)}] \emph{Integer lifts} \Aref{lem:liftable}, part~(a). Let $k\ge 3$ and
  let $G$ be a loopless multigraph. Every nowhere-zero $\Z_k$-flow $f$ of $G$ has an integer lift: an
  integer flow $F$ of $G$ with $F(e)=f(e)$ modulo $k$ and $1\le|F(e)|\le k-1$ for every edge $e$.
\item[\textup{(A2)}] \emph{Threads, the auxiliary graph, frames, lists} \Aref{def:threads},
  \Aref{def:frame}, \Aref{def:official}, \Aref{def:lists}. Let $H$ be a subdivision as in
  Definition~\ref{b1:good}~(SUB), and let $A$ be an abelian group. For an edge $t$ of $H_0$, the path
  $\thr{t}$ of $H$ that replaces $t$ is the \emph{thread} of $t$; it has $\len(t)\in\{1,2,3\}$ edges. Every
  thread is directed as a path; its edges and the edge $t$ have this direction as reference orientation.
  There is a graph $Q$, the \emph{auxiliary graph} of $H$. It is a disjoint union of connected graphs
  $Q_b$. Every edge of $H_0$ is an edge of $Q$ \textup{(}an \emph{original} edge\textup{)}; the other
  edges of $Q$ are the \emph{expansion} edges. For an $A$-flow $Y$ of $Q$, $\pi(Y)$ is the $A$-flow of $H$
  that has the value $Y(t)$ on every edge of $\thr{t}$, for every original edge $t$. Every $H$ has a
  \emph{frame}. In a frame, every edge of $Q$ is blue or red; the blue edges form a spanning tree $T_b$ of
  every $Q_b$; the set of the blue edges is the disjoint union of pairs $N_i=\{e_i,f_i\}$, $1\le i\le s$;
  and every pair $N_i$ has its \emph{official cycle} $C_i$, a directed cycle of $Q$. A \emph{list
  assignment} $\Lam$ gives every blue edge $t$ of $Q$ a set $\Lam(t)$ of elements of $A$, with $\Lam(t)$
  empty for every expansion edge. $\PL{\Lam}$ is the set of the $A$-flows $Y$ of $Q$ with
  $Y(t)\notin\Lam(t)$ for every blue edge $t$.
\item[\textup{(A3)}] \emph{Reverse choice} \Aref{lem:reverse}, part~(a). Let a frame of $H$
  and a list assignment $\Lam$ be given. If $|\Lam(e_i)|+|\Lam(f_i)|<|A|$ for every $i$, then for every
  $A$-flow $Y_0$ of $Q$ there are $x_1,\dots,x_s$ in $A$ with
  $Y_0+x_1\chi_{C_1}+\dots+x_s\chi_{C_s}$ in $\PL{\Lam}$.
\item[\textup{(A4)}] \emph{Corollary~\textup{(i)} of Theorem~M} \Aref{cor:i}. Its words are defined
  in \Aref{def:stepsystem} and in \Aref{def:conditions}. Let $\Gam$ be a finite abelian group, $B$ a subgroup,
  $A=\Gam/B$, and $x\mapsto\quo{x}$ the quotient map. A \emph{step system} is a set $\Sig$ of non-zero
  elements of $\Gam$ with $\Sig=-\Sig$. Put $\SigB=\Sig\cap B$ and
  $\SigA=\{\quo{\lambda}:\lambda\in\Sig\}\setminus\{0\}$. Two $\Gam$-flows are \emph{$\Sig$-joined} if a
  sequence of moves $\lambda\chi_C$ with $\lambda$ in $\Sig$ leads from one to the other. For a
  $\Gam$-flow $f$, $\quo{f}$ is the $A$-flow with the values $\quo{f(e)}$. The four conditions are:
  \begin{condlist}{(R3$^*$)}
  \item[\RI] For every set $X$ of at most $6$ elements of $A$, any two elements of $A\setminus X$ are joined
    by a walk in $A\setminus X$ all of whose steps are in $\SigA$.
  \item[\RII] For every set $X$ of at most $2$ elements of $B$, any two elements of $B\setminus X$ are
    joined by a walk in $B\setminus X$ all of whose steps are in $\SigB$.
  \item[\RIII] Any two non-zero elements of $\Gam$ are joined by a walk in $\Gam\setminus\{0\}$ all of
    whose steps are in $\Sig$.
  \item[\AVpp] For every loopless $3$-edge-connected multigraph $G$ with at least two vertices, every
    nowhere-zero $\Gam$-flow of $G$ is $\Sig$-joined to a nowhere-zero $\Gam$-flow $f'$ such that the
    multigraph $(V(G),\supp(\quo{f'}))$ contains a good subgraph.
  \end{condlist}
  The statement: let $|A|\ge 10$ and $|B|\ge 4$, and let $\Sig$ be a step system with \RI, \RII, \RIII{}
  and \AVpp. Then any two nowhere-zero $\Gam$-flows of a bridgeless multigraph \textup{(}loops
  allowed\textup{)} are $\Sig$-joined, and $\Fl(G,\Gam)$ is connected for every finite bridgeless
  multigraph $G$.
\item[\textup{(A5)}] \emph{Lemma~AVG} \Aref{lem:AVG}. Let $\Gam=\Gam_1\times\Gam_2$ with both
  factors non-trivial, and let $B$ be a subgroup of $\Gam$ with $(|B|-1)/(|\Gam|-1)<1/9$ \textup{(}true
  for every subgroup of index at least $9$\textup{)}. Let $\Sig$ be a step system that contains a set of
  generators of $\Gam_1\times 0$ and a set of generators of $0\times\Gam_2$. Then \AVpp{} holds.
  \textup{(}$B$ need not be a direct factor.\textup{)}
\end{condlist}
Theorem~\ref{b0:G10} is also a theorem of~\cite{A}, namely \Aref{thm:G10}. It follows from \textup{(A4)}
and \textup{(A5)} in a few lines, which are given in Section~\ref{b1:proofG10}. Two remarks,
Remark~\ref{b10:rem64} and Remark~\ref{b11:residual}, mention \Aref{thm:bases} and \Aref{thm:Z}; no proof
of this paper uses them.

\subsection{The group theorem for a subgroup of index at least \texorpdfstring{$10$}{10}}\label{b1:proofG10}

\begin{proof}[Proof of Theorem~\textup{\ref{b0:G10}}]
The group $\Gam$ is a direct product of cyclic groups of prime-power order. It is not cyclic of prime-power
order, and it is not trivial, because $|\Gam|\ge 10\,d\ge 40$. So there are at least two factors, and
$\Gam=\Gam_1\times\Gam_2$ with both factors non-trivial. Let $B$ be a subgroup of $\Gam$ of order $d$, and
$A=\Gam/B$. Then $|B|=d\ge 4$ and $|A|=|\Gam|/d\ge 10$.

Put $\Sig=\Gam\setminus\{0\}$. This is a step system. A move of $\Fl(G,\Gam)$ is a move $\lambda\chi_C$
with $\lambda$ in $\Sig$; so two flows are $\Sig$-joined if and only if they are joined. Here
$\SigB=B\setminus\{0\}$, and $\SigA=A\setminus\{0\}$, because every non-zero element of $A$ is the class of
a non-zero element of $\Gam$. The hypotheses of \textup{(A4)} hold:
\begin{condlist}{(R3$^*$)}
\item[\RI] Let $x\ne y$ be elements of $A\setminus X$. Then $y-x$ is in $\SigA$: a walk with one step.
\item[\RII] The same in $B\setminus X$, with $\SigB$.
\item[\RIII] The same in $\Gam\setminus\{0\}$, with $\Sig$.
\item[\AVpp] By \textup{(A5)}. The index of $B$ is $|A|\ge 10$. The set $\Sig$ contains all non-zero
  elements of $\Gam_1\times 0$ and of $0\times\Gam_2$; they generate these two groups.
\end{condlist}
So \textup{(A4)} says that $\Fl(G,\Gam)$ is connected for every finite bridgeless multigraph $G$.
\end{proof}

\subsection{Cycle decomposition and integer lifts}\label{b1:cyclesec}

\begin{lemma}[Cycle decomposition]\label{b1:cycledec}
Let $G$ be a multigraph.
\begin{condlist}{(a)}
\item[\textup{(a)}] Every $\Gam$-flow of $G$ is a sum $\lambda_1\chi_{C_1}+\dots+\lambda_r\chi_{C_r}$ with
  cycles $C_j$ of $G$ and non-zero elements $\lambda_j$ of $\Gam$ \textup{(}$r\ge 0$\textup{)}.
\item[\textup{(b)}] Every integer flow $h$ of $G$ is a sum $\chi_{O_1}+\dots+\chi_{O_r}$ with directed
  cycles $O_j$ of $G$ \textup{(}$r\ge 0$\textup{)} such that every partial sum
  $h_j=\chi_{O_1}+\dots+\chi_{O_j}$ has $h_j(e)$ between $0$ and $h(e)$ for every edge $e$: $0\le
  h_j(e)\le h(e)$ or $h(e)\le h_j(e)\le 0$.
\end{condlist}
\end{lemma}

\begin{proof}
\textup{(a)} Let $h$ be a $\Gam$-flow of $G$. Let $T_0$ be a spanning forest of $G$: a spanning tree in
every component. For an edge $e$ outside $T_0$ let $C_e$ be the cycle that consists of $e$ and of the path
of $T_0$ between the two ends of $e$, directed along $e$. \textup{(}If $e$ is a loop, $C_e$ is this
loop.\textup{)} The cycle $C_e$ contains no other edge outside $T_0$, and $\chi_{C_e}(e)=1$. So the
$\Gam$-flow
\[
  h'=h-\sum_{e\notin E(T_0)}h(e)\,\chi_{C_e}
\]
is $0$ on every edge outside $T_0$. Suppose that $h'\ne 0$. The edges with $h'\ne 0$ form a forest with at
least one edge. It has a vertex that meets exactly one of these edges. Conservation at this vertex says
that $h'$ is $0$ on this edge, a contradiction. So $h'=0$, and $h$ is the sum of the flows
$h(e)\chi_{C_e}$ with $h(e)\ne 0$.

\textup{(b)} Reverse the reference orientation of every edge $e$ with $h(e)<0$. Then $h\ge 0$, and the
claim is: $h$ is a sum of signed indicators of directed cycles that pass all their edges forward. We prove
this by induction on $\sum_e h(e)$. If the sum is $0$, take $r=0$. Otherwise some edge has a positive
value. If a loop has a positive value, let $O$ be this loop, passed forward. If not, use conservation: at
every vertex the sum of $h$ over the edges that enter is equal to the sum over the edges that leave, and
the loops can be left out on both sides. So the head of an edge with a positive value is the tail of an
edge with a positive value. Start with an edge with a positive value and go on in this way. The walk does
not end, so it comes back to a vertex that it has seen. This gives a directed cycle $O$ that passes all
its edges forward, with $h>0$ on all its edges. Then $h-\chi_O$ is an integer flow with $h-\chi_O\ge 0$
and with a smaller sum. By induction it is a sum of signed indicators of directed cycles that pass their
edges forward. Add $\chi_O$.

So $h=\chi_{O_1}+\dots+\chi_{O_r}$, and for every edge $e$ all numbers $\chi_{O_j}(e)$ are $0$ or $1$.
Hence $0\le h_j(e)\le h(e)$. In the first reference orientation the values on the reversed edges have the
other sign; there $h(e)\le h_j(e)\le 0$.
\end{proof}

\begin{lemma}[Integer lifts that keep the zeros]\label{b1:lifting}
Let $k\ge 2$ and let $f$ be a $\Z_k$-flow of a multigraph $G$ \textup{(}loops allowed; zero values
allowed\textup{)}. Then $G$ has an integer flow $F$ with $F(e)=f(e)$ modulo $k$ and $|F(e)|\le k-1$ for every
edge $e$, and $F(e)=0$ for every edge $e$ with $f(e)=0$.
\end{lemma}

\begin{proof}
\emph{Let $k\ge 3$.} Let $G'$ be the multigraph with the vertex set $V(G)$ whose edges are the edges $e$
of $G$ that are not loops and have $f(e)\ne 0$. A loop adds nothing to the two sums of the conservation
condition, taken together, and an edge with the value $0$ adds nothing. So the restriction $f'$ of $f$ to
$E(G')$ is a $\Z_k$-flow of $G'$. It is nowhere zero, and $G'$ is loopless. By \textup{(A1)} there is an
integer flow $F'$ of $G'$ with $F'(e)=f'(e)$ modulo $k$ and $1\le|F'(e)|\le k-1$ for every edge $e$ of
$G'$. Let $F$ be equal to $F'$ on $E(G')$. Put $F(e)=0$ if $f(e)=0$. For a loop $e$ with $f(e)\ne 0$ let
$F(e)$ be the integer in $\{1,\dots,k-1\}$ in the class $f(e)$. For the same reason as before, $F$ is an
integer flow of $G$. It has the three properties.

\emph{Let $k=2$.} Let $f_4$ be the map $E(G)\to\Z_4$ with $f_4(e)=2$ if $f(e)\ne 0$ and $f_4(e)=0$ if
$f(e)=0$. At every vertex, the conservation condition of $f_4$ is twice the conservation condition of
$f$, read with the integers $0$ and $1$ in the place of the two classes modulo $2$. So $f_4$ is a
$\Z_4$-flow. By the case $k=4$ there is an integer flow $F_4$ of $G$ with $F_4(e)=f_4(e)$ modulo $4$,
$|F_4(e)|\le 3$, and $F_4(e)=0$ if $f(e)=0$. All values of $F_4$ are in $\{-2,0,2\}$. So $F=F_4/2$ is an
integer flow with values in $\{-1,0,1\}$, with $F(e)=f(e)$ modulo $2$, and with $F(e)=0$ if $f(e)=0$.
\end{proof}

\subsection{Bounded avoidance}\label{b1:boundedsec}

\begin{lemma}[Bounded avoidance]\label{b1:bounded}
Let $H$ be a multigraph that is a cycle with at most $5$ edges and at least $2$ vertices, or a subdivision
as in Definition~\textup{\ref{b1:good}~(SUB)}, and let $\psi\colon E(H)\to\Z$ be any map. Then $H$ has an
integer flow $h$ with $|h(e)|\le 27$ and $h(e)\ne\psi(e)$ for every edge $e$.
\end{lemma}

\begin{proof}
\emph{Let $H$ be a cycle.} Give it a direction. For an integer $x$, the map $x\chi_H$ is an integer flow of
$H$, and its value on an edge $e$ is $x$ or $-x$. So for every edge $e$ at most one integer $x$ has
$x\chi_H(e)=\psi(e)$. The cycle has at most $5$ edges, and $55$ integers $x$ have $|x|\le 27$. Take one of
them that is not excluded by an edge, and put $h=x\chi_H$.

\emph{Let $H$ be a subdivision.} We use the notation of \textup{(A2)}. We may assume that the reference
orientation of $H$ is that of \textup{(A2)}: if the orientation of an edge $e$ is reversed, replace
$\psi(e)$ by $-\psi(e)$. Let $A=\Z_{28}$, and let $A_0=\{0,7,14,21\}$ be its subgroup of order $4$.

\textup{(1)} \emph{The forbidden sets.} For an original edge $t$ of $Q$ let $\Phi(t)$ be the set of the
classes modulo $28$ of the integers $\psi(e)$, for the edges $e$ of the thread $\thr{t}$. So
$|\Phi(t)|\le\len(t)\le 3$. For an expansion edge $t$ let $\Phi(t)$ be empty.

\textup{(2)} \emph{The blue edges.} Fix a frame of $H$. For a blue edge $t$ put
$\Lam(t)=\Phi(t)+A_0=\{y+x : y\in\Phi(t),\ x\in A_0\}$. This is a list assignment, and
$|\Lam(t)|\le 3\cdot 4=12$. So $|\Lam(e_i)|+|\Lam(f_i)|\le 24<28=|A|$ for every $i$. By \textup{(A3)}, with
$Y_0=0$, there is an $A$-flow $Y$ of $Q$ with $Y(t)\notin\Phi(t)+A_0$ for every blue edge $t$.

\textup{(3)} \emph{The red edges.} Let $\eps$ be a red edge, in the component $Q_b$. It is not an edge of
the spanning tree $T_b$. Let $C'_\eps$ be the cycle of $Q_b$ that consists of $\eps$ and of the path of
$T_b$ between the two ends of $\eps$, directed along $\eps$. All its other edges are blue. Because
$|A_0|=4>|\Phi(\eps)|$, there is $x_\eps$ in $A_0$ with $Y(\eps)+x_\eps\notin\Phi(\eps)$. Put
\[
  Y'=Y+\sum_{\eps\text{ red}}x_\eps\,\chi_{C'_\eps}.
\]
This is an $A$-flow of $Q$. On a red edge $\eps$ it has the value $Y(\eps)+x_\eps$, which is not in
$\Phi(\eps)$. On a blue edge $t$ it has a value $Y(t)+x$ with $x$ in $A_0$, because $A_0$ is a subgroup. If
$Y(t)+x$ is in $\Phi(t)$, then $Y(t)$ is in $\Phi(t)-x$, a subset of $\Phi(t)+A_0$; this is false by
\textup{(2)}. So $Y'(t)\notin\Phi(t)$ for every edge $t$ of $Q$.

\textup{(4)} \emph{The flow of $H$.} The map $\pi(Y')$ is a $\Z_{28}$-flow of $H$. Let $e$ be an edge of
$H$, on the thread $\thr{t}$. Then $\pi(Y')(e)=Y'(t)$ is not in $\Phi(t)$, and the class of $\psi(e)$ is in
$\Phi(t)$. So $\pi(Y')(e)$ is not the class of $\psi(e)$.

\textup{(5)} \emph{The integer flow.} By Lemma~\ref{b1:lifting} with $k=28$, $H$ has an integer flow $h$
with $h(e)=\pi(Y')(e)$ modulo $28$ and $|h(e)|\le 27$ for every edge $e$. If $h(e)=\psi(e)$ for some edge
$e$, then $\pi(Y')(e)$ is the class of $\psi(e)$. By \textup{(4)} this is false.
\end{proof}

\section{The middle band}\label{b2:sec}

This section has one lemma on integer flows. It joins an integer flow whose non-zero values are not near $0$
and not near $\pm n$ to seven times a fixed flow with values of size at most $5$. The lemma is used once, in
the proof of Theorem~\ref{b5:product}.

\begin{lemma}[Middle band]\label{b2:middle}
Let $n\ge 36$. Let $G$ be a multigraph \textup{(}loops allowed\textup{)}, $F_6$ an integer flow of $G$ with
$1\le|F_6(e)|\le 5$ for every edge $e$, and $E_1$ a set of edges of $G$. Let $F$ be an integer flow of $G$
with
\[
  F(e)=0\ \text{ for } e\notin E_1,\qquad 11\le|F(e)|\le n-11\ \text{ for } e\in E_1 .
\]
Then there are integer flows $F=F^0,F^1,\dots,F^r=7F_6$ of $G$ such that
\begin{condlist}{(iii)}
\item[\textup{(i)}] every difference $F^j-F^{j-1}$ is $\chi_C$ or $6\chi_C$ for a directed cycle $C$ of
  $G$;
\item[\textup{(ii)}] $|F^j(e)|\le n-1$ for every $j$ and every edge $e$;
\item[\textup{(iii)}] $F^j(e)\ne 0$ for every $j$ and every edge $e$ in $E_1$.
\end{condlist}
\end{lemma}

\begin{proof}
The classes modulo $6$ of the values of $F$ form a $\Z_6$-flow of $G$. By Lemma~\ref{b1:lifting} with
$k=6$ there is an integer flow $\rho$ of $G$ with
\[
  \rho(e)=F(e)\ \text{modulo } 6,\qquad |\rho(e)|\le 5,\qquad \rho(e)=0\ \text{ if $6$ divides } F(e),
\]
for every edge $e$. Put $g=(F-\rho)/6$. All values of $F-\rho$ are divisible by $6$, so $g$ is an integer
flow of $G$. For an edge $e$ outside $E_1$ we have $F(e)=0$, so $\rho(e)=0$ and $g(e)=0$. For an edge $e$
in $E_1$,
\begin{equation}\label{b2:eq:g}\tag{$\ast$}
  6\ =\ 11-5\ \le\ |F(e)|-|\rho(e)|\ \le\ |6g(e)|\ \le\ |F(e)|+|\rho(e)|\ \le\ n-11+5\ =\ n-6 .
\end{equation}
Since $n\ge 36$, the bound $|6g(e)|\le n-6$ holds for every edge $e$ of $G$.

\pfstep{1}{from $F=6g+\rho$ to $6g+F_6$}
By Lemma~\ref{b1:cycledec}~(b) for the integer flow $F_6-\rho$, there are directed cycles $O_1,\dots,O_r$ of
$G$ with $F_6-\rho=\chi_{O_1}+\dots+\chi_{O_r}$, such that every partial sum is, on every edge, between $0$
and the value of $F_6-\rho$. Put $\rho_j=\rho+\chi_{O_1}+\dots+\chi_{O_j}$ for $0\le j\le r$. Then
$\rho_0=\rho$, $\rho_r=F_6$, and $\rho_j(e)$ is between $\rho(e)$ and $F_6(e)$; so $|\rho_j(e)|\le 5$ for
every edge $e$. The integer flows $6g+\rho_j$, $0\le j\le r$, have these properties.
\begin{condlist}{(1c)}
\item[\textup{(1a)}] The first one is $6g+\rho=F$, the last one is $6g+F_6$, and
  $(6g+\rho_j)-(6g+\rho_{j-1})=\chi_{O_j}$.
\item[\textup{(1b)}] For $e$ in $E_1$: by~\eqref{b2:eq:g}, $|6g(e)+\rho_j(e)|\ge 6-5=1$ and
  $|6g(e)+\rho_j(e)|\le n-6+5=n-1$.
\item[\textup{(1c)}] For $e$ outside $E_1$: $6g(e)+\rho_j(e)=\rho_j(e)$, of absolute value at most
  $5\le n-1$.
\end{condlist}

\pfstep{2}{from $6g+F_6$ to $7F_6$}
By Lemma~\ref{b1:cycledec}~(b) for the integer flow $F_6-g$, there are directed cycles
$O'_1,\dots,O'_{r'}$ of $G$ with $F_6-g=\chi_{O'_1}+\dots+\chi_{O'_{r'}}$ and partial sums between $0$ and
the value of $F_6-g$. Put $g_j=g+\chi_{O'_1}+\dots+\chi_{O'_j}$ for $0\le j\le r'$. Then $g_0=g$,
$g_{r'}=F_6$, and $g_j(e)$ is between $g(e)$ and $F_6(e)$; so $|g_j(e)|\le\max\{|g(e)|,5\}$ for every edge
$e$. The integer flows $6g_j+F_6$, $0\le j\le r'$, have these properties.
\begin{condlist}{(2c)}
\item[\textup{(2a)}] The first one is $6g+F_6$, the last one is $6F_6+F_6=7F_6$, and
  $(6g_j+F_6)-(6g_{j-1}+F_6)=6\chi_{O'_j}$.
\item[\textup{(2b)}] No value is $0$: $6g_j(e)$ is divisible by $6$, and $F_6(e)$ is not, because
  $1\le|F_6(e)|\le 5$.
\item[\textup{(2c)}] For every edge $e$: $|6g_j(e)|\le\max\{|6g(e)|,30\}\le\max\{n-6,30\}=n-6$, because
  $n\ge 36$. So $|6g_j(e)+F_6(e)|\le n-6+5=n-1$.
\end{condlist}

The flows of Step~1 followed by the flows of Step~2 are the sequence $F^0,F^1,\dots$ of the lemma:
\textup{(i)} is (1a) and (2a); \textup{(ii)} is (1b), (1c) and (2c); \textup{(iii)} is (1b) and (2b).
\end{proof}

\section{Good units and the number of the bad units}\label{b3:sec}

In this section $n\ge 55$ is an integer. $\units{n}$ is the group of the units of $\Z_n$; it has
$\varphi(n)$ elements. An integer also stands for its class in $\Z_n$.

\begin{definition}[The set $S_0$; bad and good units]\label{b3:def}
$S_0=\{-27,\dots,27\}$ is the set of the classes in $\Z_n$ of the integers $-27,\dots,27$. It has $55$
elements, because $n\ge 55$, and $S_0=-S_0$. A $\Z_n$-flow $f$ of a multigraph is \emph{$S_0$-free} if
$f(e)\notin S_0$ for every edge $e$; such a flow is nowhere zero.

A unit $c$ of $\Z_n$ is \emph{bad} if $cu=w$ in $\Z_n$ for some integers $u$, $w$ with $1\le|u|\le 54$ and
$1\le|w|\le 54$. Otherwise $c$ is \emph{good}. $K$ is the set of the good units, $M$ is the subgroup of
$\units{n}$ that $K$ generates \textup{(}$M=\{1\}$ if $K$ is empty\textup{)}, and $\Bad(n)$ is the number
of the bad units of $\Z_n$.
\end{definition}

\begin{remark}\label{b3:sym}
The equation $cu=w$ is the same as $c^{-1}w=u$, and the same as $(-c)u=-w$. So $c$ is bad if and only if
$c^{-1}$ is bad, and if and only if $-c$ is bad: $K=K^{-1}=-K$. Hence every element of $M$ is a product
$\kappa_1\kappa_2\cdots\kappa_r$ of elements of $K$ \textup{(}$r\ge 0$; the empty product is
$1$\textup{)}. And $|M|\ge|K|=\varphi(n)-\Bad(n)$.
\end{remark}

\begin{lemma}[At most one bad correction]\label{b3:G1}
Let $c$, $c'$ be units of $\Z_n$ such that $c'c^{-1}$ is good, and let $x$ be an element of $\Z_n$. Then at
most one integer $y$ with $|y|\le 27$ has $c'(x+c^{-1}y)$ in $S_0$.
\end{lemma}

\begin{proof}
Put $\kappa=c'c^{-1}$, so $c'(x+c^{-1}y)=c'x+\kappa y$. Let $y_1\ne y_2$ be two integers with
$|y_1|,|y_2|\le 27$ and $c'x+\kappa y_1$, $c'x+\kappa y_2$ in $S_0$. So there are integers $w_1$, $w_2$
with $|w_1|,|w_2|\le 27$ and $c'x+\kappa y_1=w_1$, $c'x+\kappa y_2=w_2$ in $\Z_n$. Subtract:
\[
  \kappa\,(y_1-y_2)=w_1-w_2\quad\text{in } \Z_n .
\]
Here $u=y_1-y_2$ is an integer with $1\le|u|\le 54$, and $w=w_1-w_2$ is an integer with $|w|\le 54$. If
$w=0$, then $\kappa u=0$ in $\Z_n$, so $u=0$ in $\Z_n$, because $\kappa$ is a unit; this is false, because
$1\le|u|\le 54<n$. So $1\le|w|\le 54$, and $\kappa$ is bad. This contradicts the hypothesis.
\end{proof}

\begin{lemma}[Explicit good units]\label{b3:G5}
Let $c$ be an integer with $|c|\ge 55$, $\gcd(c,n)=1$ and $n>54\,|c|+54$. Then the class of $c$ is a good
unit of $\Z_n$.
\end{lemma}

\begin{proof}
Let $u$, $w$ be integers with $1\le|u|\le 54$ and $1\le|w|\le 54$. Then $|cu|\ge 55>|w|$, so
$cu-w\ne 0$, and $|cu-w|\le 54\,|c|+54<n$. So $n$ does not divide $cu-w$.
\end{proof}

\smallskip
The bounds for $\Bad(n)$ use counts of coprime pairs. For an integer $x\ge 1$ let $\pairs(x)$ be the number
of the ordered pairs $(u,w)$ of integers with $1\le u,w\le x$ and $\gcd(u,w)=1$. For a prime $q$ let
$\pairs_q(x)$ be the number of those pairs in which neither $u$ nor $w$ is divisible by $q$.

\begin{lemma}[Coprime pairs]\label{b3:pairs}
\begin{gather*}
  \pairs(18)=203,\qquad \pairs(27)=459,\qquad \pairs(54)=1799,\\
  \pairs_2(27)=155,\qquad \pairs_2(54)=595,\qquad \pairs_3(18)=99,\qquad \pairs_3(54)=893 .
\end{gather*}
\end{lemma}

\begin{proof}
\emph{The numbers $\pairs(x)$.} For a fixed $w$, exactly $\varphi(w)$ integers $u$ with $1\le u\le w$ are
coprime to $w$. So $\sum_{w\le x}\varphi(w)$ pairs have $u\le w$, and as many have $u\ge w$. The only pair
with $u=w$ is $(1,1)$. So $\pairs(x)=2\sum_{w\le x}\varphi(w)-1$. The values of Euler's function
$\varphi(j)$ for $1\le j\le 54$, with their sums over nine numbers in a row, are:
\begin{center}
\small
\begin{tabular}{@{}llrr@{}}
\hline
$j$ & $\varphi(j)$ & sum & sum over the odd $j$\\
\hline
$1,\dots,9$ & $1,\ 1,\ 2,\ 2,\ 4,\ 2,\ 6,\ 4,\ 6$ & $28$ & $19$\\
$10,\dots,18$ & $4,\ 10,\ 4,\ 12,\ 6,\ 8,\ 8,\ 16,\ 6$ & $74$ & $46$\\
$19,\dots,27$ & $18,\ 8,\ 12,\ 10,\ 22,\ 8,\ 20,\ 12,\ 18$ & $128$ & $90$\\
$28,\dots,36$ & $12,\ 28,\ 8,\ 30,\ 16,\ 20,\ 16,\ 24,\ 12$ & $166$ & $102$\\
$37,\dots,45$ & $36,\ 18,\ 24,\ 16,\ 40,\ 12,\ 42,\ 20,\ 24$ & $232$ & $166$\\
$46,\dots,54$ & $22,\ 46,\ 16,\ 42,\ 20,\ 32,\ 24,\ 52,\ 18$ & $272$ & $172$\\
\hline
\end{tabular}
\end{center}
So $\sum_{w\le 18}\varphi(w)=28+74=102$, $\sum_{w\le 27}\varphi(w)=102+128=230$ and
$\sum_{w\le 54}\varphi(w)=230+166+232+272=900$. Hence $\pairs(18)=203$, $\pairs(27)=459$,
$\pairs(54)=1799$.

\emph{The numbers $\pairs_2(x)$.} Let $w>1$ be odd. The map $u\mapsto w-u$ permutes the integers $u$ with
$1\le u<w$ that are coprime to $w$, and it changes the parity. So exactly $\varphi(w)/2$ of them are odd.
Hence the number of the pairs $(u,w)$ of odd coprime integers with $u<w$ and a fixed $w$ is $\varphi(w)/2$,
and the same holds with $u$ and $w$ exchanged. With the pair $(1,1)$ this gives
$\pairs_2(x)=\sum\varphi(w)$, the sum over the odd $w\le x$. By the last column of the table,
$\pairs_2(27)=19+46+90=155$ and $\pairs_2(54)=155+102+166+172=595$.

\emph{The numbers $\pairs_3(x)$.} In a coprime pair at most one entry is divisible by $3$. Let $\eta(x)$ be
the number of the pairs $(u,w)$ with $1\le u,w\le x$, $\gcd(u,w)=1$ and $3\mid u$. Then
$\pairs_3(x)=\pairs(x)-2\,\eta(x)$. For a fixed $u$, the number of the integers $w\le x$ that are coprime
to $u$ depends only on the set of the primes that divide $u$; inclusion and exclusion gives it. For $x=18$:
\[
  \{3\}\colon\ 18-6=12;\qquad \{2,3\}\colon\ 18-9-6+3=6;\qquad \{3,5\}\colon\ 18-6-3+1=10 .
\]
The multiples of $3$ up to $18$ are $3$, $9$ \textup{(}set $\{3\}$\textup{)}, $6$, $12$, $18$
\textup{(}set $\{2,3\}$\textup{)} and $15$ \textup{(}set $\{3,5\}$\textup{)}. So
$\eta(18)=2\cdot 12+3\cdot 6+10=52$ and $\pairs_3(18)=203-104=99$. For $x=54$:
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\hline
primes of $u$ & the multiples $u\le 54$ of $3$ & number of $w\le 54$ coprime to $u$\\
\hline
$\{3\}$ & $3$, $9$, $27$ & $54-18=36$\\
$\{2,3\}$ & $6$, $12$, $18$, $24$, $36$, $48$, $54$ & $54-27-18+9=18$\\
$\{3,5\}$ & $15$, $45$ & $54-18-10+3=29$\\
$\{3,7\}$ & $21$ & $54-18-7+2=31$\\
$\{2,3,5\}$ & $30$ & $54-27-18-10+9+5+3-1=15$\\
$\{3,11\}$ & $33$ & $54-18-4+1=33$\\
$\{3,13\}$ & $39$ & $54-18-4+1=33$\\
$\{2,3,7\}$ & $42$ & $54-27-18-7+9+3+2-1=15$\\
$\{3,17\}$ & $51$ & $54-18-3+1=34$\\
\hline
\end{tabular}
\end{center}
So $\eta(54)=3\cdot 36+7\cdot 18+2\cdot 29+31+15+33+33+15+34=453$ and $\pairs_3(54)=1799-906=893$.
\end{proof}

\begin{lemma}[The number of the bad units]\label{b3:bad}
The numbers $\Bad(n)$ of Definition~\textup{\ref{b3:def}} have these bounds.
\begin{condlist}{(d)}
\item[\textup{(a)}] $\Bad(n)\le 54\cdot 108=5832$ for every $n\ge 55$.
\item[\textup{(b)}] If no prime number $\le 53$ divides $n$, then $\Bad(n)\le 3598$. This holds for
  $n=p^j$ with a prime $p\ge 59$ and $j\ge 1$; in particular $\Bad(p)\le 3598$ for every prime $p\ge 59$.
\item[\textup{(c)}] $\Bad(2p)\le 1798$ for every prime $p\ge 59$.
\item[\textup{(d)}] $\Bad(3p)\le 2400$ for every prime $p\ge 59$.
\end{condlist}
\end{lemma}

\begin{proof}
If $cu=w$ with $u<0$, then $c(-u)=-w$. So a unit $c$ is bad if and only if $cu=w$ in $\Z_n$ for some
integers $u$, $w$ with $1\le u\le 54$ and $1\le|w|\le 54$. Call such a pair $(u,w)$ a \emph{witness}
for~$c$.

\textup{(a)} Fix $u$ with $1\le u\le 54$ and put $q=\gcd(u,n)$. The map $c\mapsto cu$ is a homomorphism of
the additive group $\Z_n$ onto the subgroup $q\Z_n$; this subgroup has $n/q$ elements, so every element of
it has exactly $q$ preimages. So for an integer $w$ the equation $cu=w$ has no solution $c$ in $\Z_n$ if
$q$ does not divide $w$, and exactly $q$ solutions if $q$ divides $w$. Exactly $2\floor{54/q}$ integers $w$
with $1\le|w|\le 54$ are multiples of $q$. So at most $q\cdot 2\floor{54/q}\le 108$ bad units have a
witness with this $u$. There are $54$ values of $u$.

\textup{(b)} Every integer $j$ with $1\le j\le 54$ is a unit of $\Z_n$, because all its prime factors are
at most $53$. Let $(u,w)$ be a witness for $c$. Put $q_0=\gcd(u,|w|)$, $u=q_0u_0$ and $w=q_0w_0$. Then
$q_0$ and $u_0$ are units of $\Z_n$, so $cu_0=w_0$ and $c=w_0u_0^{-1}$ in $\Z_n$. Here
$1\le u_0\le 54$, $1\le|w_0|\le 54$ and $\gcd(u_0,|w_0|)=1$. There are $\pairs(54)=1799$ pairs
$(u_0,|w_0|)$ of this kind \textup{(}Lemma~\ref{b3:pairs}\textup{)}, and two signs for $w_0$. So
$\Bad(n)\le 2\cdot 1799=3598$. If $n=p^j$ with a prime $p\ge 59$, then $p$ is the only prime that divides
$n$.

\textup{(c), (d)} Let $n=qp$ with $q=2$ or $q=3$ and a prime $p\ge 59$. Let $(u,w)$ be a witness for a
unit $c$ of $\Z_n$. We use three facts.
\begin{condlist}{(F3)}
\item[\textup{(F1)}] $p$ divides neither $u$ nor $w$, because $1\le|u|,|w|\le 54<p$.
\item[\textup{(F2)}] $q$ divides $u$ if and only if $q$ divides $w$. \textup{(}Read $cu=w$ modulo $q$;
  $c$ is a unit modulo $q$.\textup{)}
\item[\textup{(F3)}] For every integer $v$ that $p$ does not divide, exactly $q-1$ units of $\Z_n$ are
  equal to $v$ modulo $p$. \textup{(}Chinese remainder theorem: one unit for every non-zero residue
  modulo $q$.\textup{)}
\end{condlist}
Put $q_0=\gcd(u,|w|)$, $u=q_0u_0$ and $w=q_0w_0$. So $\gcd(u_0,|w_0|)=1$.

\emph{Case 1: $q$ does not divide $u$.} By (F2), $q$ does not divide $w$. So $q_0$ and $u_0$ are coprime
to $q$, and by (F1) to $p$: they are units of $\Z_n$. Hence $cu_0=w_0$ and $c=w_0u_0^{-1}$ in $\Z_n$. Let
$\mathcal{U}_1$ be the set of all units $w_0u_0^{-1}$ of $\Z_n$, for the pairs $(u_0,w_0)$ of integers with
\[
  1\le u_0\le 54,\qquad 1\le|w_0|\le 54,\qquad \gcd(u_0,|w_0|)=1,\qquad q\nmid u_0,\qquad q\nmid w_0 .
\]
There are $\pairs_q(54)$ pairs $(u_0,|w_0|)$ and two signs. So $|\mathcal{U}_1|\le 2\,\pairs_q(54)$, and
in Case~1 the unit $c$ is in $\mathcal{U}_1$.

\emph{Case 2: $q$ divides $u$.} By (F2), $q$ divides $w$, so $q$ divides $q_0$. Hence
$1\le u_0\le\floor{54/q}$ and $1\le|w_0|\le\floor{54/q}$. Take an integer in the class $c$ and call it
$c$ again. Then $n$ divides $q_0(cu_0-w_0)$. By (F1), $p$ does not divide $q_0$, so $p$ divides
$cu_0-w_0$. By (F1), $u_0$ is a unit modulo $p$. So
\[
  c=w_0u_0^{-1}\quad\text{modulo } p .
\]
By (F3), at most $q-1$ units of $\Z_n$ have this property for a given pair $(u_0,w_0)$. Not both of
$u_0$, $w_0$ are divisible by $q$, because they are coprime.

\emph{Case 2a: $q$ divides neither $u_0$ nor $w_0$.} Then $w_0u_0^{-1}$ is a unit of $\Z_n$, it is in
$\mathcal{U}_1$ \textup{(}the pair $(u_0,w_0)$ is one of the pairs of Case~1, because
$\floor{54/q}\le 54$\textup{)}, and it is one of the $q-1$ units of (F3). So at most $q-2$ units outside
$\mathcal{U}_1$ are equal to $w_0u_0^{-1}$ modulo $p$. The number of the pairs $(u_0,w_0)$ of Case~2a is at
most $2\,\pairs_q(\floor{54/q})$.

\emph{Case 2b: $q$ divides exactly one of $u_0$, $w_0$.} At most $q-1$ units are equal to $w_0u_0^{-1}$
modulo $p$. The number of the pairs $(u_0,w_0)$ of Case~2b is at most
$2\,\bigl(\pairs(\floor{54/q})-\pairs_q(\floor{54/q})\bigr)$.

Every bad unit is in $\mathcal{U}_1$, or it is outside $\mathcal{U}_1$ and is counted in Case~2a or in
Case~2b. So
\begin{equation}\label{b3:eq:bad}
  \Bad(qp)\ \le\ 2\,\pairs_q(54)+2\,(q-2)\,\pairs_q(\floor{54/q})
  +2\,(q-1)\,\bigl(\pairs(\floor{54/q})-\pairs_q(\floor{54/q})\bigr).
\end{equation}
The bound does not need that different pairs give different units. With the numbers of
Lemma~\ref{b3:pairs}: for $q=2$, $\floor{54/q}=27$ and
\[
  \Bad(2p)\ \le\ 2\cdot 595+0+2\cdot(459-155)\ =\ 1190+608\ =\ 1798 ;
\]
for $q=3$, $\floor{54/q}=18$ and
\[
  \Bad(3p)\ \le\ 2\cdot 893+2\cdot 99+4\cdot(203-99)\ =\ 1786+198+416\ =\ 2400 .\qedhere
\]
\end{proof}

\section{The scale lemma}\label{b4:sec}

From here on $n\ge 109$. The set $S_0$, the good units $K$ and the subgroup $M$ are those of
Definition~\ref{b3:def}. A unit of $\Z_n$ is also called a \emph{scale}: a nowhere-zero $\Z_n$-flow $f$ is
looked at through the flow $cf$, for a unit $c$.

\begin{definition}[Scale set]\label{b4:scaleset}
A \emph{scale set} for $n$ is a non-empty subset $M_0$ of $M$ for which there is a number $b_0$ with
\begin{condlist}{(ii)}
\item[\textup{(i)}] for every $z\ne 0$ in $\Z_n$, at most $b_0$ elements $c$ of $M_0$ have $cz$ in $S_0$;
\item[\textup{(ii)}] $|M_0|\ge 9\,b_0$.
\end{condlist}
Such a number $b_0$ is a \emph{hit bound} of $M_0$. \textup{(}So for every $z\ne 0$ at most one ninth of
the elements $c$ of $M_0$ have $cz$ in $S_0$. $M_0$ need not be a subgroup.\textup{)}
\end{definition}

\begin{remark}\label{b4:Knotempty}
If a scale set $M_0$ exists, then $K$ is not empty. Reason: take $c$ in $M_0$ and $z=c^{-1}$. Then $cz=1$
is in $S_0$, so $b_0\ge 1$ and $|M|\ge|M_0|\ge 9$. But $M=\{1\}$ if $K$ is empty. The statements below name
the hypothesis ``$K$ is not empty'' at the place where the proof uses it.
\end{remark}

\begin{lemma}[Scale lemma, general form: a scale that is good for most edges]\label{b4:scale}
Let $M_0$ be a scale set, and let $f$ be a nowhere-zero $\Z_n$-flow of a multigraph with $m$ edges. Then
there is a scale $c_0$ in $M_0$ such that $c_0f(e)$ is in $S_0$ for at most $m/9$ edges $e$.
\end{lemma}

\begin{proof}
Let $b_0$ be a hit bound of $M_0$. Count the pairs $(c,e)$ of an element $c$ of $M_0$ and an edge $e$ with
$cf(e)$ in $S_0$. For every edge $e$ the element $z=f(e)$ is not $0$, so by
Definition~\ref{b4:scaleset}~(i) at most $b_0$ elements $c$ form such a pair with $e$. So the number of
the pairs is at most $m\,b_0\le m\,|M_0|/9$, by~(ii). Hence some $c_0$ in $M_0$ is in at most $m/9$ pairs.
\end{proof}

The next lemma is the step that changes the scale. It is used with a shift $x$ that comes from a move, and
with $x=0$.

\begin{lemma}[One correction]\label{b4:corr}
Let $G$ be a multigraph and $H$ a good subgraph of $G$ \textup{(}Definition~\textup{\ref{b1:good})}. Let
$c$ be a unit of $\Z_n$ and $\kappa$ a good unit. Let $f$ be a nowhere-zero $\Z_n$-flow of $G$ with
$cf(e)\notin S_0$ for every edge $e$ of $H$, and let $x\colon E(H)\to\Z_n$ be any map. Then there is a
$\Z_n$-flow $f'$ of $G$ such that
\begin{condlist}{(iii)}
\item[\textup{(i)}] $f'$ is nowhere zero, and $f'$ is joined to $f$ in $\Fl(G,\Z_n)$;
\item[\textup{(ii)}] $f'(e)=f(e)$ for every edge $e$ outside $E(H)$;
\item[\textup{(iii)}] $c\kappa\,\bigl(f'(e)+x(e)\bigr)\notin S_0$ for every edge $e$ of $H$.
\end{condlist}
\end{lemma}

\begin{proof}
\textup{(1)} \emph{The forbidden integers.} Let $e$ be an edge of $H$. Use Lemma~\ref{b3:G1} with the
units $c$ and $c'=c\kappa$ and the element $f(e)+x(e)$; the ratio $c'c^{-1}=\kappa$ is good. So at most
one integer $y$ with $|y|\le 27$ has
\[
  c\kappa\,\bigl(f(e)+x(e)+c^{-1}y\bigr)\in S_0 .
\]
Let $\psi(e)$ be this integer; if there is none, put $\psi(e)=0$.

\textup{(2)} \emph{An integer flow that avoids them.} By Lemma~\ref{b1:bounded}, $H$ has an integer flow
$h$ with $|h(e)|\le 27$ and $h(e)\ne\psi(e)$ for every edge $e$ of $H$.

\textup{(3)} \emph{Its cycles.} By Lemma~\ref{b1:cycledec}~(b), $h=\chi_{O_1}+\dots+\chi_{O_r}$ with
directed cycles $O_j$ of $H$, and every partial sum $h_j=\chi_{O_1}+\dots+\chi_{O_j}$ has $h_j(e)$ between
$0$ and $h(e)$. So $|h_j(e)|\le 27$ for every $j$ and every edge $e$ of $H$. Here $h_0=0$ and $h_r=h$.

\textup{(4)} \emph{The flows.} Extend every $h_j$ by $0$ outside $E(H)$; this is an integer flow of $G$,
and its classes modulo $n$ form a $\Z_n$-flow of $G$. Put $f_j=f+c^{-1}h_j$ for $0\le j\le r$. These are
$\Z_n$-flows of $G$, $f_0=f$, and $f_j=f$ outside $E(H)$.

\textup{(5)} \emph{They are nowhere zero.} Outside $E(H)$ this holds because $f$ is nowhere zero. Let $e$
be an edge of $H$. Then $cf_j(e)=cf(e)+h_j(e)$. If this is $0$, then $cf(e)=-h_j(e)$ is the class of an
integer of absolute value at most $27$, so $cf(e)$ is in $S_0$. This contradicts the hypothesis on $f$.

\textup{(6)} \emph{They are joined.} $f_j-f_{j-1}=c^{-1}\chi_{O_j}$, the cycle $O_j$ of $H$ is a cycle of
$G$, and $c^{-1}\ne 0$. So $f_{j-1}\to f_j$ is a move of $\Fl(G,\Z_n)$. Put $f'=f_r=f+c^{-1}h$. By (5) and
(6), $f'$ has \textup{(i)}; by (4) it has \textup{(ii)}.

\textup{(7)} \emph{Property \textup{(iii)}.} Let $e$ be an edge of $H$. Then
$c\kappa\,(f'(e)+x(e))=c\kappa\,(f(e)+x(e)+c^{-1}h(e))$. The integer $y=h(e)$ has $|y|\le 27$ and
$y\ne\psi(e)$. By the choice of $\psi(e)$ in (1), the element is not in $S_0$.
\end{proof}

\begin{lemma}[To an $S_0$-free flow]\label{b4:G4}
Let $n\ge 109$, let $K$ be not empty, and let $M_0$ be a scale set for $n$. Let $G$ be a bridgeless
multigraph \textup{(}loops allowed\textup{)} and $f$ a nowhere-zero $\Z_n$-flow of $G$. Then $f$ is joined
in $\Fl(G,\Z_n)$ to an $S_0$-free $\Z_n$-flow of $G$.
\end{lemma}

\begin{proof}
For a bridgeless multigraph $G$ let $P(G)$ be the statement: every nowhere-zero $\Z_n$-flow of $G$ is
joined in $\Fl(G,\Z_n)$ to an $S_0$-free $\Z_n$-flow of $G$. A \emph{cut} of a connected multigraph $G$
is the set $\delta(X)$ of the edges with exactly one end in $X$, for a set $X$ of vertices with
$\emptyset\ne X\ne V(G)$. A cut is not empty, and a loop is in no cut. $G$ is bridgeless if and only if no
cut has exactly one edge.

\pfstep{0}{the induction}
\textup{(0a)} \emph{Connected graphs are enough.} Let $G_1,\dots,G_r$ be the components of $G$. Each
$G_j$ is bridgeless, and the restriction of a nowhere-zero flow of $G$ to $G_j$ is a nowhere-zero flow of
$G_j$. A cycle of $G_j$ is a cycle of $G$. So a move of $G_j$, with all values outside $G_j$ fixed, is a
move of $G$. Hence $P(G_1),\dots,P(G_r)$, used one after the other, give $P(G)$.

\textup{(0b)} \emph{The order.} We prove $P(G)$ for all connected bridgeless multigraphs $G$ by induction
on $|V(G)|$; for a fixed number of vertices the loopless graphs come first. So the proof of $P(G)$ can use
$P(G')$ for every connected bridgeless multigraph $G'$ with fewer vertices \textup{(}with or without
loops\textup{)}. If $G$ has a loop, it can use $P(G')$ also for the loopless connected bridgeless
multigraphs $G'$ with $|V(G')|=|V(G)|$.

From now on $G$ is connected and bridgeless, and $f$ is a nowhere-zero $\Z_n$-flow of $G$. Exactly one of
Step~1, Step~2, Step~3, Steps~4--10 applies to $G$.

\pfstep{1}{$G$ has a loop}
Let $G_0$ be $G$ without its loops.

\textup{(1a)} $G_0$ is connected, loopless and bridgeless, and $V(G_0)=V(G)$. Reason: a loop is in no cut,
so $G$ and $G_0$ have the same cuts.

\textup{(1b)} The restriction $f_0$ of $f$ to $E(G_0)$ is a nowhere-zero $\Z_n$-flow of $G_0$. Reason: at
its vertex a loop adds its value once and subtracts it once.

\textup{(1c)} By $P(G_0)$, which (0b) allows, a sequence of moves of $G_0$ leads from $f_0$ to an $S_0$-free
flow of $G_0$. Every cycle of $G_0$ is a cycle of $G$. So the same moves, with the values on the loops
fixed, lead from $f$ to a nowhere-zero flow $f'$ of $G$ with $f'(e)\notin S_0$ for every edge $e$ that is
not a loop.

\textup{(1d)} Let $e$ be a loop with $f'(e)$ in $S_0$. Choose $y$ in $\Z_n\setminus S_0$; it exists
because $n>55$. The loop $e$ is a cycle of length~$1$, and $y-f'(e)\ne 0$. So the change of the value on
$e$ from $f'(e)$ to $y$ is a move, and the new flow is nowhere zero because $y\ne 0$. Do this for every
such loop. The last flow is $S_0$-free.

\pfstep{2}{$G$ is loopless and has one vertex}
Then $G$ has no edge. The only flow of $G$ is the empty map, and it is $S_0$-free.

\pfstep{3}{$G$ is loopless and has a cut $\{e_1,e_2\}$ with two edges}
Let $\{e_1,e_2\}=\delta(X)$, and let $G'=G/e_1$ be the multigraph obtained by the contraction of $e_1$. So
$E(G')=E(G)\setminus\{e_1\}$; the two ends of $e_1$ become one vertex.

\textup{(3a)} $G'$ is connected and bridgeless, and $|V(G')|=|V(G)|-1$. Reason: $e_1$ is not a loop; and
the cuts of $G'$ are the cuts of $G$ that do not contain $e_1$.

\textup{(3b)} There is a sign $\zeta$ in $\{1,-1\}$ such that $g(e_1)=\zeta\,g(e_2)$ for every $\Z_n$-flow
$g$ of $G$. Reason: add the conservation equations of the vertices of $X$. Every edge with both ends in
$X$ cancels. What is left is $\pm g(e_1)\pm g(e_2)=0$, and the two signs depend only on the reference
orientation.

\textup{(3c)} Every $\Z_n$-flow $g'$ of $G'$ is the restriction of exactly one $\Z_n$-flow of $G$.
Reason: let $v$, $v'$ be the ends of $e_1$. A map on $E(G)$ that is equal to $g'$ on $E(G')$ has
conservation at every vertex other than $v$, $v'$. Its two defects at $v$ and at $v'$, counted without
$e_1$, have the sum $0$, because $g'$ has conservation at the contracted vertex. So exactly one value on
$e_1$ gives conservation at $v$, and then conservation holds at $v'$ too.

\textup{(3d)} For a cycle $C'$ of $G'$ with a direction, the edges of $C'$ form in $G$ a cycle, or a path
between the two ends of $e_1$; in the second case they form a cycle of $G$ together with $e_1$. So there
is a cycle $C$ of $G$ with a direction such that $\chi_C=\chi_{C'}$ on $E(G')$. By (3c), $\chi_C$ is the
only flow of $G$ with the restriction $\chi_{C'}$.

\textup{(3e)} The restriction of $f$ to $E(G')$ is a nowhere-zero flow of $G'$. By (3a) and (0b), $P(G')$
holds. So there are nowhere-zero flows $f'_0,f'_1,\dots,f'_N$ of $G'$, where $f'_0$ is the restriction of
$f$, $f'_N$ is $S_0$-free, and $f'_i-f'_{i-1}=\lambda_i\chi_{C'_i}$ with a cycle $C'_i$ of $G'$ and
$\lambda_i\ne 0$.

\textup{(3f)} Let $f_i$ be the flow of $G$ with the restriction $f'_i$ \textup{(}by (3c)\textup{)}. Then
$f_0=f$. By (3b), $f_i(e_1)=\zeta f_i(e_2)\ne 0$, so $f_i$ is nowhere zero. By (3c) and (3d),
$f_i-f_{i-1}=\lambda_i\chi_{C_i}$ for a cycle $C_i$ of $G$: a move. The flow $f_N$ is $S_0$-free: on
$E(G')$ it is $f'_N$, and $f_N(e_1)=\zeta f_N(e_2)$ is not in $S_0$ because $S_0=-S_0$. So $f$ is joined to
the $S_0$-free flow $f_N$.

\pfstep{4}{the remaining case}
Now $G$ is connected and loopless, $|V(G)|\ge 2$, and every cut of $G$ has at least three edges. Let $m$ be
the number of edges of $G$.

\textup{(4a)} Every vertex has degree at least $3$, and $m\ge\tfrac32\,|V(G)|$. Reason: for a vertex $v$,
the set $\delta(\{v\})$ is a cut, because $|V(G)|\ge 2$; it has all the edges at $v$, because $G$ is
loopless. Add the degrees.

\pfstep{5}{a scale for most edges}
By Lemma~\ref{b4:scale} there is a scale $c_0$ in $M_0$ such that $c_0f(e)$ is in $S_0$ for at most $m/9$
edges $e$. Put $E'=\{e\in E(G) : c_0f(e)\notin S_0\}$. By (4a),
\[
  |E'|\ \ge\ \tfrac89\,m\ \ge\ \tfrac89\cdot\tfrac32\,|V(G)|\ =\ \tfrac43\,|V(G)| .
\]

\pfstep{6}{the good subgraph $H$}
There is a good subgraph $H$ of $G$ with $E(H)\subseteq E'$.

\textup{(6a)} If $|V(G)|=2$: all edges of $G$ join the two vertices, and $|E'|\ge 8/3$, so $|E'|\ge 3$.
Two edges of $E'$ form a cycle $H$ with $2$ edges and $2$ vertices.

\textup{(6b)} If $|V(G)|\ge 3$: the multigraph $(V(G),E')$ is loopless and has more than
$\tfrac43\,|V(G)|-2$ edges. By Lemma~\ref{b1:extraction} it contains a good subgraph $H$.

\textup{(6c)} In both cases $H$ is connected, $|V(H)|\ge 2$, and $c_0f(e)\notin S_0$ for every edge $e$
of $H$.

\pfstep{7}{the contracted graph $G^*$ and its path}
Let $G^*=G/H$ be the multigraph obtained from $G$ by the identification of $V(H)$ to one vertex $v_H$ and
the deletion of $E(H)$. So $E(G^*)=E(G)\setminus E(H)$, and an edge of $E(G^*)$ with both ends in $V(H)$
is a loop of $G^*$.

\textup{(7a)} $G^*$ is connected and bridgeless, and $|V(G^*)|\le|V(G)|-1$. Reason: $G$ is connected and
$|V(H)|\ge 2$. A cut of $G^*$ is a cut $\delta(X)$ of $G$ with $V(H)\subseteq X$ or $V(H)\cap X=\emptyset$;
no edge of $H$ is in such a cut, so the cut has the same edges in $G^*$ and in $G$.

\textup{(7b)} The restriction $f^*$ of $f$ to $E(G^*)$ is a nowhere-zero $\Z_n$-flow of $G^*$. Reason:
conservation at $v_H$ is the sum of the conservation equations of $f$ at the vertices of $V(H)$; every
edge with both ends in $V(H)$ cancels in this sum.

\textup{(7c)} By (7a) and (0b), $P(G^*)$ holds. So there are nowhere-zero $\Z_n$-flows
$f^*=f^*_0,f^*_1,\dots,f^*_N$ of $G^*$, where $f^*_N$ is $S_0$-free, and
$f^*_i-f^*_{i-1}=\lambda_i\chi_{C^*_i}$ with a cycle $C^*_i$ of $G^*$, a direction of it, and
$\lambda_i\ne 0$ in $\Z_n$. \textup{(}$N=0$ is possible.\textup{)}

\pfstep{8}{cycles of $G$ over the cycles of $G^*$}
For every $i$ there is a cycle $C_i$ of $G$ with a direction such that $\chi_{C_i}=\chi_{C^*_i}$ on
$E(G^*)$. Reason: if the edges of $C^*_i$ form a cycle of $G$, let $C_i$ be this cycle. Otherwise $C^*_i$
passes through $v_H$, and its edges form in $G$ a path between two different vertices $v$, $v'$ of $V(H)$
whose inner vertices are outside $V(H)$. $H$ is connected, so $H$ has a path from $v'$ to $v$; all its
vertices are in $V(H)$. The two paths form a cycle $C_i$ of $G$; give it the direction of $C^*_i$. The
edges of $C_i$ that are not in $C^*_i$ are in $E(H)$.

\pfstep{9}{the lift of the path}
\emph{Claim.} There are nowhere-zero $\Z_n$-flows $f=f_0,f_1,\dots,f_N$ of $G$ and scales
$c_0,c_1,\dots,c_N$ in $M$, with the scale $c_0$ of Step~5, such that for every $i$
\begin{condlist}{(I3)}
\item[\textup{(I1)}] $f_i=f^*_i$ on $E(G^*)$;
\item[\textup{(I2)}] $f_i$ is joined to $f_{i-1}$ in $\Fl(G,\Z_n)$ \textup{(}for $i\ge 1$\textup{)};
\item[\textup{(I3)}] $c_if_i(e)\notin S_0$ for every edge $e$ of $H$.
\end{condlist}

\textup{(9a)} \emph{The case $i=0$.} $f_0=f$ has (I1) by the definition of $f^*_0=f^*$, and (I3) by (6c).
The scale $c_0$ is in $M_0$, and $M_0$ is a subset of $M$.

\textup{(9b)} \emph{From $i-1$ to $i$: the new scale.} Let $i\ge 1$, and let $f_{i-1}$ and $c_{i-1}$ be
given with (I1) and (I3). Choose $\kappa$ in $K$; here the proof uses that $K$ is not empty. Put
$c_i=c_{i-1}\kappa$. It is in $M$, because $M$ is a group that contains $c_{i-1}$ and $\kappa$.

\textup{(9c)} \emph{The correction.} Use Lemma~\ref{b4:corr} for the flow $f_{i-1}$, the units $c_{i-1}$
and $\kappa$, and the map $x(e)=\lambda_i\chi_{C_i}(e)$ on $E(H)$; its hypothesis is (I3) for $i-1$. It
gives a nowhere-zero flow $f'$ of $G$ that is joined to $f_{i-1}$, with $f'=f_{i-1}$ outside $E(H)$ and
\[
  c_i\,\bigl(f'(e)+\lambda_i\chi_{C_i}(e)\bigr)\notin S_0\qquad\text{for every edge $e$ of $H$.}
\]

\textup{(9d)} \emph{The move.} Put $f_i=f'+\lambda_i\chi_{C_i}$. It is a $\Z_n$-flow of $G$. For an edge
$e$ of $E(G^*)$, by (9c), (I1) for $i-1$ and Step~8,
\[
  f_i(e)=f_{i-1}(e)+\lambda_i\chi_{C_i}(e)=f^*_{i-1}(e)+\lambda_i\chi_{C^*_i}(e)=f^*_i(e)\ne 0 .
\]
This is (I1). For an edge $e$ of $H$, (9c) says $c_if_i(e)\notin S_0$. This is (I3); and $f_i(e)\ne 0$,
because $0$ is in $S_0$. So $f_i$ is nowhere zero. Since $\lambda_i\ne 0$, $f'\to f_i$ is a move. With
(9c): $f_i$ is joined to $f_{i-1}$. This is (I2). The claim is proved.

\pfstep{10}{back to the scale $1$}
\textup{(10a)} By (I1), $f_N=f^*_N$ on $E(G^*)$, so $f_N(e)\notin S_0$ for every edge $e$ outside $E(H)$.
By (I3), $c_Nf_N(e)\notin S_0$ for every edge $e$ of $H$.

\textup{(10b)} The scale $c_N$ is in $M$. By Remark~\ref{b3:sym}, $c_N^{-1}=\kappa_1\kappa_2\cdots\kappa_r$
with $\kappa_1,\dots,\kappa_r$ in $K$ and $r\ge 0$. Put $c_{N,j}=c_N\kappa_1\cdots\kappa_j$ for
$0\le j\le r$. So $c_{N,0}=c_N$, $c_{N,r}=1$ and $c_{N,j}=c_{N,j-1}\kappa_j$.

\textup{(10c)} Put $g_0=f_N$. For $j=1,\dots,r$ use Lemma~\ref{b4:corr} for the flow $g_{j-1}$, the units
$c_{N,j-1}$ and $\kappa_j$, and the map $x=0$. It gives a nowhere-zero flow $g_j$ of $G$ that is joined to
$g_{j-1}$, with $g_j=g_{j-1}$ outside $E(H)$ and $c_{N,j}\,g_j(e)\notin S_0$ for every edge $e$ of $H$.
The hypothesis of the lemma for $j$ is this property for $j-1$; for $j=1$ it is (10a).

\textup{(10d)} Put $g=g_r$. Outside $E(H)$, $g=f_N$, so $g(e)\notin S_0$ by (10a). On $E(H)$,
$g(e)=c_{N,r}\,g(e)\notin S_0$. So $g$ is $S_0$-free. By (I2) and (10c), $g$ is joined to $f$. This proves
$P(G)$.
\end{proof}

\begin{remark}[Where the hypotheses are used]\label{b4:where}
The scale set is used in Step~5 only, through Lemma~\ref{b4:scale}. ``$M_0$ is a subset of $M$'' is used
in (9a), for (10b). ``$K$ is not empty'' is used in (9b). Of the bound on $n$, the proofs of this section
use $n>55$ \textup{(}Step~\textup{(1d))} and $n\ge 55$ \textup{(}Lemma~\textup{\ref{b3:G1})}.
\end{remark}

\section{The product with an extra factor}\label{b5:sec}

In this section $A'$ is a finite abelian group; the trivial group is allowed. A $(\Z_n\times A')$-flow of
a multigraph $G$ is a pair $(f_1,f_2)$ of a $\Z_n$-flow $f_1$ and an $A'$-flow $f_2$ of $G$. It is nowhere
zero if and only if every edge $e$ has $f_1(e)\ne 0$ or $f_2(e)\ne 0$.

\begin{theorem}[A cyclic factor with a scale set]\label{b5:product}
Let $n\ge 109$, let $K$ be not empty, and let there be a scale set for $n$
\textup{(}Definition~\textup{\ref{b4:scaleset})}. Then $\Fl(G,\Z_n\times A')$ is connected for every finite
abelian group $A'$ and every finite bridgeless multigraph $G$ \textup{(}loops allowed\textup{)}. In
particular $\Fl(G,\Z_n)$ is connected.
\end{theorem}

\begin{proof}
By Theorem~\ref{b1:seymour}, $G$ has an integer flow $F_6$ with $1\le|F_6(e)|\le 5$ for every edge $e$.
Fix one such $F_6$. Let $h_7$ be the $\Z_n$-flow of $G$ whose values are the classes of the values of
$7F_6$. It is nowhere zero, because $1\le|7F_6(e)|\le 35<n$.

Let $f=(f_1,f_2)$ be a nowhere-zero $(\Z_n\times A')$-flow of $G$. We show in Steps~1 and~2 that $f$ is
joined to $(h_7,f_2)$. Put $E_1=\supp(f_1)$ and $G_1=(V(G),E_1)$.

\pfstep{1}{from $f_1$ to an $S_0$-free flow on $E_1$}
\textup{(1a)} The restriction of $f_1$ to $E_1$ is a nowhere-zero $\Z_n$-flow of $G_1$. So $G_1$ is
bridgeless.

\textup{(1b)} By Lemma~\ref{b4:G4} for $G_1$, there are nowhere-zero $\Z_n$-flows of $G_1$, the first one
$f_1$ on $E_1$, the last one $S_0$-free, in which every flow comes from the one before by a move on a
cycle of $G_1$.

\textup{(1c)} Extend every flow of (1b) by $0$ outside $E_1$, and pair it with $f_2$. The pairs are
$(\Z_n\times A')$-flows of $G$. They are nowhere zero: on $E_1$ the first coordinate is not $0$; outside
$E_1$ we have $f_1=0$, so $f_2\ne 0$, because $f$ is nowhere zero. Two pairs in a row differ by
$(\lambda,0)\chi_C$ with $\lambda\ne 0$ and a cycle $C$ of $G_1$, which is a cycle of $G$: a move.

\textup{(1d)} So $f$ is joined to $(f_1',f_2)$, where $f_1'$ is a $\Z_n$-flow of $G$ with $f_1'(e)=0$ for
$e\notin E_1$ and $f_1'(e)\notin S_0$ for $e\in E_1$.

\pfstep{2}{from $f_1'$ to $h_7$}
\textup{(2a)} By Lemma~\ref{b1:lifting} with $k=n$ there is an integer flow $F$ of $G$ with $F(e)=f_1'(e)$
modulo $n$ and $|F(e)|\le n-1$ for every edge $e$, and $F(e)=0$ for $e\notin E_1$.

\textup{(2b)} For $e$ in $E_1$: $28\le|F(e)|\le n-28$. Reason: the class of $F(e)$ is not in $S_0$. If
$|F(e)|\le 27$, the class is in $S_0$. If $|F(e)|\ge n-27$, then $F(e)-n$ or $F(e)+n$ is an integer of
absolute value at most $27$ in the same class.

\textup{(2c)} By Lemma~\ref{b2:middle} \textup{(}$n\ge 36$, and $28\ge 11$\textup{)} there are integer
flows $F=F^0,F^1,\dots,F^r=7F_6$ of $G$ with $|F^j(e)|\le n-1$ for all edges, $F^j(e)\ne 0$ for $e$ in
$E_1$, and $F^j-F^{j-1}=\chi_C$ or $6\chi_C$ for a directed cycle $C$ of $G$.

\textup{(2d)} Let $f^j$ be the $\Z_n$-flow of $G$ of the classes of $F^j$. For $e$ in $E_1$,
$f^j(e)\ne 0$, because $1\le|F^j(e)|\le n-1$. So the pairs $(f^j,f_2)$ are nowhere-zero flows of $G$, as in
(1c). Two pairs in a row differ by $(1,0)\chi_C$ or $(6,0)\chi_C$, and $1$ and $6$ are not $0$ in $\Z_n$:
a move. The first pair is $(f_1',f_2)$, the last one is $(h_7,f_2)$.

\pfstep{3}{the second coordinate}
Let $g=(g_1,g_2)$ be another nowhere-zero $(\Z_n\times A')$-flow of $G$. By Steps~1 and~2, with the same
$F_6$, $g$ is joined to $(h_7,g_2)$. By Lemma~\ref{b1:cycledec}~(a), the $A'$-flow $g_2-f_2$ is a sum
$\mu_1\chi_{C_1}+\dots+\mu_r\chi_{C_r}$ with cycles $C_j$ of $G$ and non-zero elements $\mu_j$ of $A'$.
The flows $\bigl(h_7,\ f_2+\mu_1\chi_{C_1}+\dots+\mu_j\chi_{C_j}\bigr)$, $0\le j\le r$, are nowhere zero,
because $h_7$ is nowhere zero. Two of them in a row differ by $(0,\mu_j)\chi_{C_j}$: a move. So
$(h_7,f_2)$ is joined to $(h_7,g_2)$. Hence $f$ is joined to $g$.
\end{proof}

\section{Hit bounds and the three criteria}\label{b6:sec}

For $z\ne 0$ in $\Z_n$, a \emph{hit} of $z$ is a unit $c$ of $\Z_n$ with $cz$ in $S_0$. This section bounds
the number of the hits. With Definition~\ref{b4:scaleset} this shows that $M$ is a scale set as soon as it
has enough elements.

\begin{lemma}[Hit bounds]\label{b6:hits}
Let $n\ge 109$ and let $z\ne 0$ be an element of $\Z_n$. The number of the units $c$ of $\Z_n$ with $cz$
in $S_0$ is
\begin{condlist}{(c)}
\item[\textup{(a)}] at most $54$, for every $n$ \textup{(}in particular for a prime $n$ and for a prime
  power $n$\textup{)};
\item[\textup{(b)}] at most $28$, if $n=2p$ with a prime $p\ge 59$;
\item[\textup{(c)}] at most $36$, if $n=3p$ with a prime $p\ge 59$.
\end{condlist}
\end{lemma}

\begin{proof}
A unit $c$ has $cz\ne 0$. So a hit $c$ of $z$ has $cz=w$ in $\Z_n$ for an integer $w$ with
$1\le|w|\le 27$; call $w$ the \emph{target}. Since $n\ge 55$, different integers $w$ of this kind are
different elements of $\Z_n$. Take the integer in $\{1,\dots,n-1\}$ in the class $z$, call it $z$ again,
and put $q=\gcd(z,n)$. So $q$ divides $n$ and $q<n$.

\textup{(a)} The map $c\mapsto cz$ is a homomorphism of the additive group $\Z_n$ onto the subgroup
$q\Z_n$, which has $n/q$ elements. So every element of $q\Z_n$ has exactly $q$ preimages in $\Z_n$, and an
element outside $q\Z_n$ has none. Hence a target is a multiple of $q$, and every target has at most $q$
hits. Exactly $2\floor{27/q}$ integers $w$ with $1\le|w|\le 27$ are multiples of $q$. So the number of the
hits is at most $q\cdot 2\floor{27/q}\le 54$.

\textup{(b), (c)} Let $n=q'p$ with $q'=2$ or $q'=3$ and a prime $p\ge 59$. Then $q$ is $1$, $q'$ or $p$.

\emph{Case $q=p$.} Every element $cz$ is a multiple of $p$ in $\Z_n$. No integer $w$ with $1\le|w|\le 27$
is a multiple of $p$. So $z$ has no hit.

\emph{Case $q=1$.} Then $z$ is a unit. The map $c\mapsto cz$ is injective, and $cz$ is a unit for every
unit $c$. So a target is not divisible by $q'$. Exactly $54-2\floor{27/q'}$ integers $w$ with
$1\le|w|\le 27$ are not divisible by $q'$. So the number of the hits is at most $54-26=28$ for $q'=2$ and
at most $54-18=36$ for $q'=3$.

\emph{Case $q=q'$.} By the proof of \textup{(a)}, a target is a multiple of $q'$; there are
$2\floor{27/q'}$ such integers $w$. Let $c$, $c'$ be units with $cz=c'z$. Then $n=q'p$ divides $(c-c')z$,
and $p$ does not divide $z$, so $p$ divides $c-c'$. By the Chinese remainder theorem, exactly $q'-1$ units
of $\Z_n$ are equal to $c$ modulo $p$. So every target has at most $q'-1$ hits, and the number of the hits
is at most $(q'-1)\cdot 2\floor{27/q'}$: this is $1\cdot 26=26$ for $q'=2$ and $2\cdot 18=36$ for $q'=3$.

The largest of the three bounds is $28$ for $n=2p$ and $36$ for $n=3p$.
\end{proof}

\begin{corollary}[The criteria $486$, $252$, $324$]\label{b6:criteria}
Let $n\ge 109$. In each of the following cases $\Fl(G,\Z_n\times A')$ is connected for every finite abelian
group $A'$ \textup{(}the trivial group is allowed\textup{)} and every finite bridgeless multigraph $G$
\textup{(}loops allowed\textup{)}.
\begin{condlist}{(iii)}
\item[\textup{(i)}] $|M|\ge 486$.
\item[\textup{(ii)}] $n=2p$ with a prime $p\ge 59$, and $|M|\ge 252$.
\item[\textup{(iii)}] $n=3p$ with a prime $p\ge 59$, and $|M|\ge 324$.
\item[\textup{(iv)}] No prime number $\le 53$ divides $n$, and $\varphi(n)\ge 4084$. \textup{(}For
  example: $n$ is a prime and $n\ge 4085$; or $n=p^j$ with a prime $p\ge 59$ and $\varphi(n)\ge
  4084$.\textup{)}
\item[\textup{(v)}] $\varphi(n)\ge 6318$.
\end{condlist}
More generally, it is connected if some non-empty subset $M_0$ of $M$ has $|M_0|\ge 486$, or
$|M_0|\ge 252$ and $n=2p$, or $|M_0|\ge 324$ and $n=3p$, with a prime $p\ge 59$.
\end{corollary}

\begin{proof}
Let $M_0$ be a non-empty subset of $M$. By Lemma~\ref{b6:hits}, the number $b_0=54$, or $b_0=28$ if
$n=2p$, or $b_0=36$ if $n=3p$, has the property \textup{(i)} of Definition~\ref{b4:scaleset} for $M_0$.
Since $9\cdot 54=486$, $9\cdot 28=252$ and $9\cdot 36=324$, the set $M_0$ is a scale set under the stated
bound on $|M_0|$. Then $K$ is not empty \textup{(}Remark~\ref{b4:Knotempty}\textup{)}, and
Theorem~\ref{b5:product} gives the conclusion. This proves the last sentence; \textup{(i)}, \textup{(ii)},
\textup{(iii)} are the case $M_0=M$.

\textup{(iv)} By Remark~\ref{b3:sym} and Lemma~\ref{b3:bad}~(b),
$|M|\ge\varphi(n)-\Bad(n)\ge 4084-3598=486$. Now use \textup{(i)}. A prime $n\ge 4085$ has
$\varphi(n)=n-1\ge 4084$, and no smaller prime divides it.

\textup{(v)} By Remark~\ref{b3:sym} and Lemma~\ref{b3:bad}~(a),
$|M|\ge\varphi(n)-\Bad(n)\ge 6318-5832=486$. Now use \textup{(i)}.
\end{proof}

\section{Primes, twice primes, three times primes, and prime powers}\label{b7:sec}

In this section $n\ge 109$, and $K$, $M$, $\Bad(n)$ are those of Definition~\ref{b3:def}. This section
gives the moduli $n$ for which Corollary~\ref{b6:criteria} holds without a table.

\begin{remark}[The index of $M$]\label{b7:index}
By Remark~\ref{b3:sym}, $|M|\ge|K|=\varphi(n)-\Bad(n)$. The set $M$ is a subgroup of $\units{n}$, so $|M|$
divides $\varphi(n)$. The integer $\iota=\varphi(n)/|M|$ is the \emph{index} of $M$. The next three lemmas
use that $\iota$ is an integer.
\end{remark}

\begin{lemma}[Primes]\label{b7:P}
Let $p\ge 3999$ be a prime and $n=p$. Then $|M|\ge 486$. So $\Fl(G,\Z_p\times A')$ is connected for every
finite abelian group $A'$ and every finite bridgeless multigraph $G$.
\end{lemma}

\begin{proof}
Here $\varphi(n)=p-1\ge 3998$. By Lemma~\ref{b3:bad}~(b), $\Bad(n)\le 3598$; so
$|M|\ge|K|\ge\varphi(n)-3598\ge 400$. Suppose that $|M|\le 485$. Then $\iota\ge 3998/485>8$, because
$8\cdot 485=3880$; so $\iota\ge 9$. And
\[
  \iota\ \le\ \frac{\varphi(n)}{\varphi(n)-3598}\ <\ 10,
\]
because $9\,\varphi(n)\ge 9\cdot 3998=35982>35980$. So $\iota=9$. Then $\varphi(n)/9=|M|\ge\varphi(n)-3598$
gives $8\,\varphi(n)\le 9\cdot 3598=32382$, so $\varphi(n)\le 4047$. The number $\varphi(n)=p-1$ is even,
and $9$ divides it; so $18$ divides it. The multiples of $18$ from $3998$ to $4047$ are $4014=18\cdot 223$
and $4032=18\cdot 224$. So $p=4015=5\cdot 803$ or $p=4033=37\cdot 109$. Neither is a prime, a
contradiction. So $|M|\ge 486$, and Corollary~\ref{b6:criteria}~(i) gives the second sentence.
\end{proof}

\begin{lemma}[Twice a prime]\label{b7:D}
Let $p\ge 2000$ be a prime and $n=2p$. Then $|M|\ge 252$. So $\Fl(G,\Z_{2p}\times A')$ is connected for
every finite abelian group $A'$ and every finite bridgeless multigraph $G$.
\end{lemma}

\begin{proof}
Here $\varphi(n)=p-1\ge 1999$. By Lemma~\ref{b3:bad}~(c), $\Bad(n)\le 1798$; so
$|M|\ge|K|\ge\varphi(n)-1798\ge 201$. Suppose that $|M|\le 251$. Then $\iota\ge 1999/251>7$, because
$7\cdot 251=1757$; so $\iota\ge 8$. And
\[
  \iota\ \le\ \frac{\varphi(n)}{\varphi(n)-1798}\ <\ 10,
\]
because $9\,\varphi(n)\ge 9\cdot 1999=17991>17980$. So $\iota$ is $8$ or $9$.

\emph{Let $\iota=8$.} Then $\varphi(n)=8\,|M|\le 2008$. The multiples of $8$ from $1999$ to $2008$ are
$2000$ and $2008$. So $p=2001=3\cdot 667$ or $p=2009=7^2\cdot 41$. Neither is a prime.

\emph{Let $\iota=9$.} Then $\varphi(n)/9=|M|\ge\varphi(n)-1798$ gives $8\,\varphi(n)\le 9\cdot 1798=16182$,
so $\varphi(n)\le 2022$. The number $\varphi(n)=p-1$ is even, and $9$ divides it; so $18$ divides it. The
only multiple of $18$ from $1999$ to $2022$ is $2016=18\cdot 112$. So $p=2017$, $n=4034$ and $|M|=224$.

In $\Z_{4034}$ the class of $55$ is a good unit, by Lemma~\ref{b3:G5}: $55=5\cdot 11$ is coprime to
$4034=2\cdot 2017$, and $4034>54\cdot 55+54=3024$. So $55$ is in $K$, a subset of $M$. The order of $55$
divides $|M|=224$. So $55^{224}=1$ in $\Z_{4034}$, and also modulo $2017$. But $55^{224}=294$ modulo
$2017$. Here is the computation; every line is an equation of integers, and $224=128+64+32$.
\begin{align*}
  55^{2}&=3025=1\cdot 2017+1008, & 1757^{2}&=1530\cdot 2017+1039,\\
  1008^{2}&=503\cdot 2017+1513, & 1039^{2}&=535\cdot 2017+426,\\
  1513^{2}&=1134\cdot 2017+1891, & 426^{2}&=89\cdot 2017+1963,\\
  1891^{2}&=1772\cdot 2017+1757, & &
\end{align*}
So modulo $2017$: $55^{2}=1008$, $55^{4}=1513$, $55^{8}=1891$, $55^{16}=1757$, $55^{32}=1039$,
$55^{64}=426$ and $55^{128}=1963$. And
\[
  1963\cdot 426=414\cdot 2017+1200,\qquad 1200\cdot 1039=618\cdot 2017+294 .
\]
So $55^{192}=1200$ and $55^{224}=294\ne 1$ modulo $2017$. This is a contradiction.

So $|M|\ge 252$, and Corollary~\ref{b6:criteria}~(ii) gives the second sentence.
\end{proof}

\begin{lemma}[Three times a prime]\label{b7:T}
Let $p\ge 1333$ be a prime and $n=3p$. Then $|M|\ge 324$. So $\Fl(G,\Z_{3p}\times A')$ is connected for
every finite abelian group $A'$ and every finite bridgeless multigraph $G$.
\end{lemma}

\begin{proof}
Here $\varphi(n)=2\,(p-1)\ge 2664$. By Lemma~\ref{b3:bad}~(d), $\Bad(n)\le 2400$; so
$|M|\ge|K|\ge\varphi(n)-2400\ge 264$. Suppose that $|M|\le 323$. Then $\iota\ge 2664/323>8$, because
$8\cdot 323=2584$; so $\iota\ge 9$. And
\[
  \iota\ \le\ \frac{\varphi(n)}{\varphi(n)-2400}\ <\ 11,
\]
because $10\,\varphi(n)\ge 26640>26400$. So $\iota$ is $9$ or $10$.

\emph{Let $\iota=10$.} Then $\varphi(n)/10=|M|\ge\varphi(n)-2400$ gives $9\,\varphi(n)\le 24000$, so
$\varphi(n)\le 2666$. No multiple of $10$ is in the interval from $2664$ to $2666$.

\emph{Let $\iota=9$.} Then $\varphi(n)/9\ge\varphi(n)-2400$ gives $8\,\varphi(n)\le 21600$, so
$\varphi(n)\le 2700$. The number $9$ divides $\varphi(n)$. The prime $p$ is odd, so $p-1$ is even and $4$
divides $\varphi(n)=2\,(p-1)$. So $36$ divides $\varphi(n)$. The multiples of $36$ from $2664$ to $2700$
are $2664=36\cdot 74$ and $2700=36\cdot 75$. So $p=1333=31\cdot 43$ or $p=1351=7\cdot 193$. Neither is a
prime.

This is a contradiction. So $|M|\ge 324$, and Corollary~\ref{b6:criteria}~(iii) gives the second sentence.
\end{proof}

In the three lemmas $K$ is not empty: it has at least $400$, $201$ and $264$ elements.

\smallskip
Now we come to the prime powers. For a unit $c$ of $\Z_n$, $\ord_n(c)$ is its order in the group
$\units{n}$. The subgroup $M$ contains every good unit $c$, and so it contains the cyclic group that $c$
generates: $|M|\ge\ord_n(c)$.

\begin{lemma}[Four prime powers]\label{b7:G6}
For each of the four rows of Table~\textup{\ref{b7:tab:pp}}, the class of $c$ is a good unit of $\Z_n$,
and its order is the number $\ord_n(c)$ of the row. So $|M|\ge 486$ for $n=4096$, $4913$, $6561$, $8192$.
\end{lemma}

\begin{table}[H]
\centering
\small
\begin{tabular}{@{}r@{\qquad}c@{\qquad}r@{\qquad}r@{\qquad}l@{\qquad}l@{}}
\hline
$n$ & type & $c$ & $\ord_n(c)$ & prime factorization & $q$: $c^{\ord_n(c)/q}$ modulo $n$\\
\hline
$4096$ & Q & $55$ & $512$ & $2^{9}$ & $2{:}\,2049$\\
$4913$ & Q & $55$ & $1156$ & $2^{2}\cdot 17^{2}$ & $2{:}\,4912,\ 17{:}\,290$\\
$6561$ & Q & $56$ & $4374$ & $2\cdot 3^{7}$ & $2{:}\,6560,\ 3{:}\,2188$\\
$8192$ & Q & $55$ & $1024$ & $2^{10}$ & $2{:}\,4097$\\
\hline
\end{tabular}
\vspace{4pt}
\caption{Four prime powers, in the format of the certificate
\textup{(}Table~\textup{\ref{bapp:table})}.}\label{b7:tab:pp}
\end{table}

\begin{proof}
\emph{Good units.} The numbers $4096=2^{12}$, $8192=2^{13}$ and $4913=17^{3}$ are coprime to
$55=5\cdot 11$, and they are greater than $54\cdot 55+54=3024$. The number $6561=3^{8}$ is coprime to
$56=2^{3}\cdot 7$, and it is greater than $54\cdot 56+54=3078$. So Lemma~\ref{b3:G5} applies in the four
rows.

\emph{The orders.} Let $\omega$ be the number $\ord_n(c)$ of a row. We show that $c^{\omega}=1$ in $\Z_n$
and that $c^{\omega/q}\ne 1$ for every prime divisor $q$ of $\omega$. Then the order of $c$ is $\omega$: the
order divides $\omega$, and a proper divisor of $\omega$ divides $\omega/q$ for some prime divisor $q$ of
$\omega$. We use this fact.
\begin{equation}\label{b7:eq:E}\tag{$\ast\ast$}
\parbox{0.86\textwidth}{Let $p$ be a prime and $x=1+p^{a}y$ with integers $a\ge 1$ and $y$; let $a\ge 2$
if $p=2$. Then $x^{p}=1+p^{a+1}y'$ with an integer $y'$ that is equal to $y$ modulo $p$. Hence
$x^{p^{i}}=1+p^{a+i}y_i$ with $y_i=y$ modulo $p$, for every $i\ge 0$.}
\end{equation}
Proof of~\eqref{b7:eq:E}: by the binomial theorem,
$x^{p}=1+p^{a+1}y+\sum_{j=2}^{p}\binom{p}{j}p^{aj}y^{j}$. Every term of the sum is divisible by
$p^{a+2}$. For $2\le j<p$ this holds because $p$ divides $\binom{p}{j}$ and $1+aj\ge a+2$. For $j=p\ge 3$
it holds because $ap\ge a+2$. For $j=p=2$ it holds because $2a\ge a+2$.

\emph{The rows $4096$ and $8192$.} $55^{2}=3025=1+2^{4}\cdot 189$, and $189$ is odd. By~\eqref{b7:eq:E}
with $p=2$ and $a=4$, $55^{2^{i+1}}=1+2^{4+i}y_i$ with an odd $y_i$. For $i=8$ and $i=7$: $55^{512}=1$ and
$55^{256}=1+2^{11}=2049$ modulo $2^{12}$. For $i=9$ and $i=8$: $55^{1024}=1$ and $55^{512}=1+2^{12}=4097$
modulo $2^{13}$. The only prime divisor of $512$ and of $1024$ is $2$.

\emph{The row $6561$.} $56^{2}=3136=1+3\cdot 1045$, and $1045=3\cdot 348+1$. By~\eqref{b7:eq:E} with
$p=3$ and $a=1$, $56^{2\cdot 3^{i}}=1+3^{1+i}y_i$ with $y_i=1$ modulo $3$. For $i=7$ and $i=6$:
$56^{4374}=1$ and $56^{1458}=1+3^{7}=2188$ modulo $3^{8}$. Put $z=56^{2187}$. Since $56=2$ modulo $3$ and
$2187$ is odd, $z=2$ modulo $3$; so $z\ne 1$. And $3^{8}$ divides $z^{2}-1=(z-1)(z+1)$, and $3$ does not
divide $z-1$; so $z=-1=6560$ modulo $3^{8}$.

\emph{The row $4913$.} $55^{4}-1=(55^{2}-1)(55^{2}+1)=3024\cdot 3026=17\cdot(3024\cdot 178)$. Here
$3024=17\cdot 177+15$ and $178=17\cdot 10+8$, and $15\cdot 8=120=17\cdot 7+1$. So $55^{4}=1+17y$ with
$y=1$ modulo $17$. By~\eqref{b7:eq:E} with $p=17$ and $a=1$, $55^{4\cdot 17^{i}}=1+17^{1+i}y_i$ with
$y_i=1$ modulo $17$. For $i=2$ and $i=1$: $55^{1156}=1$ and $55^{68}=1+17^{2}=290$ modulo $17^{3}$. Put
$z=55^{578}$. Since $55=4$ modulo $17$, $4^{2}=-1$ modulo $17$ and $578=2\cdot 289$, we have $z=-1$ modulo
$17$; so $z\ne 1$. And $17^{3}$ divides $(z-1)(z+1)$, and $17$ does not divide $z-1$; so $z=-1=4912$
modulo $17^{3}$.

In the four rows $\ord_n(c)\ge 512$, and $|M|\ge\ord_n(c)$.
\end{proof}

\begin{lemma}[Prime powers from $4091$ on]\label{b7:G7}
Let $n\ge 4091$ be a prime power \textup{(}a prime is a prime power\textup{)}. Then
$\Fl(G,\Z_n\times A')$ is connected for every finite abelian group $A'$ and every finite bridgeless
multigraph $G$.
\end{lemma}

\begin{proof}
Let $n=p^{j}$ with a prime $p$ and $j\ge 1$. Then $\varphi(n)=p^{j-1}(p-1)$. We show that one of the
cases \textup{(i)}, \textup{(iv)}, \textup{(v)} of Corollary~\ref{b6:criteria} holds.

\emph{Let $p\ge 59$.} Then no prime number $\le 53$ divides $n$, and we show $\varphi(n)\ge 4084$; this is
case~\textup{(iv)}. If $j=1$, then $\varphi(n)=n-1\ge 4090$. If $j\ge 2$ and $p\ge 67$, then
$\varphi(n)\ge 67\cdot 66=4422$. If $j\ge 2$ and $p$ is $59$ or $61$, then $j\ge 3$, because
$61^{2}=3721<4091$; so $\varphi(n)\ge 59^{2}\cdot 58=201898$.

\emph{Let $p\le 53$.} The table gives, for every such prime, the least exponent $j_0$ with
$p^{j_0}\ge 4091$, and what holds for the exponents $j\ge j_0$. The bound in the last column is
$\varphi(p^{j})\ge p^{j_1-1}(p-1)$, where $j_1$ is the least exponent of the line. In the last line,
$53^{2}=2809$ and $23^{3}=12167$. In the lines with Lemma~\ref{b7:G6}, $|M|\ge 486$.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\hline
$p$ & $p^{j_0-1}<4091\le p^{j_0}$ & exponents & reason\\
\hline
$2$ & $2^{11}=2048$, $2^{12}=4096$ & $j=12$, $13$ & Lemma~\ref{b7:G6}, case \textup{(i)}\\
 & & $j\ge 14$ & $\varphi(n)\ge 2^{13}=8192\ge 6318$, case \textup{(v)}\\
$3$ & $3^{7}=2187$, $3^{8}=6561$ & $j=8$ & Lemma~\ref{b7:G6}, case \textup{(i)}\\
 & & $j\ge 9$ & $\varphi(n)\ge 2\cdot 3^{8}=13122$, case \textup{(v)}\\
$5$ & $5^{5}=3125$, $5^{6}=15625$ & $j\ge 6$ & $\varphi(n)\ge 4\cdot 5^{5}=12500$, case \textup{(v)}\\
$7$ & $7^{4}=2401$, $7^{5}=16807$ & $j\ge 5$ & $\varphi(n)\ge 6\cdot 7^{4}=14406$, case \textup{(v)}\\
$11$ & $11^{3}=1331$, $11^{4}=14641$ & $j\ge 4$ & $\varphi(n)\ge 10\cdot 11^{3}=13310$, case \textup{(v)}\\
$13$ & $13^{3}=2197$, $13^{4}=28561$ & $j\ge 4$ & $\varphi(n)\ge 12\cdot 13^{3}=26364$, case \textup{(v)}\\
$17$ & $17^{2}=289$, $17^{3}=4913$ & $j=3$ & Lemma~\ref{b7:G6}, case \textup{(i)}\\
 & & $j\ge 4$ & $\varphi(n)\ge 16\cdot 17^{3}=78608$, case \textup{(v)}\\
$19$ & $19^{2}=361$, $19^{3}=6859$ & $j\ge 3$ & $\varphi(n)\ge 18\cdot 19^{2}=6498\ge 6318$, case \textup{(v)}\\
$23,\dots,53$ & $p^{2}\le 2809$, $p^{3}\ge 12167$ & $j\ge 3$ &
  $\varphi(n)\ge 22\cdot 23^{2}=11638$, case \textup{(v)}\\
\hline
\end{tabular}
\end{center}
In every case Corollary~\ref{b6:criteria} gives the conclusion.
\end{proof}

\section{The coarse classification and the orders from \texorpdfstring{$3999$}{3999} on}\label{b8:sec}

In this section and in the next ones, $n$ is the order of a group $\Gam$. Theorem~\ref{b0:G10} leaves
only cyclic groups of three kinds, as soon as the order is at least $100$.

\begin{lemma}\label{b8:factor}
Let $n\ge 28$ be an integer. Then $n$ is a prime, or $n=2p$ or $n=3p$ with a prime $p$, or $n=d\,d'$ with
integers $4\le d\le d'$.
\end{lemma}

\begin{proof}
Let $n$ be not a prime. Let $q$ be the least prime factor of $n$, and $n'=n/q$. Every prime factor of
$n'$ is at least $q$, so $n'\ge q$. If $q\ge 5$, take $d=q$ and $d'=n'$. So let $q$ be $2$ or $3$. If
$n'$ is a prime, then $n=2p$ or $n=3p$. Otherwise $n'=n_1n_2$ with integers $2\le n_1\le n_2$. If
$qn_1\le n_2$, take $d=qn_1\ge 4$ and $d'=n_2$. If $qn_1>n_2$ and $n_2\ge 4$, take $d=n_2$ and
$d'=qn_1$. If $n_2\le 3$, then $n=qn_1n_2\le 27$, which is excluded.
\end{proof}

\begin{corollary}[The coarse classification]\label{b8:coarse}
Let $\Gam$ be a finite abelian group of order $n\ge 100$. Then $\Fl(G,\Gam)$ is connected for every finite
bridgeless multigraph $G$, except possibly if $\Gam$ is cyclic and $n$ is a prime power, or $n=2p$, or
$n=3p$ with a prime $p$.
\end{corollary}

\begin{proof}
Let $n$ be not a prime, not $2p$ and not $3p$. By Lemma~\ref{b8:factor}, $n=d\,d'$ with $4\le d\le d'$.
Then $d'^{\,2}\ge d\,d'=n\ge 100$, so $d'\ge 10$ and $d=n/d'\le n/10$. If $\Gam$ is not cyclic of
prime-power order, Theorem~\ref{b0:G10} says that $\Fl(G,\Gam)$ is connected. So an exception is a cyclic
group of prime-power order, or a group of order $p$, $2p$ or $3p$. A group of prime order is cyclic. Let
$n=2p$ or $n=3p$. Since $n\ge 100$, the prime $p$ is greater than $3$. So $\Gam$ is the product of its
subgroups of order $2$ or $3$ and of order $p$, and it is cyclic.
\end{proof}

\begin{lemma}[Prime powers near $4000$]\label{b8:powers}
The only prime powers $n$ with $3024\le n\le 4090$ that are not primes are $3125=5^{5}$, $3481=59^{2}$ and
$3721=61^{2}$. So every prime power from $3999$ to $4090$ is a prime.
\end{lemma}

\begin{proof}
Let $n=p^{j}$ with $j\ge 2$ and $3024\le n\le 4090$.

\emph{Let $j$ be even.} Then $n$ is the square of $x=p^{j/2}$. Since $54^{2}=2916<3024$ and
$64^{2}=4096>4090$, we have $55\le x\le 63$. Of these nine numbers, only $59$ and $61$ are prime powers:
$55=5\cdot 11$, $56=2^{3}\cdot 7$, $57=3\cdot 19$, $58=2\cdot 29$, $60=2^{2}\cdot 3\cdot 5$, $62=2\cdot 31$,
$63=3^{2}\cdot 7$. So $n=59^{2}$ or $n=61^{2}$.

\emph{Let $j$ be odd.} Then $j\ge 3$ and $p^{3}\le 4090<16^{3}=4096$, so $p\le 13$. The powers of these
primes around the interval are
\begin{gather*}
  2^{11}=2048,\ 2^{12}=4096;\qquad 3^{7}=2187,\ 3^{8}=6561;\qquad 5^{4}=625,\ 5^{5}=3125,\ 5^{6}=15625;\\
  7^{4}=2401,\ 7^{5}=16807;\qquad 11^{3}=1331,\ 11^{4}=14641;\qquad 13^{3}=2197,\ 13^{4}=28561 .
\end{gather*}
Only $5^{5}=3125$ is in the interval.
\end{proof}

\begin{proposition}[Orders from $3999$ on]\label{b8:3999}
Let $\Gam$ be a finite abelian group of order $n\ge 3999$. Then $\Fl(G,\Gam)$ is connected for every finite
bridgeless multigraph $G$.
\end{proposition}

\begin{proof}
By Corollary~\ref{b8:coarse} we may assume that $\Gam=\Z_n$ and that $n$ is a prime power, or $n=2p$, or
$n=3p$. We use the lemmas of Section~\ref{b7:sec} with the trivial group $A'$.
\begin{condlist}{(c)}
\item[\textup{(a)}] $n=2p$. Then $p\ge 3999/2$, so $p\ge 2000$. Lemma~\ref{b7:D}.
\item[\textup{(b)}] $n=3p$. Then $p\ge 1333$. Lemma~\ref{b7:T}.
\item[\textup{(c)}] $n$ is a prime. Lemma~\ref{b7:P}.
\item[\textup{(d)}] $n$ is a prime power and not a prime. By Lemma~\ref{b8:powers}, $n\ge 4091$.
  Lemma~\ref{b7:G7}.\qedhere
\end{condlist}
\end{proof}

\section{The orders from \texorpdfstring{$3024$}{3024} to \texorpdfstring{$3998$}{3998}}\label{b9:sec}

By Corollary~\ref{b8:coarse}, what is left for the orders $n$ from $3024$ to $3998$ are the cyclic groups
$\Z_n$ with $n$ a prime power, $n=2p$ or $n=3p$. For all but one of these $n$, a row of
Table~\ref{bapp:table} in the appendix gives a good unit of large order. The table is a part of the proof.
Its rows have a \emph{type}: P if $n$ is a prime, Q if $n$ is a prime power and not a prime, D if $n=2p$,
and T if $n=3p$, with a prime $p$.

\begin{lemma}[The list of the orders]\label{b9:list}
Exactly $231$ integers $n$ with $3024\le n\le 3998$ are a prime power, or twice a prime, or three times a
prime. They are the $230$ numbers $n$ of the rows of Table~\textup{\ref{bapp:table}} and the number
$3062=2\cdot 1531$.
\end{lemma}

\begin{proof}
This is a finite computation: step \textup{(V1)} of the procedure of Section~\ref{bapp:procedure}. Every
integer $n\le 3998$ that is not a prime has a prime factor $q$ with $q^{2}\le n<64^{2}$, so $q\le 61$.
Hence trial division by the primes up to $61$ decides which $n$ are primes; the same for $n/2$ and $n/3$.
The prime powers in the interval that are not primes are $3125$, $3481$ and $3721$, by
Lemma~\ref{b8:powers}.
\end{proof}

\begin{lemma}[The rows of the certificate]\label{b9:rows}
In every row of Table~\textup{\ref{bapp:table}}:
\begin{condlist}{(c)}
\item[\textup{(a)}] the class of $c$ is a good unit of $\Z_n$;
\item[\textup{(b)}] the order of $c$ in $\units{n}$ is the number $\ord_n(c)$ of the row;
\item[\textup{(c)}] $\ord_n(c)\ge 486$ if the type is P or Q, $\ord_n(c)\ge 252$ if the type is D, and
  $\ord_n(c)\ge 324$ if the type is T.
\end{condlist}
\end{lemma}

\begin{proof}
\textup{(a)} In every row except the row $n=3079$: $\gcd(c,n)=1$, $|c|\ge 55$ and $54\,|c|+54<n$. So
Lemma~\ref{b3:G5} applies. \textup{(}The units of the table are $55$, $-55$, $56$, $57$, $58$, $59$ and
once $112$; for them $54\,|c|+54$ is $3024$, $3024$, $3078$, $3132$, $3186$, $3240$ and
$6102$.\textup{)}

In the row $n=3079$ the unit is $c=112$, and $3079$ is a prime that does not divide $112$. Let $u$, $w$
be integers with $1\le|u|\le 54$, $1\le|w|\le 54$ and $112\,u=w$ modulo $3079$; replace $(u,w)$ by
$(-u,-w)$ if $u<0$. Then $112\le 112\,u\le 6048$, and $112\,u-w$ is a multiple of $3079$ between
$112-54=58$ and $6048+54=6102$. So it is $3079$, because $2\cdot 3079=6158$. Hence
$112\,u$ is between $3079-54=3025$ and $3079+54=3133$. But $112\cdot 27=3024$ and $112\cdot 28=3136$. So
there is no such pair, and $112$ is a good unit of $\Z_{3079}$.

\textup{(b)} Write $\omega$ for the number $\ord_n(c)$ of the row. The row says that $c^{\omega}=1$ in
$\Z_n$, and it gives the class of $c^{\omega/q}$ for every prime divisor $q$ of $\omega$; none of these
classes is $1$. So the order of $c$ divides $\omega$. If it is a proper divisor of $\omega$, it divides
$\omega/q$ for some prime divisor $q$ of $\omega$, and then $c^{\omega/q}=1$. So the order is $\omega$.

\textup{(c)} is read from the table.

The facts used in \textup{(a)}, \textup{(b)}, \textup{(c)} are equations and inequalities of integers,
$230$ rows of them. They are checked by the steps \textup{(V2)} and \textup{(V3)} of the procedure of
Section~\ref{bapp:procedure}.
\end{proof}

\begin{proposition}[The orders of the table]\label{b9:interval}
Let $n$ be one of the $230$ numbers of the rows of Table~\textup{\ref{bapp:table}}. Then
$\Fl(G,\Z_n\times A')$ is connected for every finite abelian group $A'$ and every finite bridgeless
multigraph $G$.
\end{proposition}

\begin{proof}
Let $c$ be the unit of the row. By Lemma~\ref{b9:rows}~(a) it is in $K$, so $M$ contains the cyclic group
that $c$ generates. By Lemma~\ref{b9:rows}~(b), $|M|\ge\ord_n(c)$. Now use Lemma~\ref{b9:rows}~(c) and
Corollary~\ref{b6:criteria}: case \textup{(i)} for the types P and Q; case \textup{(ii)} for the type D,
where $n=2p$ with $p\ge 1512$; case \textup{(iii)} for the type T, where $n=3p$ with $p\ge 1008$.
\end{proof}

For $n=3062$ the table has no row. There we use a scale set with $90$ elements and the hit bound $6$, in
the place of the criterion $|M|\ge 252$.

\begin{proposition}[The order $3062$]\label{b9:3062}
$\Fl(G,\Z_{3062}\times A')$ is connected for every finite abelian group $A'$ and every finite bridgeless
multigraph $G$.
\end{proposition}

\begin{proof}
Let $n=3062=2\cdot 1531$. The number $1531$ is a prime: it is not divisible by a prime up to $37$, and
$41^{2}=1681>1531$.

\textup{(1)} \emph{Good units.} The numbers $55$ and $-55$ are coprime to $3062$, and
$3062>54\cdot 55+54=3024$. By Lemma~\ref{b3:G5} the classes of $55$ and of $-55$ are good units of
$\Z_{3062}$. So $K$ is not empty. Let $M_0$ be the subgroup of $\units{3062}$ that $-55$ generates. It is a
subset of $M$.

\textup{(2)} \emph{$M_0$ has $90$ elements.} By the Chinese remainder theorem, the reduction modulo $1531$
is an isomorphism of $\units{3062}$ onto $\units{1531}$, because $1$ is the only unit modulo $2$. We
compute modulo $1531$:
\[
  55^{45}=1,\qquad 55^{15}=884,\qquad 55^{9}=1218 .
\]
The prime divisors of $45$ are $3$ and $5$, and $45/3=15$, $45/5=9$. So the order of $55$ is $45$. Let
$j$ be the order of $-55$. Then $55^{2j}=(-55)^{2j}=1$, so $45$ divides $2j$; since $45$ is odd, $45$
divides $j$. And $(-55)^{90}=1$, so $j$ divides $90$. Since $(-55)^{45}=-1\ne 1$, we get $j=90$.

\textup{(3)} \emph{Cosets and $90$th powers.} $\Z_{1531}$ is a field. Every element of the image of $M_0$
modulo $1531$ is a root of the polynomial $X^{90}-1$. This polynomial has at most $90$ roots, and the
image has $90$ elements. So the image of $M_0$ is the set of all roots. Hence, for integers $w$, $w'$ that
are not divisible by $1531$:
\[
  w\,w'^{-1}\ \text{is in the image of } M_0\quad\Longleftrightarrow\quad w^{90}=w'^{\,90}\ \text{modulo }
  1531 .
\]
Since $90$ is even, $(-w)^{90}=w^{90}$.

\textup{(4)} \emph{Two tables.} All entries are classes modulo $1531$.
\begin{table}[H]
\centering
\small\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}l|rrrrrrrrrrrrrr@{}}
\hline
$w$ & $1$ & $3$ & $5$ & $7$ & $9$ & $11$ & $13$ & $15$ & $17$ & $19$ & $21$ & $23$ & $25$ & $27$\\
$w^{90}$ & $1$ & $1288$ & $63$ & $1497$ & $871$ & $1288$ & $1009$ & $1$ & $1156$ & $1288$ & $607$ & $45$ & $907$ & $1156$\\
\hline
\end{tabular}
\vspace{4pt}
\caption{The $90$th powers modulo $1531$ of the odd numbers from $1$ to $27$.}\label{b9:tab:odd}
\end{table}
\begin{table}[H]
\centering
\small\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}l|rrrrrrrrrrrrr@{}}
\hline
$w$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ & $13$\\
$w^{90}$ & $1$ & $502$ & $1288$ & $920$ & $63$ & $494$ & $1497$ & $1009$ & $871$ & $1006$ & $1288$ & $1497$ & $1009$\\
\hline
\end{tabular}
\vspace{4pt}
\caption{The $90$th powers modulo $1531$ of the numbers from $1$ to $13$.}\label{b9:tab:half}
\end{table}
In Table~\ref{b9:tab:odd} no value occurs more than three times \textup{(}$1288$ occurs for $w=3$, $11$,
$19$\textup{)}. In Table~\ref{b9:tab:half} no value occurs more than twice. The entries of the two
tables and the three powers of $55$ in \textup{(2)} are checked by step \textup{(V4)} of the procedure of
Section~\ref{bapp:procedure}.

\textup{(5)} \emph{The hit bound.} Let $z\ne 0$ be an element of $\Z_{3062}$. We show that at most $6$
elements $c$ of $M_0$ have $cz$ in $S_0$. As in Section~\ref{b6:sec}, such a $c$ is a \emph{hit}, and it
has $cz=w$ for an integer $w$ with $1\le|w|\le 27$, its \emph{target}. Take an integer in the class $z$
and call it $z$ again.

\emph{Let $z$ be a unit.} Then different hits have different targets, and every target is a unit, so it
is odd. Let $c$, $c'$ be hits with the targets $w$, $w'$. Then $w\,w'^{-1}=c\,c'^{-1}$ is in $M_0$. By
\textup{(3)}, $w^{90}=w'^{\,90}$ modulo $1531$. So all targets $w$ of hits have the same value
$|w|^{90}$ modulo $1531$. By Table~\ref{b9:tab:odd}, at most three odd numbers from $1$ to $27$ have
this value. With the two signs there are at most $6$ targets, and at most $6$ hits.

\emph{Let $z$ be even and not divisible by $1531$.} Write $z=2z'$; then $z'$ is not divisible by $1531$.
Let $c$ be a hit with the target $w$. Then $w=cz$ modulo $3062$ is even: $w=2w'$ with $1\le|w'|\le 13$.
And $3062$ divides $2\,(cz'-w')$, so $cz'=w'$ modulo $1531$. Different hits are different modulo $1531$,
by \textup{(2)}; so they have different numbers $w'$. For two hits $c$, $c_1$ with the numbers $w'$,
$w'_1$ we get $w'\,w_1'^{-1}=c\,c_1^{-1}$ modulo $1531$, in the image of $M_0$. By \textup{(3)} and
Table~\ref{b9:tab:half}, at most two numbers from $1$ to $13$ can occur as $|w'|$. So there are at most
$4$ hits.

\emph{Let $z$ be divisible by $1531$.} For a unit $c$, the class $cz$ is a multiple of $1531$ and not
$0$; so $cz=1531$ in $\Z_{3062}$. This class is not in $S_0$, because $27<1531<3062-27$. There is no hit.

\textup{(6)} \emph{Conclusion.} By \textup{(5)}, the number $b_0=6$ has the property \textup{(i)} of
Definition~\ref{b4:scaleset} for $M_0$, and $|M_0|=90\ge 54=9\,b_0$. So $M_0$ is a scale set for
$n=3062$. Theorem~\ref{b5:product} gives the proposition.
\end{proof}

\subsection*{Proof of Theorem~\ref{b0:main}}\label{b9:proofmain}
Let $\Gam$ be a finite abelian group of order $n\ge 3024$, and $G$ a finite bridgeless multigraph. If
$n\ge 3999$, Proposition~\ref{b8:3999} applies. Let $3024\le n\le 3998$. By Corollary~\ref{b8:coarse},
$\Fl(G,\Gam)$ is connected, except possibly if $\Gam=\Z_n$ and $n$ is a prime power, $n=2p$ or $n=3p$. By
Lemma~\ref{b9:list}, such an $n$ is $3062$ or a number of a row of Table~\ref{bapp:table}. Then
Proposition~\ref{b9:3062} or Proposition~\ref{b9:interval}, with the trivial group $A'$, says that
$\Fl(G,\Z_n)$ is connected. \qed

\section{Small groups}\label{b10:sec}

Theorem~\ref{b0:G10} is a statement on small groups, too. An integer $n$ has a divisor $d$ with
$4\le d\le n/10$ if and only if $n=d\,d''$ with integers $d\ge 4$ and $d''\ge 10$. So the least such $n$
is $40$.

\begin{corollary}[The orders below $100$]\label{b10:small}
Exactly $29$ integers $n<100$ have a divisor $d$ with $4\le d\le n/10$:
\begin{equation}\label{b10:eq:list}
\begin{gathered}
  40,\ 44,\ 48,\ 50,\ 52,\ 55,\ 56,\ 60,\ 64,\ 65,\ 66,\ 68,\ 70,\ 72,\ 75,\\
  76,\ 77,\ 78,\ 80,\ 84,\ 85,\ 88,\ 90,\ 91,\ 92,\ 95,\ 96,\ 98,\ 99 .
\end{gathered}
\end{equation}
Let $\Gam$ be an abelian group whose order is one of these numbers, and let $\Gam$ be not the cyclic group
$\Z_{64}$. Then $\Fl(G,\Gam)$ is connected for every finite bridgeless multigraph $G$ \textup{(}loops
allowed\textup{)}.
\end{corollary}

\begin{proof}
The products $d\,d''<100$ with $d\ge 4$ and $d''\ge 10$ have $d\le 9$. They are:
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\hline
$d$ & the products $d\,d''<100$ with $d''\ge 10$\\
\hline
$4$ & $40$, $44$, $48$, $52$, $56$, $60$, $64$, $68$, $72$, $76$, $80$, $84$, $88$, $92$, $96$\\
$5$ & $50$, $55$, $60$, $65$, $70$, $75$, $80$, $85$, $90$, $95$\\
$6$ & $60$, $66$, $72$, $78$, $84$, $90$, $96$\\
$7$ & $70$, $77$, $84$, $91$, $98$\\
$8$ & $80$, $88$, $96$\\
$9$ & $90$, $99$\\
\hline
\end{tabular}
\end{center}
The union of the six lines is the list~\eqref{b10:eq:list}; it has $29$ numbers. The only prime power in
the list is $64$. So a group $\Gam$ as in the statement is not cyclic of prime-power order, and
Theorem~\ref{b0:G10} applies.
\end{proof}

\begin{remark}[Examples]\label{b10:examples}
Order $40$, with $d=4$ and the quotient of order $10$: the three abelian groups $\Z_{40}$,
$\Z_2\times\Z_{20}$ and $\Z_2\times\Z_2\times\Z_{10}$. Order $44$: $\Z_{44}$ and $\Z_2\times\Z_{22}$. Order
$48$: all five abelian groups. Order $50$, with $d=5$: $\Z_{50}$ and $\Z_5\times\Z_{10}$. Order $64$, with
$d=4$: all abelian groups of order $64$ except $\Z_{64}$; one of them is $(\Z_2)^{6}$. The subgroup of
order $d$ need not be a direct factor: the group $\Z_2\times\Z_{32}$ has no direct factor of order $4$.
\end{remark}

\begin{remark}[The cyclic group of order $64$]\label{b10:rem64}
The group $\Z_{64}$ is cyclic of prime-power order, so Theorem~\ref{b0:G10} says nothing about it. The
paper~\cite{A} has $\Fl(G,\Z_{64})$ connected for every finite bridgeless multigraph $G$: this is the
case $k=64$ of \Aref{thm:bases}, by \Aref{thm:Z}, part~(a).
\end{remark}

\begin{remark}[The group $(\Z_2)^{8}$]\label{b10:Z28}
Esperet, Hendrey, Lagoutte, Marseloo, Norin and Steiner proved that $\Fl(G,(\Z_2)^{8})$ is connected for
every $2$-edge-connected graph $G$ \cite[Theorem~6.15]{EHLMNS}, and they asked whether the cardinality
$256$ of this group can be improved. The group $(\Z_2)^{j}$ has order $2^{j}$, and its order has a
divisor $d$ with $4\le d\le 2^{j}/10$ if and only if $j\ge 6$. So Theorem~\ref{b0:G10} gives
$(\Z_2)^{6}$, of order $64$, and also $(\Z_2)^{7}$ and $(\Z_2)^{8}$. The least order of a group in
Theorem~\ref{b0:G10} is $40$. For the orders below $40$, and for the groups $(\Z_2)^{j}$ with $j\le 5$,
this paper has no statement.
\end{remark}

\begin{remark}[From $100$ to $3023$]\label{b10:middle}
For an order $n$ with $100\le n\le 3023$, Corollary~\ref{b8:coarse} says which groups are left: the cyclic
groups $\Z_n$ with $n$ a prime power, $n=2p$ or $n=3p$. Section~\ref{b11:sec} comes back to them.
\end{remark}

\section{The boundary of the method}\label{b11:sec}

The number $3024$ of Theorem~\ref{b0:main} is the place where the method of
Sections~\ref{b3:sec}--\ref{b6:sec} ends: below it there is no good unit. Recall that
$3024=54\cdot 55+54=55^{2}-1$.

\begin{proposition}[No good unit up to $3024$]\label{b11:nogood}
Let $55\le n\le 3024$. Then every unit of $\Z_n$ is bad. So the set $K$ of
Definition~\textup{\ref{b3:def}} is empty.
\end{proposition}

\begin{proof}
Let $c$ be a unit of $\Z_n$. There are $55^{2}=3025$ pairs $(u,w)$ of integers with $0\le u\le 54$ and
$0\le w\le 54$, and only $n\le 3024$ classes modulo $n$. So two different pairs $(u_1,w_1)$, $(u_2,w_2)$
have $cu_1-w_1=cu_2-w_2$ in $\Z_n$. Put $u=u_1-u_2$ and $w=w_1-w_2$. Then
\[
  cu=w\ \text{ in } \Z_n,\qquad |u|\le 54,\qquad |w|\le 54,\qquad (u,w)\ne(0,0) .
\]
If $u=0$, then $w\ne 0$ and $n$ divides $w$; this is false, because $1\le|w|\le 54<n$. If $w=0$, then
$u\ne 0$ and $cu=0$ in $\Z_n$; since $c$ is a unit, $n$ divides $u$, which is false for the same reason.
So $1\le|u|\le 54$ and $1\le|w|\le 54$, and $c$ is bad.
\end{proof}

\begin{remark}[What the proposition means]\label{b11:end}
Theorem~\ref{b5:product} needs a good unit. By Proposition~\ref{b11:nogood} it says nothing for a cyclic
factor $\Z_n$ with $n\le 3024$. Just above this bound the good units begin: for every $n\ge 3025$ that is
coprime to $55$, the class of $55$ is a good unit of $\Z_n$ \textup{(}Lemma~\ref{b3:G5}\textup{)}. The
least order of a row of Table~\ref{bapp:table} is $3027=3\cdot 1009$. The order $3024=2^{4}\cdot 3^{3}\cdot 7$
itself is not a prime power, not twice a prime and not three times a prime; all groups of this order are
in Corollary~\ref{b8:coarse}. So the bound $3024$ is the end of this method. It is not a counterexample to
connectivity for a smaller order.
\end{remark}

\begin{remark}[The residual list]\label{b11:residual}
Let $\Gam$ be a finite abelian group of order $n$ for which the theorems of this paper do not say that
$\Fl(G,\Gam)$ is connected for every finite bridgeless multigraph $G$. Then, by Theorem~\ref{b0:main},
Corollary~\ref{b8:coarse} and Corollary~\ref{b10:small}, one of the following holds.
\begin{condlist}{(c)}
\item[\textup{(a)}] $100\le n\le 3023$, the group $\Gam$ is cyclic, and $n$ is a prime power, or $n=2p$,
  or $n=3p$ with a prime $p$.
\item[\textup{(b)}] $40\le n\le 99$, and $n$ is not in the list~\eqref{b10:eq:list}, or $\Gam=\Z_{64}$.
\item[\textup{(c)}] $n\le 39$.
\end{condlist}
The largest order in \textup{(a)} is the prime $3023$; there $K$ is empty. Of the groups in
\textup{(a)} and \textup{(b)}, the paper~\cite{A} has the cyclic groups of the orders $64$, $128$, $256$,
$512$, $1024$ and $2048$: for these $k=2^{N}$, $\Fl(G,\Z_k)$ is connected for every finite bridgeless
multigraph $G$, by \Aref{thm:bases} and \Aref{thm:Z}, part~(a).

This list says where the theorems of this paper stop. It does not say that $\Fl(G,\Gam)$ is disconnected
for a group of the list and some $G$. A complete classification of the groups of order below $3024$ is not
claimed, and it is not claimed that $3024$ or $40$ is best possible.
\end{remark}

\appendix
\section{The certificate}\label{bapp:sec}

Table~\ref{bapp:table} has one row for each of the $231$ orders of Lemma~\ref{b9:list}, except $3062$. A
row gives:
\begin{condlist}{(6)}
\item[\textup{(1)}] the order $n$;
\item[\textup{(2)}] its type: P if $n$ is a prime, Q if $n$ is a prime power and not a prime, D if $n=2p$,
  T if $n=3p$, with a prime $p$;
\item[\textup{(3)}] an integer $c$, a unit modulo $n$;
\item[\textup{(4)}] the order $\ord_n(c)$ of $c$ in $\units{n}$;
\item[\textup{(5)}] the prime factorization of $\ord_n(c)$;
\item[\textup{(6)}] for every prime divisor $q$ of $\ord_n(c)$, in the form ``$q$: residue'', the integer
  from $0$ to $n-1$ in the class of $c^{\ord_n(c)/q}$ modulo $n$.
\end{condlist}
In every row $c^{\ord_n(c)}=1$ modulo $n$. Lemma~\ref{b9:rows} says what the rows prove.

\begingroup\small\makeatletter
\begin{longtable}{@{}r@{\qquad}c@{\qquad}r@{\qquad}r@{\qquad}l@{\qquad}l@{}}
\caption{The certificate: $230$ rows.}\label{bapp:table}\\
\hline
$n$ & type & $c$ & $\ord_n(c)$ & prime factorization & $q$: $c^{\ord_n(c)/q}$ modulo $n$\\
\hline
\endfirsthead
\hline
$n$ & type & $c$ & $\ord_n(c)$ & prime factorization & $q$: $c^{\ord_n(c)/q}$ modulo $n$\\
\hline
\endhead
\hline
\endfoot
$3027$ & T & $55$ & $1008$ & $2^{4}\cdot 3^{2}\cdot 7$ & $2{:}\,2017,\ 3{:}\,634,\ 7{:}\,2449$\\
$3037$ & P & $55$ & $1012$ & $2^{2}\cdot 11\cdot 23$ & $2{:}\,3036,\ 11{:}\,2889,\ 23{:}\,672$\\
$3039$ & T & $55$ & $1012$ & $2^{2}\cdot 11\cdot 23$ & $2{:}\,1012,\ 11{:}\,2140,\ 23{:}\,1717$\\
$3041$ & P & $55$ & $760$ & $2^{3}\cdot 5\cdot 19$ & $2{:}\,3040,\ 5{:}\,1478,\ 19{:}\,1247$\\
$3046$ & D & $55$ & $761$ & $761$ & $761{:}\,55$\\
$3049$ & P & $55$ & $1016$ & $2^{3}\cdot 127$ & $2{:}\,3048,\ 127{:}\,2484$\\
$3057$ & T & $55$ & $509$ & $509$ & $509{:}\,55$\\
$3061$ & P & $55$ & $1530$ & $2\cdot 3^{2}\cdot 5\cdot 17$ & $2{:}\,3060,\ 3{:}\,2499,\ 5{:}\,485,\ 17{:}\,947$\\
$3063$ & T & $-55$ & $510$ & $2\cdot 3\cdot 5\cdot 17$ & $2{:}\,3062,\ 3{:}\,652,\ 5{:}\,3037,\ 17{:}\,2647$\\
$3067$ & P & $55$ & $1533$ & $3\cdot 7\cdot 73$ & $3{:}\,2093,\ 7{:}\,2589,\ 73{:}\,676$\\
$3079$ & P & $112$ & $1539$ & $3^{4}\cdot 19$ & $3{:}\,546,\ 19{:}\,1120$\\
$3083$ & P & $55$ & $1541$ & $23\cdot 67$ & $23{:}\,1023,\ 67{:}\,1467$\\
$3086$ & D & $55$ & $771$ & $3\cdot 257$ & $3{:}\,681,\ 257{:}\,2817$\\
$3089$ & P & $56$ & $1544$ & $2^{3}\cdot 193$ & $2{:}\,3088,\ 193{:}\,2150$\\
$3093$ & T & $55$ & $515$ & $5\cdot 103$ & $5{:}\,1549,\ 103{:}\,694$\\
$3098$ & D & $55$ & $258$ & $2\cdot 3\cdot 43$ & $2{:}\,3097,\ 3{:}\,1273,\ 43{:}\,1331$\\
$3099$ & T & $55$ & $516$ & $2^{2}\cdot 3\cdot 43$ & $2{:}\,2065,\ 3{:}\,1870,\ 43{:}\,304$\\
$3106$ & D & $55$ & $776$ & $2^{3}\cdot 97$ & $2{:}\,3105,\ 97{:}\,667$\\
$3109$ & P & $55$ & $3108$ & $2^{2}\cdot 3\cdot 7\cdot 37$ & $2{:}\,3108,\ 3{:}\,2023,\ 7{:}\,766,\ 37{:}\,776$\\
$3117$ & T & $55$ & $1038$ & $2\cdot 3\cdot 173$ & $2{:}\,2077,\ 3{:}\,2218,\ 173{:}\,562$\\
$3118$ & D & $55$ & $779$ & $19\cdot 41$ & $19{:}\,2155,\ 41{:}\,2095$\\
$3119$ & P & $55$ & $1559$ & $1559$ & $1559{:}\,55$\\
$3121$ & P & $55$ & $1040$ & $2^{4}\cdot 5\cdot 13$ & $2{:}\,3120,\ 5{:}\,190,\ 13{:}\,3057$\\
$3125$ & Q & $56$ & $625$ & $5^{4}$ & $5{:}\,626$\\
$3134$ & D & $55$ & $783$ & $3^{3}\cdot 29$ & $3{:}\,535,\ 29{:}\,629$\\
$3137$ & P & $55$ & $1568$ & $2^{5}\cdot 7^{2}$ & $2{:}\,3136,\ 7{:}\,2773$\\
$3142$ & D & $55$ & $1570$ & $2\cdot 5\cdot 157$ & $2{:}\,3141,\ 5{:}\,2963,\ 157{:}\,2893$\\
$3147$ & T & $56$ & $1048$ & $2^{3}\cdot 131$ & $2{:}\,1048,\ 131{:}\,2053$\\
$3153$ & T & $56$ & $1050$ & $2\cdot 3\cdot 5^{2}\cdot 7$ & $2{:}\,1052,\ 3{:}\,1921,\ 5{:}\,307,\ 7{:}\,2593$\\
$3158$ & D & $55$ & $789$ & $3\cdot 263$ & $3{:}\,639,\ 263{:}\,2159$\\
$3163$ & P & $55$ & $1054$ & $2\cdot 17\cdot 31$ & $2{:}\,3162,\ 17{:}\,1644,\ 31{:}\,2960$\\
$3166$ & D & $55$ & $1582$ & $2\cdot 7\cdot 113$ & $2{:}\,3165,\ 7{:}\,1635,\ 113{:}\,1809$\\
$3167$ & P & $55$ & $3166$ & $2\cdot 1583$ & $2{:}\,3166,\ 1583{:}\,3025$\\
$3169$ & P & $56$ & $3168$ & $2^{5}\cdot 3^{2}\cdot 11$ & $2{:}\,3168,\ 3{:}\,97,\ 11{:}\,1876$\\
$3181$ & P & $55$ & $3180$ & $2^{2}\cdot 3\cdot 5\cdot 53$ & $2{:}\,3180,\ 3{:}\,440,\ 5{:}\,425,\ 53{:}\,210$\\
$3183$ & T & $55$ & $530$ & $2\cdot 5\cdot 53$ & $2{:}\,1060,\ 5{:}\,655,\ 53{:}\,1030$\\
$3187$ & P & $55$ & $3186$ & $2\cdot 3^{3}\cdot 59$ & $2{:}\,3186,\ 3{:}\,1315,\ 59{:}\,2310$\\
$3189$ & T & $55$ & $1062$ & $2\cdot 3^{2}\cdot 59$ & $2{:}\,2125,\ 3{:}\,343,\ 59{:}\,28$\\
$3191$ & P & $55$ & $3190$ & $2\cdot 5\cdot 11\cdot 29$ & $2{:}\,3190,\ 5{:}\,1086,\ 11{:}\,2493,\ 29{:}\,2872$\\
$3194$ & D & $55$ & $399$ & $3\cdot 7\cdot 19$ & $3{:}\,1819,\ 7{:}\,2801,\ 19{:}\,519$\\
$3202$ & D & $55$ & $1600$ & $2^{6}\cdot 5^{2}$ & $2{:}\,3201,\ 5{:}\,1643$\\
$3203$ & P & $55$ & $3202$ & $2\cdot 1601$ & $2{:}\,3202,\ 1601{:}\,3025$\\
$3207$ & T & $55$ & $1068$ & $2^{2}\cdot 3\cdot 89$ & $2{:}\,2137,\ 3{:}\,982,\ 89{:}\,901$\\
$3209$ & P & $55$ & $3208$ & $2^{3}\cdot 401$ & $2{:}\,3208,\ 401{:}\,2817$\\
$3214$ & D & $55$ & $803$ & $11\cdot 73$ & $11{:}\,2435,\ 73{:}\,167$\\
$3217$ & P & $55$ & $1072$ & $2^{4}\cdot 67$ & $2{:}\,3216,\ 67{:}\,1559$\\
$3218$ & D & $-55$ & $402$ & $2\cdot 3\cdot 67$ & $2{:}\,3217,\ 3{:}\,1859,\ 67{:}\,3173$\\
$3221$ & P & $55$ & $1610$ & $2\cdot 5\cdot 7\cdot 23$ & $2{:}\,3220,\ 5{:}\,1757,\ 7{:}\,1106,\ 23{:}\,1547$\\
$3226$ & D & $55$ & $806$ & $2\cdot 13\cdot 31$ & $2{:}\,3225,\ 13{:}\,1629,\ 31{:}\,2127$\\
$3229$ & P & $55$ & $3228$ & $2^{2}\cdot 3\cdot 269$ & $2{:}\,3228,\ 3{:}\,914,\ 269{:}\,649$\\
$3238$ & D & $55$ & $809$ & $809$ & $809{:}\,55$\\
$3242$ & D & $59$ & $405$ & $3^{4}\cdot 5$ & $3{:}\,3057,\ 5{:}\,2835$\\
$3251$ & P & $55$ & $1625$ & $5^{3}\cdot 13$ & $5{:}\,1364,\ 13{:}\,1202$\\
$3253$ & P & $-55$ & $542$ & $2\cdot 271$ & $2{:}\,3252,\ 271{:}\,3025$\\
$3254$ & D & $55$ & $542$ & $2\cdot 271$ & $2{:}\,3253,\ 271{:}\,3025$\\
$3257$ & P & $55$ & $3256$ & $2^{3}\cdot 11\cdot 37$ & $2{:}\,3256,\ 11{:}\,2088,\ 37{:}\,2265$\\
$3259$ & P & $55$ & $3258$ & $2\cdot 3^{2}\cdot 181$ & $2{:}\,3258,\ 3{:}\,2406,\ 181{:}\,3150$\\
$3261$ & T & $-55$ & $362$ & $2\cdot 181$ & $2{:}\,3260,\ 181{:}\,3025$\\
$3271$ & P & $55$ & $3270$ & $2\cdot 3\cdot 5\cdot 109$ & $2{:}\,3270,\ 3{:}\,2428,\ 5{:}\,385,\ 109{:}\,2415$\\
$3273$ & T & $55$ & $545$ & $5\cdot 109$ & $5{:}\,2968,\ 109{:}\,1711$\\
$3274$ & D & $55$ & $1636$ & $2^{2}\cdot 409$ & $2{:}\,3273,\ 409{:}\,3069$\\
$3279$ & T & $55$ & $1092$ & $2^{2}\cdot 3\cdot 7\cdot 13$ & $2{:}\,2185,\ 3{:}\,151,\ 7{:}\,1102,\ 13{:}\,238$\\
$3291$ & T & $55$ & $548$ & $2^{2}\cdot 137$ & $2{:}\,1096,\ 137{:}\,1645$\\
$3299$ & P & $55$ & $1649$ & $17\cdot 97$ & $17{:}\,2157,\ 97{:}\,888$\\
$3301$ & P & $55$ & $1650$ & $2\cdot 3\cdot 5^{2}\cdot 11$ & $2{:}\,3300,\ 3{:}\,1574,\ 5{:}\,3217,\ 11{:}\,3096$\\
$3307$ & P & $55$ & $1102$ & $2\cdot 19\cdot 29$ & $2{:}\,3306,\ 19{:}\,418,\ 29{:}\,626$\\
$3309$ & T & $55$ & $551$ & $19\cdot 29$ & $19{:}\,2806,\ 29{:}\,787$\\
$3313$ & P & $56$ & $1656$ & $2^{3}\cdot 3^{2}\cdot 23$ & $2{:}\,3312,\ 3{:}\,2189,\ 23{:}\,794$\\
$3314$ & D & $55$ & $828$ & $2^{2}\cdot 3^{2}\cdot 23$ & $2{:}\,3313,\ 3{:}\,3243,\ 23{:}\,2013$\\
$3319$ & P & $55$ & $1659$ & $3\cdot 7\cdot 79$ & $3{:}\,1527,\ 7{:}\,2623,\ 79{:}\,2989$\\
$3323$ & P & $55$ & $1661$ & $11\cdot 151$ & $11{:}\,142,\ 151{:}\,1697$\\
$3326$ & D & $55$ & $1662$ & $2\cdot 3\cdot 277$ & $2{:}\,3325,\ 3{:}\,3007,\ 277{:}\,2299$\\
$3327$ & T & $-55$ & $554$ & $2\cdot 277$ & $2{:}\,3326,\ 277{:}\,3025$\\
$3329$ & P & $55$ & $3328$ & $2^{8}\cdot 13$ & $2{:}\,3328,\ 13{:}\,1492$\\
$3331$ & P & $55$ & $3330$ & $2\cdot 3^{2}\cdot 5\cdot 37$ & $2{:}\,3330,\ 3{:}\,1463,\ 5{:}\,2964,\ 37{:}\,372$\\
$3334$ & D & $55$ & $1666$ & $2\cdot 7^{2}\cdot 17$ & $2{:}\,3333,\ 7{:}\,2637,\ 17{:}\,2855$\\
$3338$ & D & $55$ & $1668$ & $2^{2}\cdot 3\cdot 139$ & $2{:}\,3337,\ 3{:}\,1917,\ 139{:}\,2523$\\
$3343$ & P & $55$ & $3342$ & $2\cdot 3\cdot 557$ & $2{:}\,3342,\ 3{:}\,1424,\ 557{:}\,2228$\\
$3347$ & P & $55$ & $1673$ & $7\cdot 239$ & $7{:}\,1574,\ 239{:}\,888$\\
$3351$ & T & $56$ & $1116$ & $2^{2}\cdot 3^{2}\cdot 31$ & $2{:}\,2233,\ 3{:}\,2113,\ 31{:}\,1219$\\
$3359$ & P & $55$ & $3358$ & $2\cdot 23\cdot 73$ & $2{:}\,3358,\ 23{:}\,417,\ 73{:}\,3152$\\
$3361$ & P & $55$ & $3360$ & $2^{5}\cdot 3\cdot 5\cdot 7$ & $2{:}\,3360,\ 3{:}\,892,\ 5{:}\,3029,\ 7{:}\,3165$\\
$3369$ & T & $-55$ & $374$ & $2\cdot 11\cdot 17$ & $2{:}\,3368,\ 11{:}\,3103,\ 17{:}\,1432$\\
$3371$ & P & $55$ & $3370$ & $2\cdot 5\cdot 337$ & $2{:}\,3370,\ 5{:}\,1886,\ 337{:}\,31$\\
$3373$ & P & $-55$ & $562$ & $2\cdot 281$ & $2{:}\,3372,\ 281{:}\,3025$\\
$3386$ & D & $55$ & $423$ & $3^{2}\cdot 47$ & $3{:}\,1259,\ 47{:}\,1657$\\
$3387$ & T & $55$ & $1128$ & $2^{3}\cdot 3\cdot 47$ & $2{:}\,2257,\ 3{:}\,1870,\ 47{:}\,1978$\\
$3389$ & P & $55$ & $847$ & $7\cdot 11^{2}$ & $7{:}\,204,\ 11{:}\,3175$\\
$3391$ & P & $55$ & $1130$ & $2\cdot 5\cdot 113$ & $2{:}\,3390,\ 5{:}\,3171,\ 113{:}\,766$\\
$3394$ & D & $57$ & $1696$ & $2^{5}\cdot 53$ & $2{:}\,3393,\ 53{:}\,3263$\\
$3398$ & D & $55$ & $1698$ & $2\cdot 3\cdot 283$ & $2{:}\,3397,\ 3{:}\,397,\ 283{:}\,2537$\\
$3407$ & P & $55$ & $3406$ & $2\cdot 13\cdot 131$ & $2{:}\,3406,\ 13{:}\,726,\ 131{:}\,887$\\
$3413$ & P & $55$ & $3412$ & $2^{2}\cdot 853$ & $2{:}\,3412,\ 853{:}\,372$\\
$3418$ & D & $55$ & $427$ & $7\cdot 61$ & $7{:}\,2575,\ 61{:}\,153$\\
$3433$ & P & $55$ & $3432$ & $2^{3}\cdot 3\cdot 11\cdot 13$ & $2{:}\,3432,\ 3{:}\,268,\ 11{:}\,2883,\ 13{:}\,2861$\\
$3442$ & D & $57$ & $1720$ & $2^{3}\cdot 5\cdot 43$ & $2{:}\,3441,\ 5{:}\,869,\ 43{:}\,95$\\
$3446$ & D & $55$ & $1722$ & $2\cdot 3\cdot 7\cdot 41$ & $2{:}\,3445,\ 3{:}\,41,\ 7{:}\,1331,\ 41{:}\,671$\\
$3449$ & P & $55$ & $3448$ & $2^{3}\cdot 431$ & $2{:}\,3448,\ 431{:}\,387$\\
$3453$ & T & $55$ & $575$ & $5^{2}\cdot 23$ & $5{:}\,1834,\ 23{:}\,2995$\\
$3457$ & P & $56$ & $3456$ & $2^{7}\cdot 3^{3}$ & $2{:}\,3456,\ 3{:}\,722$\\
$3459$ & T & $55$ & $384$ & $2^{7}\cdot 3$ & $2{:}\,2305,\ 3{:}\,502$\\
$3461$ & P & $55$ & $692$ & $2^{2}\cdot 173$ & $2{:}\,3460,\ 173{:}\,3202$\\
$3463$ & P & $55$ & $1731$ & $3\cdot 577$ & $3{:}\,3095,\ 577{:}\,151$\\
$3466$ & D & $55$ & $433$ & $433$ & $433{:}\,55$\\
$3467$ & P & $55$ & $3466$ & $2\cdot 1733$ & $2{:}\,3466,\ 1733{:}\,3025$\\
$3469$ & P & $55$ & $867$ & $3\cdot 17^{2}$ & $3{:}\,1785,\ 17{:}\,2220$\\
$3481$ & Q & $55$ & $3422$ & $2\cdot 29\cdot 59$ & $2{:}\,3480,\ 29{:}\,2376,\ 59{:}\,1830$\\
$3482$ & D & $55$ & $435$ & $3\cdot 5\cdot 29$ & $3{:}\,3125,\ 5{:}\,1697,\ 29{:}\,1267$\\
$3489$ & T & $55$ & $1162$ & $2\cdot 7\cdot 83$ & $2{:}\,1162,\ 7{:}\,3304,\ 83{:}\,4$\\
$3491$ & P & $55$ & $3490$ & $2\cdot 5\cdot 349$ & $2{:}\,3490,\ 5{:}\,523,\ 349{:}\,1105$\\
$3494$ & D & $55$ & $873$ & $3^{2}\cdot 97$ & $3{:}\,371,\ 97{:}\,103$\\
$3499$ & P & $55$ & $3498$ & $2\cdot 3\cdot 11\cdot 53$ & $2{:}\,3498,\ 3{:}\,156,\ 11{:}\,2706,\ 53{:}\,2993$\\
$3506$ & D & $55$ & $1752$ & $2^{3}\cdot 3\cdot 73$ & $2{:}\,3505,\ 3{:}\,3323,\ 73{:}\,3211$\\
$3511$ & P & $55$ & $1755$ & $3^{3}\cdot 5\cdot 13$ & $3{:}\,756,\ 5{:}\,2858,\ 13{:}\,1479$\\
$3513$ & T & $55$ & $1170$ & $2\cdot 3^{2}\cdot 5\cdot 13$ & $2{:}\,2341,\ 3{:}\,1591,\ 5{:}\,2158,\ 13{:}\,3406$\\
$3517$ & P & $-55$ & $586$ & $2\cdot 293$ & $2{:}\,3516,\ 293{:}\,3025$\\
$3518$ & D & $55$ & $879$ & $3\cdot 293$ & $3{:}\,2267,\ 293{:}\,1029$\\
$3527$ & P & $55$ & $3526$ & $2\cdot 41\cdot 43$ & $2{:}\,3526,\ 41{:}\,3003,\ 43{:}\,1142$\\
$3529$ & P & $57$ & $3528$ & $2^{3}\cdot 3^{2}\cdot 7^{2}$ & $2{:}\,3528,\ 3{:}\,3080,\ 7{:}\,1286$\\
$3533$ & P & $55$ & $1766$ & $2\cdot 883$ & $2{:}\,3532,\ 883{:}\,3025$\\
$3539$ & P & $55$ & $1769$ & $29\cdot 61$ & $29{:}\,2660,\ 61{:}\,2983$\\
$3541$ & P & $56$ & $1770$ & $2\cdot 3\cdot 5\cdot 59$ & $2{:}\,3540,\ 3{:}\,3481,\ 5{:}\,2918,\ 59{:}\,837$\\
$3543$ & T & $55$ & $590$ & $2\cdot 5\cdot 59$ & $2{:}\,1180,\ 5{:}\,1633,\ 59{:}\,1936$\\
$3547$ & P & $56$ & $1182$ & $2\cdot 3\cdot 197$ & $2{:}\,3546,\ 3{:}\,2384,\ 197{:}\,2447$\\
$3554$ & D & $55$ & $296$ & $2^{3}\cdot 37$ & $2{:}\,3553,\ 37{:}\,2665$\\
$3557$ & P & $55$ & $3556$ & $2^{2}\cdot 7\cdot 127$ & $2{:}\,3556,\ 7{:}\,1626,\ 127{:}\,1217$\\
$3559$ & P & $55$ & $1779$ & $3\cdot 593$ & $3{:}\,2123,\ 593{:}\,2661$\\
$3561$ & T & $55$ & $1186$ & $2\cdot 593$ & $2{:}\,1186,\ 593{:}\,3025$\\
$3566$ & D & $55$ & $297$ & $3^{3}\cdot 11$ & $3{:}\,193,\ 11{:}\,3305$\\
$3571$ & P & $55$ & $1785$ & $3\cdot 5\cdot 7\cdot 17$ & $3{:}\,3467,\ 5{:}\,2910,\ 7{:}\,65,\ 17{:}\,1847$\\
$3574$ & D & $55$ & $893$ & $19\cdot 47$ & $19{:}\,623,\ 47{:}\,3389$\\
$3578$ & D & $55$ & $1788$ & $2^{2}\cdot 3\cdot 149$ & $2{:}\,3577,\ 3{:}\,3425,\ 149{:}\,1805$\\
$3579$ & T & $55$ & $1192$ & $2^{3}\cdot 149$ & $2{:}\,1192,\ 149{:}\,1399$\\
$3581$ & P & $55$ & $3580$ & $2^{2}\cdot 5\cdot 179$ & $2{:}\,3580,\ 5{:}\,2219,\ 179{:}\,3125$\\
$3583$ & P & $55$ & $3582$ & $2\cdot 3^{2}\cdot 199$ & $2{:}\,3582,\ 3{:}\,2544,\ 199{:}\,1411$\\
$3593$ & P & $55$ & $898$ & $2\cdot 449$ & $2{:}\,3592,\ 449{:}\,3025$\\
$3602$ & D & $59$ & $1800$ & $2^{3}\cdot 3^{2}\cdot 5^{2}$ & $2{:}\,3601,\ 3{:}\,1727,\ 5{:}\,2151$\\
$3603$ & T & $55$ & $400$ & $2^{4}\cdot 5^{2}$ & $2{:}\,2401,\ 5{:}\,2263$\\
$3607$ & P & $55$ & $1202$ & $2\cdot 601$ & $2{:}\,3606,\ 601{:}\,3025$\\
$3613$ & P & $55$ & $1204$ & $2^{2}\cdot 7\cdot 43$ & $2{:}\,3612,\ 7{:}\,2428,\ 43{:}\,879$\\
$3617$ & P & $55$ & $3616$ & $2^{5}\cdot 113$ & $2{:}\,3616,\ 113{:}\,3163$\\
$3622$ & D & $-55$ & $362$ & $2\cdot 181$ & $2{:}\,3621,\ 181{:}\,3025$\\
$3623$ & P & $55$ & $1811$ & $1811$ & $1811{:}\,55$\\
$3631$ & P & $55$ & $3630$ & $2\cdot 3\cdot 5\cdot 11^{2}$ & $2{:}\,3630,\ 3{:}\,335,\ 5{:}\,1204,\ 11{:}\,1457$\\
$3637$ & P & $57$ & $1212$ & $2^{2}\cdot 3\cdot 101$ & $2{:}\,3636,\ 3{:}\,2941,\ 101{:}\,2141$\\
$3639$ & T & $55$ & $1212$ & $2^{2}\cdot 3\cdot 101$ & $2{:}\,2425,\ 3{:}\,217,\ 101{:}\,2302$\\
$3643$ & P & $55$ & $3642$ & $2\cdot 3\cdot 607$ & $2{:}\,3642,\ 3{:}\,3220,\ 607{:}\,938$\\
$3646$ & D & $55$ & $1822$ & $2\cdot 911$ & $2{:}\,3645,\ 911{:}\,3025$\\
$3651$ & T & $55$ & $608$ & $2^{5}\cdot 19$ & $2{:}\,1216,\ 19{:}\,256$\\
$3659$ & P & $55$ & $1829$ & $31\cdot 59$ & $31{:}\,454,\ 59{:}\,785$\\
$3662$ & D & $55$ & $366$ & $2\cdot 3\cdot 61$ & $2{:}\,3661,\ 3{:}\,2503,\ 61{:}\,93$\\
$3669$ & T & $55$ & $1222$ & $2\cdot 13\cdot 47$ & $2{:}\,1222,\ 13{:}\,2389,\ 47{:}\,2455$\\
$3671$ & P & $55$ & $1835$ & $5\cdot 367$ & $5{:}\,846,\ 367{:}\,1288$\\
$3673$ & P & $55$ & $918$ & $2\cdot 3^{3}\cdot 17$ & $2{:}\,3672,\ 3{:}\,1151,\ 17{:}\,2041$\\
$3677$ & P & $55$ & $3676$ & $2^{2}\cdot 919$ & $2{:}\,3676,\ 919{:}\,2249$\\
$3687$ & T & $55$ & $1228$ & $2^{2}\cdot 307$ & $2{:}\,1228,\ 307{:}\,3178$\\
$3691$ & P & $-55$ & $738$ & $2\cdot 3^{2}\cdot 41$ & $2{:}\,3690,\ 3{:}\,474,\ 41{:}\,2446$\\
$3693$ & T & $56$ & $1230$ & $2\cdot 3\cdot 5\cdot 41$ & $2{:}\,1232,\ 3{:}\,2335,\ 5{:}\,2863,\ 41{:}\,2227$\\
$3694$ & D & $55$ & $1846$ & $2\cdot 13\cdot 71$ & $2{:}\,3693,\ 13{:}\,3503,\ 71{:}\,85$\\
$3697$ & P & $55$ & $3696$ & $2^{4}\cdot 3\cdot 7\cdot 11$ & $2{:}\,3696,\ 3{:}\,3177,\ 7{:}\,582,\ 11{:}\,2867$\\
$3701$ & P & $56$ & $1850$ & $2\cdot 5^{2}\cdot 37$ & $2{:}\,3700,\ 5{:}\,391,\ 37{:}\,2281$\\
$3709$ & P & $55$ & $1236$ & $2^{2}\cdot 3\cdot 103$ & $2{:}\,3708,\ 3{:}\,3210,\ 103{:}\,207$\\
$3711$ & T & $55$ & $1236$ & $2^{2}\cdot 3\cdot 103$ & $2{:}\,2473,\ 3{:}\,2173,\ 103{:}\,1474$\\
$3719$ & P & $55$ & $3718$ & $2\cdot 11\cdot 13^{2}$ & $2{:}\,3718,\ 11{:}\,3194,\ 13{:}\,2810$\\
$3721$ & Q & $55$ & $3660$ & $2^{2}\cdot 3\cdot 5\cdot 61$ & $2{:}\,3720,\ 3{:}\,2060,\ 5{:}\,264,\ 61{:}\,2380$\\
$3722$ & D & $55$ & $1860$ & $2^{2}\cdot 3\cdot 5\cdot 31$ & $2{:}\,3721,\ 3{:}\,3267,\ 5{:}\,2619,\ 31{:}\,1489$\\
$3727$ & P & $55$ & $1863$ & $3^{4}\cdot 23$ & $3{:}\,2538,\ 23{:}\,1080$\\
$3733$ & P & $55$ & $1244$ & $2^{2}\cdot 311$ & $2{:}\,3732,\ 311{:}\,1042$\\
$3734$ & D & $55$ & $1866$ & $2\cdot 3\cdot 311$ & $2{:}\,3733,\ 3{:}\,2899,\ 311{:}\,2003$\\
$3739$ & P & $-55$ & $534$ & $2\cdot 3\cdot 89$ & $2{:}\,3738,\ 3{:}\,694,\ 89{:}\,1045$\\
$3742$ & D & $55$ & $1870$ & $2\cdot 5\cdot 11\cdot 17$ & $2{:}\,3741,\ 5{:}\,191,\ 11{:}\,3525,\ 17{:}\,2819$\\
$3746$ & D & $55$ & $624$ & $2^{4}\cdot 3\cdot 13$ & $2{:}\,3745,\ 3{:}\,1987,\ 13{:}\,3597$\\
$3747$ & T & $55$ & $1248$ & $2^{5}\cdot 3\cdot 13$ & $2{:}\,2497,\ 3{:}\,2404,\ 13{:}\,349$\\
$3754$ & D & $57$ & $469$ & $7\cdot 67$ & $7{:}\,3007,\ 67{:}\,3573$\\
$3758$ & D & $55$ & $1878$ & $2\cdot 3\cdot 313$ & $2{:}\,3757,\ 3{:}\,3269,\ 313{:}\,1805$\\
$3761$ & P & $55$ & $3760$ & $2^{4}\cdot 5\cdot 47$ & $2{:}\,3760,\ 5{:}\,2744,\ 47{:}\,2253$\\
$3767$ & P & $55$ & $1883$ & $7\cdot 269$ & $7{:}\,711,\ 269{:}\,3282$\\
$3769$ & P & $55$ & $1256$ & $2^{3}\cdot 157$ & $2{:}\,3768,\ 157{:}\,757$\\
$3777$ & T & $55$ & $1258$ & $2\cdot 17\cdot 37$ & $2{:}\,1258,\ 17{:}\,1438,\ 37{:}\,3736$\\
$3778$ & D & $55$ & $1888$ & $2^{5}\cdot 59$ & $2{:}\,3777,\ 59{:}\,1543$\\
$3779$ & P & $55$ & $1889$ & $1889$ & $1889{:}\,55$\\
$3793$ & P & $55$ & $1264$ & $2^{4}\cdot 79$ & $2{:}\,3792,\ 79{:}\,1419$\\
$3797$ & P & $56$ & $1898$ & $2\cdot 13\cdot 73$ & $2{:}\,3796,\ 13{:}\,347,\ 73{:}\,509$\\
$3802$ & D & $55$ & $950$ & $2\cdot 5^{2}\cdot 19$ & $2{:}\,3801,\ 5{:}\,3027,\ 19{:}\,2073$\\
$3803$ & P & $55$ & $3802$ & $2\cdot 1901$ & $2{:}\,3802,\ 1901{:}\,3025$\\
$3814$ & D & $55$ & $953$ & $953$ & $953{:}\,55$\\
$3821$ & P & $55$ & $955$ & $5\cdot 191$ & $5{:}\,1421,\ 191{:}\,1360$\\
$3823$ & P & $55$ & $1274$ & $2\cdot 7^{2}\cdot 13$ & $2{:}\,3822,\ 7{:}\,2256,\ 13{:}\,1003$\\
$3826$ & D & $55$ & $956$ & $2^{2}\cdot 239$ & $2{:}\,3825,\ 239{:}\,2659$\\
$3831$ & T & $55$ & $1276$ & $2^{2}\cdot 11\cdot 29$ & $2{:}\,1276,\ 11{:}\,3427,\ 29{:}\,472$\\
$3833$ & P & $55$ & $3832$ & $2^{3}\cdot 479$ & $2{:}\,3832,\ 479{:}\,986$\\
$3837$ & T & $55$ & $1278$ & $2\cdot 3^{2}\cdot 71$ & $2{:}\,2557,\ 3{:}\,2053,\ 71{:}\,1552$\\
$3847$ & P & $55$ & $3846$ & $2\cdot 3\cdot 641$ & $2{:}\,3846,\ 3{:}\,1954,\ 641{:}\,2224$\\
$3849$ & T & $55$ & $1282$ & $2\cdot 641$ & $2{:}\,1282,\ 641{:}\,3025$\\
$3851$ & P & $55$ & $3850$ & $2\cdot 5^{2}\cdot 7\cdot 11$ & $2{:}\,3850,\ 5{:}\,2809,\ 7{:}\,88,\ 11{:}\,2187$\\
$3853$ & P & $55$ & $3852$ & $2^{2}\cdot 3^{2}\cdot 107$ & $2{:}\,3852,\ 3{:}\,2713,\ 107{:}\,3493$\\
$3862$ & D & $55$ & $965$ & $5\cdot 193$ & $5{:}\,3341,\ 193{:}\,121$\\
$3863$ & P & $55$ & $3862$ & $2\cdot 1931$ & $2{:}\,3862,\ 1931{:}\,3025$\\
$3866$ & D & $55$ & $483$ & $3\cdot 7\cdot 23$ & $3{:}\,1341,\ 7{:}\,2391,\ 23{:}\,2417$\\
$3867$ & T & $55$ & $1288$ & $2^{3}\cdot 7\cdot 23$ & $2{:}\,1288,\ 7{:}\,979,\ 23{:}\,3784$\\
$3873$ & T & $55$ & $1290$ & $2\cdot 3\cdot 5\cdot 43$ & $2{:}\,2581,\ 3{:}\,3526,\ 5{:}\,2146,\ 43{:}\,2539$\\
$3877$ & P & $55$ & $3876$ & $2^{2}\cdot 3\cdot 17\cdot 19$ & $2{:}\,3876,\ 3{:}\,3652,\ 17{:}\,1633,\ 19{:}\,2839$\\
$3881$ & P & $55$ & $970$ & $2\cdot 5\cdot 97$ & $2{:}\,3880,\ 5{:}\,298,\ 97{:}\,3809$\\
$3889$ & P & $55$ & $1296$ & $2^{4}\cdot 3^{4}$ & $2{:}\,3888,\ 3{:}\,1998$\\
$3891$ & T & $58$ & $432$ & $2^{4}\cdot 3^{3}$ & $2{:}\,2593,\ 3{:}\,931$\\
$3898$ & D & $55$ & $1948$ & $2^{2}\cdot 487$ & $2{:}\,3897,\ 487{:}\,2019$\\
$3902$ & D & $55$ & $650$ & $2\cdot 5^{2}\cdot 13$ & $2{:}\,3901,\ 5{:}\,2847,\ 13{:}\,491$\\
$3903$ & T & $55$ & $325$ & $5^{2}\cdot 13$ & $5{:}\,3472,\ 13{:}\,478$\\
$3907$ & P & $55$ & $3906$ & $2\cdot 3^{2}\cdot 7\cdot 31$ & $2{:}\,3906,\ 3{:}\,62,\ 7{:}\,645,\ 31{:}\,3435$\\
$3909$ & T & $56$ & $1302$ & $2\cdot 3\cdot 7\cdot 31$ & $2{:}\,3908,\ 3{:}\,1207,\ 7{:}\,2704,\ 31{:}\,1906$\\
$3911$ & P & $-55$ & $782$ & $2\cdot 17\cdot 23$ & $2{:}\,3910,\ 17{:}\,154,\ 23{:}\,888$\\
$3917$ & P & $55$ & $3916$ & $2^{2}\cdot 11\cdot 89$ & $2{:}\,3916,\ 11{:}\,1555,\ 89{:}\,690$\\
$3919$ & P & $55$ & $3918$ & $2\cdot 3\cdot 653$ & $2{:}\,3918,\ 3{:}\,2749,\ 653{:}\,2934$\\
$3921$ & T & $55$ & $653$ & $653$ & $653{:}\,55$\\
$3923$ & P & $55$ & $3922$ & $2\cdot 37\cdot 53$ & $2{:}\,3922,\ 37{:}\,406,\ 53{:}\,463$\\
$3929$ & P & $55$ & $3928$ & $2^{3}\cdot 491$ & $2{:}\,3928,\ 491{:}\,256$\\
$3931$ & P & $55$ & $3930$ & $2\cdot 3\cdot 5\cdot 131$ & $2{:}\,3930,\ 3{:}\,3313,\ 5{:}\,3161,\ 131{:}\,509$\\
$3943$ & P & $55$ & $1971$ & $3^{3}\cdot 73$ & $3{:}\,1135,\ 73{:}\,3591$\\
$3946$ & D & $55$ & $1972$ & $2^{2}\cdot 17\cdot 29$ & $2{:}\,3945,\ 17{:}\,947,\ 29{:}\,13$\\
$3947$ & P & $55$ & $1973$ & $1973$ & $1973{:}\,55$\\
$3957$ & T & $55$ & $659$ & $659$ & $659{:}\,55$\\
$3958$ & D & $55$ & $989$ & $23\cdot 43$ & $23{:}\,2831,\ 43{:}\,75$\\
$3963$ & T & $56$ & $1320$ & $2^{3}\cdot 3\cdot 5\cdot 11$ & $2{:}\,2641,\ 3{:}\,1618,\ 5{:}\,133,\ 11{:}\,58$\\
$3967$ & P & $55$ & $3966$ & $2\cdot 3\cdot 661$ & $2{:}\,3966,\ 3{:}\,3078,\ 661{:}\,1583$\\
$3974$ & D & $55$ & $1986$ & $2\cdot 3\cdot 331$ & $2{:}\,3973,\ 3{:}\,647,\ 331{:}\,1935$\\
$3981$ & T & $55$ & $1326$ & $2\cdot 3\cdot 13\cdot 17$ & $2{:}\,2653,\ 3{:}\,979,\ 13{:}\,2263,\ 17{:}\,1492$\\
$3986$ & D & $55$ & $996$ & $2^{2}\cdot 3\cdot 83$ & $2{:}\,3985,\ 3{:}\,2305,\ 83{:}\,2735$\\
$3989$ & P & $55$ & $3988$ & $2^{2}\cdot 997$ & $2{:}\,3988,\ 997{:}\,3848$\\
$3994$ & D & $55$ & $998$ & $2\cdot 499$ & $2{:}\,3993,\ 499{:}\,3025$\\
$3998$ & D & $55$ & $999$ & $3^{3}\cdot 37$ & $3{:}\,2807,\ 37{:}\,37$\\

\end{longtable}
\endgroup

\subsection{The verification procedure}\label{bapp:procedure}

Table~\ref{bapp:table} is a part of the proof of Theorem~\ref{b0:main}. Its content is a finite list of
equations and inequalities of integers. The following procedure checks all of them. It uses integer
arithmetic only: trial division, greatest common divisors, and powers modulo $n$ by repeated squaring. No
graph is enumerated.
\begin{condlist}{(V4)}
\item[\textup{(V1)}] \emph{The list of the orders} \textup{(}Lemma~\ref{b9:list}\textup{)}. For every $n$
  from $3024$ to $3998$, decide by trial division whether $n$ is a prime, a prime power, twice a prime or
  three times a prime. The numbers that are found must be the $230$ numbers of the rows and $3062$:
  together $231$ numbers.
\item[\textup{(V2)}] \emph{The data of a row} \textup{(}Lemma~\ref{b9:rows}~(a),~(c)\textup{)}. For every
  row: the type is the type of $n$; the factors in column~\textup{(5)} are primes, and their product is
  $\ord_n(c)$; $\gcd(c,n)=1$; $|c|\ge 55$ and $54\,|c|+54<n$, except in the row $n=3079$, which has its
  own proof in Lemma~\ref{b9:rows}; and $\ord_n(c)\ge 486$ for the types P and Q, $\ord_n(c)\ge 252$ for
  the type D, $\ord_n(c)\ge 324$ for the type T.
\item[\textup{(V3)}] \emph{The powers of a row} \textup{(}Lemma~\ref{b9:rows}~(b)\textup{)}. For every
  row: $c^{\ord_n(c)}=1$ modulo $n$; the primes $q$ of column~\textup{(6)} are exactly the prime divisors
  of $\ord_n(c)$; and for each of them $c^{\ord_n(c)/q}$ modulo $n$ is the number of the row, and it is
  not $1$.
\item[\textup{(V4)}] \emph{The order $3062$} \textup{(}Proposition~\ref{b9:3062}\textup{)}. $1531$ is a
  prime; $55^{45}=1$, $55^{15}=884$ and $55^{9}=1218$ modulo $1531$; the $14$ entries of
  Table~\ref{b9:tab:odd} and the $13$ entries of Table~\ref{b9:tab:half}; no value occurs more than three
  times in the first table and more than twice in the second one.
\end{condlist}
The steps \textup{(V2)} and \textup{(V3)} also check the four rows of Table~\ref{b7:tab:pp}; these four
rows are proved by hand in Lemma~\ref{b7:G6}.

The procedure was carried out by a program, with exact integer arithmetic, on the table as it is printed
here: $231$ orders in \textup{(V1)}; $230$ rows, of which $116$ have the type P, $3$ the type Q, $62$ the
type D and $49$ the type T; and $606$ residues in \textup{(V3)}. All tests hold.

\begin{remark}[Computations that are not part of a proof]\label{bapp:evidence}
The same program made three searches over all units of $\Z_n$. For every row of Table~\ref{bapp:table},
the subgroup $M$ has at least the number of elements that the type asks for. For $55\le n\le 3024$ there
is no good unit, as Proposition~\ref{b11:nogood} says. For $n=3062$ the subgroup $M$ has $90$ elements,
so it is the scale set $M_0$ of Proposition~\ref{b9:3062}, and the largest number of hits is $6$. No
proof of this paper uses these searches.
\end{remark}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models and supervised by the author. The
models were Anthropic's Claude and OpenAI's ChatGPT. The author takes full responsibility for the paper.

\end{document}